\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=0.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{array}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{topologytheorem}{Structural Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert_F}
\DeclareMathOperator{\rank}{rank}
\title{\bfseries Undecidability and Universality of Deformation Area\\in Rank-One Tensor Approximation}
\author{Jonathan M. Alter}
\date{December 30, 2026}
\hypersetup{pdftitle={Undecidability and Universality of Deformation Area in Rank-One Tensor Approximation},pdfauthor={Jonathan M. Alter},pdfsubject={Tensor approximation, deformation area, undecidability, universality}}
\begin{document}
\maketitle
\vspace{-1.2em}
\begin{abstract}
A single nonnegative rational three-way tensor has an undecidable contraction problem for a fixed finite alphabet of rank-one optimizer loops. Every encoded loop either bounds an optimal real disk or fails to bound even a complex disk at fixed positive slack. Among fillable words, neither the infimal parametric area over continuous fillings nor the number of small-image triangles has a computable upper bound in word length. At zero slack the minimum area is exactly $2\pi/(m-1)$ times the minimum triangular relation count, where $m$ counts vertices and edges. For an alphabet chosen before subdivision, the relative area saving is sharply of order $s^{1/4}$ in both fields; the leading coefficients, a uniform relative remainder $O(s^{1/3})$, and the full long-word profile admit quantitative descriptions. For a suitable alphabet the extremal coefficient ratio is $3/2$. Area-minimizing contractions can have maximal intermediate length $o(M)$ for area cost $M$ in triangle units.

The same optimal patch realizes local $L^1$ distances, all countable $L^1$ metrics, weighted cancellation norms, and a compact smooth zero-winding family with no bi-Lipschitz embedding into $L^1$. Winding-calibrated Banach realizations are characterized by continuous halfspace representations, equivalently (for nonzero spaces) by integrals of absolute values of bounded linear functionals against a probability law; the Schur property is necessary. For $\ell^1$ the common-modulus and variation thresholds are sharp.

Every continuous boundary in the patch, including a positive-area trace, has an attained zero-slack minimum whenever the infimum is finite. Boundary-tolerant word tests converge to its value uniformly over arbitrary placements of grid punctures, and the sharp first variation at positive finite cost has coefficient $3/\sqrt{2c}$, with $c=1/(m-1)$. The central universality theorem characterizes exactly the symmetric lower semicontinuous extended nonnegative kernels vanishing on the diagonal on any separable metrizable space, as deformation costs of continuously assigned actual based loops, simultaneously in both fields. A single compact family suffices. In particular every separable metric space, including the whole of $L^1[0,1]$, occurs isometrically without a completion. The global deformation cost on all continuous loops need not obey the triangle inequality. For moduli with $\omega(h)/\sqrt h\to\infty$ these encodings can be topological embeddings in the modulus norm with arbitrarily small common constant.

The critical time-regularity boundary is also characterized for the full class of such kernels: a common modulus bound gives universality exactly when $\omega(t)/\sqrt t\to\infty$. At the endpoint, every finite metric nevertheless has an exact realization in one compact $1/2$-H\"older family with arbitrarily small common seminorm. The proof yields a separate binary-string universality theorem: equal-length binary strings approximate every finite metric simultaneously for insertion--deletion and ordinary edit distance (with their respective normalizations), and rational metrics with strict triangle inequalities admit exact scaled encodings for each edit convention separately.
\end{abstract}
\noindent\textbf{AI assistance.} This research was directed by Jonathan Alter and developed with substantial assistance from ChatGPT 6.3 Astra and other AI research agents in conjecture generation, proof development, mathematical checking, literature exploration, and manuscript preparation. No independent human verification of the proofs is claimed.



\section*{Introduction and guide to the main results}

An optimum set can be simple to specify and yet exceptionally difficult to navigate. This paper studies that distinction for one fixed rational tensor at approximation rank one. The construction identifies a finite flag complex with nonnegative exact approximants and gives quantitative control of the surrounding sublevels, including complex-valued competitors. On this fixed geometric foundation, the paper develops seven complementary parts.

\subsection*{Principal conclusions}
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item \textbf{Fixed tensor undecidability.} A finite alphabet of rank-one optimizer loops has undecidable contraction even with fixed positive slack (Theorem~\hyperref[result:1]{1}); noncomputable filling cost and exact area laws follow.
\item \textbf{Attainment and universality.} Every finite-cost continuous boundary in the patch has a minimizing disk (Theorem~\hyperref[result:34]{34}). A single compact family of loops realizes exactly all symmetric nonnegative, extended lower semicontinuous kernels with zero diagonal on any separable metrizable space (Theorem~\hyperref[result:37]{37}).
\item \textbf{Critical regularity.} For the full kernel class the common-modulus threshold is $\omega(t)/\sqrt t\to\infty$ (Theorem~\hyperref[result:39]{39}); every finite metric nonetheless occurs at the critical half-H\"older exponent with arbitrarily small common seminorm (Theorem~\hyperref[result:41]{41}).
\item \textbf{Binary edit distances.} Equal-length binary strings approximate all finite metrics under both edit conventions simultaneously up to scale (Theorem~\hyperref[result:40]{40}); strict rational metrics are encoded exactly separately (Theorem~\hyperref[result:42]{42}).
\end{itemize}

\begin{enumerate}[label=\textbf{\Roman*.},itemsep=2pt,topsep=3pt]
\item \textbf{Topology and undecidability (Sections 1--6).} Theorem~1 and the structural theorem establish the fixed-instance contraction obstruction, robust topology, and noncomputable bounds on filling resources.
\item \textbf{Sharp filling laws (Sections 7--39).} Theorems~3--11 identify the exact zero-slack area, the fourth-root savings law, the extremal and individual leading coefficients, and the sharp uniformity profile over long words. Lemma~12 supplies the geometric extraction needed at every scale.
\item \textbf{Area-minimizing contractions (Sections 40--43).} Theorems~13--14 construct short contractions at prescribed minimum area and turn their stages into exact intervals of deformation costs.
\item \textbf{Function-space universality and its limits (Sections 44--75).} Theorems~15--26 and Corollary~27 give exact local $L^1$ geometry, its sharp first variation, and loop realizations of $\ell^1$ and every countable $L^1$ metric. They establish the critical variation threshold, a limitation of winding-calibrated realizations, a sharp common-modulus criterion for $\ell^1$, and matching packing bounds. The final results characterize winding-calibrated realizations of separable real Banach spaces by continuous halfspace representations and derive the Schur property as a necessary condition; they also give uniformly subcritical H\"older parametrizations for countable data.
\item \textbf{Order-sensitive deformation geometry (Sections 76--94).} Theorems~28--30 realize weighted cancellation metrics, a branching metric graph of exact $L^1$ distortion $3/2$, and a smooth compact zero-winding family with unbounded $L^1$ distortion. This distinguishes deformation geometry from all ordinary winding calibrations. Theorems~31--33 recover the order-sensitive cost from random punctures on the class of finite $p$-variation for $1\leq p<2$, determine its sharp first variation, and give an exact zero-winding copy even without a diameter bound. Theorems~34--35 establish attainment for arbitrary continuous boundaries of finite cost and extend sampling and localization to all null traces, without claiming a uniform rate.
\item \textbf{Continuous-loop universality (Sections 95--101).} Theorems~36--37 remove the null-trace restriction from the boundary-tolerant formula and the first variation, and characterize every symmetric lower semicontinuous extended nonnegative kernel vanishing on the diagonal on a separable metrizable space. The construction gives one compact family and the stated modulus control, without assuming a triangle inequality for the full deformation cost.
\item \textbf{Critical regularity and binary edit universality (Sections 102--115).} Theorems~38--39 quantify the triangle-inequality defect in terms of the middle loop alone and characterize the common-modulus threshold for general kernels. Theorems~40--42 prove binary edit universality and exact finite-metric realizations at critical half-H\"older regularity; the rational strict-metric exact string result holds for each edit convention separately. The critical realization of all separable metrics remains open.
\end{enumerate}

The undecidability statements use a fixed finite input alphabet; the quantitative long-word laws use the specified edge-representative convention where required. The later loop-space constructions allow broader loop families, and all filling infima use the stated arbitrary continuous competitors.

\subsection*{Related work and scope}

Comon, Lim, Qi and Ye \cite{topology} investigate the topology of tensor rank spaces. Our object is instead an approximation-error sublevel of a fixed tensor, with particular emphasis on rank-one optimizers. Whistler \cite{whistler} uses group word problems in planar counting networks and derives noncomputable size bounds. The fixed-instance construction here encodes the input as a loop in a rank-one approximation sublevel and concerns continuous fillings, triangulation resources and multiplicity-counting area.

Planar minimal-area homotopy and singular Plateau problems are substantial existing subjects. Hass \cite{hass} treats least-area disks spanning rectifiable singular curves. Nie \cite{nie}, and the constructive curve-to-word framework of Chang, Fasy, McCoy, Millman and Wenk \cite{changfasy}, connect planar deformation area and cancellation of words. The cancellation norm is itself an established object in geometric group theory \cite{cancellationnorm}. Caroccia and Scala \cite{carocciascala} give an area formula for Lipschitz planar boundaries with arbitrary self-intersections, and a recent preprint of Buchbinder, Kou, Krishnamoorthy and Vixie \cite{buchbinder} develops variational existence for $C^1$ and Lipschitz planar curves. We use the word-based viewpoint alongside a global tensor decoder, allow arbitrary continuous competitors, and establish a boundary-tolerant formula with uniformly arbitrary puncture placements and attainment at finite cost, including positive-area boundary traces. The quantitative slack estimates concern a different tensor approximation problem from the planar Plateau problem alone.

Metric universality is also classical: the Urysohn space contains isometric copies of all separable metric spaces \cite{uspenskij}. Cut representations of $L^1$ metrics and obstructions to $L^1$ embeddings appear, for example, in Cheeger and Kleiner \cite{cheegerkleiner}; the edit-distance obstruction of Khot and Naor \cite{khotnaor} is an ingredient in Theorem~30. The final result here concerns the particular realization by deformation area in one compact family of loops of a fixed tensor, including the entire class of symmetric lower semicontinuous extended nonnegative kernels vanishing on the diagonal. It is this combination with attainment, topology of the encoding and slack variation that the theorem establishes, rather than metric universality in isolation.

For the connection with finite metrics and string editing, the transportation-cost quotient by a weighted graph cycle space has been studied by Ostrovska and Ostrovskii \cite{ostrovska}. Andoni, Goldberger, McGregor and Porat \cite{andoni} investigate sketching in edit and cyclic-shift distances; Bhattacharya et al. \cite{bhattacharya} give constant-rate isometric embeddings of binary Hamming space into binary edit space. Our finite-metric theorem uses a periodic cycle-torus construction and guard synchronization to approximate arbitrary finite metric tables simultaneously under the two edit conventions. We do not assert a constant rate for that general construction.
\par
\Needspace{36\baselineskip}
\section*{Result and dependency map}

The numbered links below lead to the statements themselves. The last column records the main proof inputs, not a claim that every earlier result is required by every later one. The numbered results include Lemmas 2, 6, 12 and Corollary 27; S1 is the separately numbered structural theorem.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.16\linewidth}>{\raggedright\arraybackslash}p{.34\linewidth}>{\raggedright\arraybackslash}p{.45\linewidth}@{}}
\hline
\textbf{Results} & \textbf{Contribution} & \textbf{Main proof inputs}\\
\hline
\hyperref[result:1]{1}, \hyperref[result:2]{2}, \hyperref[result:S1]{S1} & Fixed instance, robust topology and disk decoding & Construction in Sections 2--5 and area decoder 2. S1 is a separate sharp topology theorem, not an area-proof dependency.\\[2pt]
\hyperref[result:3]{3}, \hyperref[result:4]{4}, \hyperref[result:5]{5}, \hyperref[result:6]{6} & Exact relation cost, uniform fourth-root law and field equality & 3 uses the decoder; 4 uses the exact price and local caps. Entrywise modulus (5) is a separate field retraction; 6 is the corridor model.\\[2pt]
\hyperref[result:7]{7}, \hyperref[result:8]{8}, \hyperref[result:9]{9}, \hyperref[result:10]{10}, \hyperref[result:11]{11} & Sharp envelopes, pairing coefficient and uniformity threshold & 6 and corner/pairing geometry; coefficient 8 and finite envelope 9 feed 10--11, with scale extraction 12.\\[2pt]
\hyperref[result:12]{12}, \hyperref[result:13]{13}, \hyperref[result:14]{14} & Large exact areas, short minimal contractions and metric intervals & 1 gives unbounded filling ratios; scale extraction 12 supplies 13. Exact price 3 and minimal contractions 13 give 14.\\[2pt]
\hyperref[result:15]{15}, \hyperref[result:16]{16}, \hyperref[result:17]{17}, \hyperref[result:18]{18}, \hyperref[result:19]{19}, \hyperref[result:20]{20}, \hyperref[result:21]{21}, \hyperref[result:22]{22} & Local \(L^1\) geometry, variation and packing & Chart and projection in Sections 44--50; 15--16 support 17--19; 20 poses a winding obstruction (18 supplies the countable positive case). Finite nets from 21 and separate grid codes give 22.\\[2pt]
\hyperref[result:23]{23}, \hyperref[result:24]{24}, \hyperref[result:25]{25}, \hyperref[result:26]{26}, \hyperref[result:27]{27} & Halfspace representation and common subcritical modulus & Winding calibration in Section 58; continuity-set construction 25 gives the converse to 23; 23 supports 24 and 26; 18 and 23--25 supply block coding for 27.\\[2pt]
\hyperref[result:28]{28}, \hyperref[result:29]{29}, \hyperref[result:30]{30} & Cancellation norms, branching and non-\(L^1\) compact family & Projection and winding bounds in Sections 46--50, 59; puncture/cancellation construction 28 supplies 29--30, with edit-distance distortion in 30.\\[2pt]
\hyperref[result:31]{31}, \hyperref[result:32]{32}, \hyperref[result:33]{33} & Random punctures, first variation and zero-winding copy & Weighted word test 28 and exit strips in Section 57; sampling bound 31 and localized variation feed 32--33.\\[2pt]
\hyperref[result:34]{34}, \hyperref[result:35]{35} & Continuous-boundary attainment and null-trace extension & New compactness lemma plus disk decoder give 34; 34 and sampling/localization from 31--33 give 35.\\[2pt]
\hyperref[result:36]{36}, \hyperref[result:37]{37} & Uniform boundary-tolerant formula and universal kernels & 34--35 and puncture/variation tools give 36. The recursive path rule of 25 (Sections 70--71) and 34--36 give the two-control construction and attainment in 37.\\[2pt]
\hyperref[result:38]{38}, \hyperref[result:39]{39} & Quantitative triangle defect and sharp kernel modulus threshold & Theorem 36 protects area away from accessible boundaries; contour compression gives 38, which with 37 yields 39.\\[2pt]
\hyperref[result:40]{40}, \hyperref[result:41]{41}, \hyperref[result:42]{42} & Binary edit universality and critical finite metrics & Cycle-torus alignment and binary guards prove 40; analytic compression with 28 and pair corrections from 37 proves 41; additive guards and rational simplex give 42.\\[2pt]
\hline
\end{tabular}}
\par\medskip

\part*{I. Fixed tensor, topology and undecidability}

\section{The fixed instance}

Give arrays the Frobenius metric. For $\F=\R,\C$ write
\[
N_s^{\F}=\{Y:\rank_{\F}Y\leq 1,\quad \norm{T-Y}^{2}\leq 1+s\}.
\]
Filling means continuous extension from the boundary of a closed disk to the disk. Inputs concatenate fixed based loops, each composed of finitely many rational arcs with rational coefficients and no poles on $[0,1]$. Use equal time per letter and equal time per arc within each letter. The empty word is constant.

\Needspace{5\baselineskip}
\begin{theorem}\label{result:1}
There exist a fixed nonnegative rational three-way $T$ with minimum squared rank-one error one over both fields, rational $\epsilon,h>0$, and a finite alphabet of loops in $N_0^\R$ with the following properties.
\begin{enumerate}
\item For each word, filling in $N_0^\R$ is equivalent to filling in $N_\epsilon^\C$. The common decision problem is undecidable, hence so is filling in every $N_s^\F$ for $0\leq s\leq\epsilon$.
\item Homotopy of paths relative to endpoints is undecidable with the same gap, even with fixed distinct endpoints and one fixed comparison path.
\item On fillable words of length $n$, no total computable function of $n$ bounds the minimum number of triangles in a triangulated filling disk with each triangle's image of diameter at most $h$, even in $N_\epsilon^\C$.
\item The same nonexistence of a computable upper bound holds for the infimum of parametric area over all continuous filling disks. Every fillable word has a finite-area optimal real filling.
\end{enumerate}
\end{theorem}

In part 3 the triangulation is of the domain. Maps on its triangles may be arbitrary continuous maps agreeing on overlaps. Only the word varies. The result concerns contractions, with no claim of undecidability for connecting two points.

\section{A graph encoded by matrix slices}

By the Novikov--Boone theorem \cite{boone}, fix a finite presentation with undecidable word problem. Its presentation complex has that fundamental group. Take a homotopy equivalent finite simplicial complex \cite[Theorem~2C.5]{hatcher} and barycentrically subdivide its two-skeleton (which preserves the fundamental group) to obtain $K$. This connected complex is flag: pairwise comparable faces form a chain, so every clique spans a simplex. Fix a vertex $p$ and based edge loops for all generators and their inverses, possible by simplicial approximation. Use reversals for inverses and insert a backtrack if needed so every letter traverses an edge. These finite choices can be hardwired into a reduction.

Let $N\geq 2$ count vertices and $m=N+|E|$, where $E$ is the edge set. Let $P$ project orthogonally onto symmetric matrices supported on the diagonal and edges. With $E_{ij}$ the matrix units, form $R$ with vectorized columns
\[
E_{ii}\ (1\leq i\leq N),\qquad
\tfrac12(E_{ij}+E_{ji})\quad\text{twice per edge }ij .
\]
The duplicated halves give $RR^*=P$ over either field. Put $c=1/(m-1)$ and concatenate $m-1$ copies of $cR$ to obtain the first-two-modes versus third unfolding $M$ of $T$. Then $MM^*=cP$ and $\norm{M}^{2}=cm=1+c$.

For unit first and second factors $a,b$ write $v=a\otimes b$. Projecting each column onto $\F v$ gives the best unfolding $vv^*M$ with these lines (allowing zero), of squared loss
\[
1+c-c\|Pv\|^2=1+c\|(I-P)v\|^2 .
\]
Equality to one holds for $a=b=e_i$. Realize $|K|$ as probability vectors supported on cliques. For $x\in |K|$ put $u=x\otimes x$ and
\[
J(x)=\frac{uu^*M}{u^*u}.
\]
Since $Pu=u$, this is an optimal real array. Straight edges give rational arcs. Apply $J$ to the chosen generator loops to obtain the alphabet.

\textbf{Reading the support.}
Set $\tau=1/(4N)$, $\delta=\tau^2/100$, $\epsilon=c\delta$. Each $Y\in N_\epsilon^\C$ is nonzero and gives continuous probabilities
\[
q_i(Y)=\frac{\sum_{j,k}|Y_{ijk}|^2}{\norm{Y}^{2}}=|a_i|^2 .
\]
The projection bound gives $\|(I-P)v\|^2\leq\delta$. The antisymmetric part alone has squared norm $(1-|\langle a,b\rangle|^2)/2$. Adjusting the phase of $b$ gives
\[
\|a-b\|^2=2(1-|\langle a,b\rangle|)\leq 4\delta .
\]
If $q_i,q_j>\tau$, then $|a_i|>\sqrt{\tau}$ and $|b_j|>\sqrt{\tau}-2\sqrt{\delta}\geq\sqrt{\tau}/2$. For distinct nonadjacent $i,j$ the omitted entry $a_i b_j$ would contribute more than $\tau^2/4>\delta$ to the residual. Thus the indices above threshold span a simplex.

\section{Decoding disks}

Normalize $(q_i-\tau)_+$ by their sum to define $D(Y)\in |K|$. The denominator is positive since $\max_i q_i\geq1/N$. On $J(x)$ the probabilities are $x_i^2/\sum_j x_j^2$. Thus $DJ(x)$ lies in the face supporting $x$. Straight interpolation gives $DJ\simeq\mathrm{id}$ fixing vertices.

A trivial word bounds a disk in $|K|$, hence an optimal real disk after applying $J$. Conversely applying $D$ to any relaxed complex filling and adjoining the interpolation annulus fills the original edge loop. This is equivalent to triviality in the chosen group. Inclusions give all intermediate cases. Choose a fixed edge from $p$ to a neighbor and let $\beta$ be its image under $J$. Its endpoints are distinct by their probabilities. Compare the input loop followed by $\beta$ with $\beta$ alone. By cancelling the common path in the fundamental groupoid this tests exactly the same nullity condition. Either decision procedure would solve the word problem.

\textbf{From a continuous disk to a finite diagram.}
Put $h=c/(48N)$. Throughout the largest allowed set,
\[
\norm{Y}\geq\sqrt{1+c}-\sqrt{1+c\delta}
=\frac{c(1-\delta)}{\sqrt{1+c}+\sqrt{1+c\delta}}\geq c/4 .
\]
By the triangle inequality normalizing arrays to unit norm increases distances by a factor at most $8/c$. Squared block norms on the unit sphere are 2-Lipschitz. Hence distance at most $h$ changes each $q_i$ by at most $1/(3N)$.

Let $L$ count edge traversals. Subdivide a small-image filling at boundary breakpoints, splitting the incident triangle each time, adding at most $L+1$ triangles. Label each vertex by the least maximizing index of $q$ at its image. On each triangle all labels have probability at least $1/N-1/(3N)>\tau$ at any one corner. Thus the labels define a simplicial map to $K$, allowing collapses. Breakpoint labels are prescribed vertices. Along each edge only its endpoints occur as labels, so the resulting boundary map is homotopic to the original within successive edges.

\textbf{Decision contradiction.}
Given a computable bound $B(n)$, enumerate finite pure simplicial disks with at most $B(n)+L+1$ triangles, all vertex labels and distinct cyclically ordered boundary vertices for the traversals. Use at most three vertices per triangle and test surface links, connectedness, one boundary component and Euler characteristic one (classification of compact surfaces). Check the simplex rule, breakpoint labels and allowed endpoint labels on each oriented arc. A passing diagram fills the word up to edge homotopy. Every trivial word supplies one by the assumed bound, since uniform continuity gives finite small-image subdivisions of optimal disks. Handle constant loops directly. This decides the word problem, a contradiction. \hfill$\square$

\subsection*{Full topology and the sharp universal stability threshold}

\begin{topologytheorem}\label{result:S1}
Let $K$ be any finite flag complex with $N\geq2$ vertices and clique number $k\geq1$. Use the tensor of Section 2 and its normalization $c=1/(m-1)$. Over $\F=\R,\C$ the entire exact optimizer set is homeomorphic to
\[
X_\F(K)=\bigcup_{\substack{\sigma\in K\\\sigma\ne\varnothing}}
\mathbb P_\F(\F^\sigma)\subseteq\mathbb P_\F(\F^N),
\]
where $\F^\sigma$ denotes the coordinate subspace supported on $\sigma$. For every
\[
0\leq s<s_*:=\frac{c}{2k},
\]
the whole sublevel $N_s^\F$ strongly deformation retracts onto $N_0^\F$ by a continuous deformation that never increases the squared loss. A single deformation works throughout the strict interval by restriction. It commutes with complex conjugation and restricts to the nonnegative real locus, whose exact optimizer set is homeomorphic to $|K|$.

This threshold is sharp universally for the stated construction at fixed clique number: there exists a flag complex of clique number $k$ for which the inclusion of the exact optimizer set into the sublevel at $s_*$ is not a homotopy equivalence, over either field or in the nonnegative locus.
\end{topologytheorem}

\begin{proof}
For unit first and second factors $a,b$ put $\Phi(a,b)=\|P(a\otimes b)\|^2$. By Section 2 the least-squares array with these lines has loss $1+c(1-\Phi)$. Equality to one requires $a\otimes b$ to be symmetric and supported on allowed entries. Hence the two lines agree and their common support is a clique; the converse holds. The map $[u]\mapsto (u\otimes u)(u\otimes u)^*M$ for unit $u$ is continuous and recovers the original line from the first unfolding, proving the homeomorphism.

No array in the strict sublevel is zero, since the zero array has loss $1+c$. First move each array to the least-squares projection with its own first and second lines by linear interpolation. The squared loss decreases by the orthogonal projection identity, and the lines depend continuously on nonzero rank-one arrays. Exact points stay fixed. All subsequent stages use the least-squares array at their evolving lines.

\emph{Alignment.} Symmetry gives $\Phi\leq (1+|a^*b|^2)/2$. Since $\Phi>1/2$ in the strict sublevel, choose phases so that $a^*b>0$ is real. For distinct lines put
\[
\beta_0=(1-a^*b)/2,\quad
u=\frac{a+b}{2\sqrt{1-\beta_0}},\quad
w=\frac{a-b}{2\sqrt{\beta_0}}.
\]
Then $u,w$ are orthogonal unit vectors. Replace $a,b$ by
$\sqrt{1-\beta}\,u\pm\sqrt{\beta}\,w$ while decreasing $\beta$ continuously from $\beta_0$ to zero. With $U=P(u\otimes u)$ and $W=P(w\otimes w)$ their capture is
\[
\Phi_\beta=\|(1-\beta)U-\beta W\|^2.
\]
This is convex in $\beta$. Since $\Phi_{1/2}\leq\|(u\otimes u-w\otimes w)/2\|^2=1/2$ while $\Phi_{\beta_0}>1/2$, its derivative is negative on $[0,\beta_0]$. The alignment therefore never decreases capture. The common phase does not affect the arrays; as the initial lines agree, the terms containing $w$ vanish uniformly, so the resulting map is continuous and fixes agreeing lines. For nonnegative representatives the intermediate factors are nonnegative: they are positive linear combinations of $a,b$, since
$\sqrt{1-\beta}/\sqrt{1-\beta_0}\geq\sqrt{\beta}/\sqrt{\beta_0}$.
Conjugation commutes with the construction.

\emph{The critical-level bound.} For a common line write $p_i=|u_i|^2$ and let $A_{\rm ne}$ be the symmetric matrix with entries one on distinct nonneighbors of $K$ and zero otherwise. The deficit is $d=p^\top A_{\rm ne}p$, and the squared excess loss is $cd$. The edge sum $e=2\sum_{ij\text{ edge}}p_ip_j$ obeys $e\leq1-1/k$: if the weighted support contains a nonedge, hold the sum of its two weights fixed and transfer it entirely to the endpoint with larger total neighboring weight. The edge sum cannot decrease, and repeated transfers produce a clique. On a clique the bound follows from $e=1-\sum_i p_i^2$ and Cauchy--Schwarz. Thus
\[
d+\sum_i p_i^2=1-e\geq1/k.
\]
On the unit sphere of common factors follow the smooth phase-preserving flow
\[
\dot u_i=u_i\bigl(d-(A_{\rm ne}p)_i\bigr).
\]
It preserves norm and satisfies
\[
\dot d=-4\sum_i p_i\bigl((A_{\rm ne}p)_i-d\bigr)^2\leq0.
\]
If $\dot d=0$ and $d>0$, then $(A_{\rm ne}p)_i=d$ on every support vertex. Each support vertex $i$ has a nonneighbor $j$ in the support, so $p_i\leq(A_{\rm ne}p)_j=d$. Hence $\sum_i p_i^2\leq d$ and the previous bound gives $2d\geq1/k$. In particular there is no positive stationary level below $1/(2k)$, even on a lower-dimensional support.

\emph{Flow and clipping.} Set $d_0=1/(400N^2)$. For a point with $d>d_0$ flow until its deficit first reaches $d_0$; for $d\leq d_0$ define the hitting time to be zero. The flow exists globally on the compact sphere. For any initial $d<1/(2k)$ its positive derivative of loss decrease is bounded away from zero on the compact band down to $d_0$, so the hitting time is finite. Continuous dependence and the nonzero derivative at the crossing give a continuous hitting time, including at $d=d_0$ where it tends to zero. Run the flow to this time on a normalized unit time interval. It preserves the real/nonnegative locus and phases, and never increases loss.

On the resulting small-deficit range, if $d>0$ put $\tau=\sqrt d$ and set
\[
h_i=
\begin{cases}
1 & p_i\leq\tau,\\
2-p_i/\tau & \tau\leq p_i\leq2\tau,\\
0 & p_i\geq2\tau.
\end{cases}
\qquad
\bar h=\sum_i p_i h_i\leq2N\tau\leq1/10.
\]
For $0\leq t\leq1$ take
\[
u_i(t)=\frac{u_i\sqrt{1-th_i}}{\sqrt{1-t\bar h}}.
\]
Any nonedge has at least one endpoint with $p_i\leq\tau$, hence $h_i=1$. For each nonzero nonedge product the logarithmic derivative of its contribution to $d$ is at most
\[
-\frac{1}{1-t}+\frac{2\bar h}{1-t\bar h}\leq0\quad(t<1).
\]
Zero contributions remain zero. At the end the surviving coordinates have original weights $p_i>\tau$, so their support is a clique. Define this stage to be the identity at $d=0$; continuity there follows from $\bar h\to0$ and the squared unnormalized change being at most $\bar h$, uniformly in $t$. The three line operations thus concatenate with least squares to give the claimed single strong deformation; each depends on the array itself rather than the chosen sublevel. Nonnegative exact arrays are parametrized by the probability simplex of each clique, yielding the asserted copy of $|K|$.

\emph{Universal sharpness.} Let $K$ be the join of $k$ pairs of isolated vertices. Its complement graph consists of the $k$ matching pairs, and its realization is the boundary of the $k$-dimensional cross-polytope, a $(k-1)$-sphere. Let $\bar p$ be the uniform vector on its $2k$ vertices. For any exact clique-supported probability vector $p$, one has
$d(p)=0$, $A_{\rm ne}\bar p=(1/(2k))\mathbf 1$ and $d(\bar p)=1/(2k)$. Thus the cone $p_t=(1-t)p+t\bar p$ obeys
\[
d(p_t)=\frac{2t-t^2}{2k}\leq\frac{1}{2k}.
\]
Taking $u_i=\sqrt{p_{t,i}}$ and the least-squares array gives a contraction in the nonnegative sublevel at $s_*$ of the embedded copy of $|K|$. The probability map from either full exact projective optimizer set onto this copy is a retraction. Its nonzero reduced homology class in degree $k-1$ therefore remains nonzero in the full exact set (also for $k=1$ in reduced degree zero), but dies under inclusion at $s_*$. This proves the universal sharpness. It does not assert that the first topology change of any particular complex occurs at that threshold.
\end{proof}
\section{Area without a mesh restriction}

Use a fixed polygonal disk $Q$ with boundary parametrized by normalized arclength. For a continuous disk $f$ in the ambient Euclidean array space (realify complex coordinates), take the classical parametric Lebesgue area
\[
A(f)=\inf_{f_j\to f}\liminf_j\sum_\Delta \operatorname{area}(f_j(\Delta)).
\]
Here convergence is uniform and $f_j$ is piecewise affine on any finite triangulation of $Q$. Overlaps count separately. Approximants need obey neither tensor constraints nor boundary data. The disk $f$ itself must satisfy both. For a trivial word, the edge loop has a finite piecewise linear filling in $K$ by relative simplicial approximation (or by composing elementary edge homotopies). Composing with $J$ gives a Lipschitz disk because its denominator stays positive on the compact simplex. Such a disk has finite area by affine interpolation on uniform shape-regular subdivisions: image triangle areas are bounded by a constant times squared mesh size and there are inversely quadratically many triangles.

\begin{lemma}\label{result:2}
For any continuous disk $f$ in $N_\epsilon^\C$ filling an input loop and any $\eta>0$ with $A(f)<\infty$, there is a piecewise affine disk in $K$ with boundary homotopic to the source edge loop inside the graph and triangle area sum at most $C(A(f)+\eta)$, for a fixed $C$.
\end{lemma}

\begin{proof}
Write $S=N_\epsilon^\C$, compact by the rank-one minor equations and bounded loss. On a closed box containing $S$ in its interior, extend the probability formula continuously by replacing its denominator by $\max(\norm{Y}^2,c^2/16)$. Interpolate these functions on a fixed sufficiently fine triangulation to get piecewise affine $r_i$ with uniform error below $\tau/4$. By compactness and uniform continuity, whenever $Z$ is sufficiently close to $Y\in S$,
\[
|r_i(Z)-q_i(Y)|<\tau/2\quad(1\le i\le N).
\]
Put $w_i=(r_i-2\tau)_+$. Normalize by
\[
H_i(Z)=\frac{w_i(Z)}{\sum_j w_j(Z)} .
\]
The denominator exceeds $\tau$ since $\max_i q_i\geq4\tau$. Positive coordinates have $q_i(Y)>\tau$, so $H$ lands in $K$. On the boundary of a sufficiently close approximant the support lies in the prescribed edge, with the correct vertex at every breakpoint. Straight interpolation gives the asserted graph homotopy.

Choose a piecewise affine approximant $g$ this close to $f$ with triangle sum at most $A(f)+\eta$, possible by the definition of the infimum and lower limit. Subdivide its domain along the affine pieces of $w\circ g$ and triangulate the resulting polygons. On each triangle $H\circ g$ is a quotient of an affine vector by its positive coordinate sum. Its image is exactly the convex hull of the three vertex images: barycentric weights are multiplied by the positive vertex denominators and renormalized, a bijection of the weight simplex. These hulls lie in single faces since the union of the vertex supports is the support at the barycenter.

Replace the quotient map by affine interpolation of its vertex values. This preserves the hulls and the boundary condition (include all breakpoints in the subdivision). The map $H$ is uniformly Lipschitz on the relevant neighborhood, since $w$ is Lipschitz and the sum is bounded below. Thus each hull has area at most $\operatorname{Lip}(H)^2$ times that of the corresponding $g$-image triangle by the Hausdorff measure inequality. Affine subdivision preserves area sums including degeneracies. Summation proves the lemma with $C=\max(1,\operatorname{Lip}(H)^2)$.
\end{proof}

\section{From area to relations}

Collapse a spanning tree in the graph of $K$ to give the usual finite presentation, with one generator per remaining edge and one relator per triangle. Write $a(W)$ for the least number of conjugates of relators or their inverses multiplying to the graph word $W$ in the free group. For our piecewise affine disk of triangle sum $P_0$, we claim
\[
a(W)\leq P_0/b,\qquad b=\sqrt{3}/2,
\]
where $b$ is the area of each target triangle in probability coordinates.

In each open target triangle choose a point outside the images of all domain edges and degenerate triangles, with preimage count at most the average there. Indeed the exceptional set is null, and integrating the count adds the areas of the nondegenerate image triangles in that face by summing their indicator functions. Since $K$ has dimension two, the total number of preimages is at most $P_0/b$.

Remove small disjoint open disks about these preimages, each inside a triangle on which the map is affine and injective. Retract each punctured target face radially from its chosen point to its boundary, fixing the graph. Each inner circle now traces a face relator up to homotopy and orientation, by local degree $\pm1$. Cutting the punctured disk along arcs to the outer boundary expresses its outer loop as a product of conjugates of those circles in the graph. The boundary homotopy fixes the starting vertex by construction. This proves the claim.

\section{The computability obstruction}

For each trivial input word $v$ let $W(v)$ be its edge expansion after tree collapse. Combining the two estimates and letting $\eta$ tend to zero gives the uniform lower bound
\[
\inf_{f:\,\partial f=J(v),\ f(Q)\subseteq N_s^\F} A(f)\geq(b/C)a(W(v))
\]
where $J(v)$ denotes the encoded loop and $0\leq s\leq\epsilon$. No minimizing disk is assumed to exist. The same constant works throughout because the decoder was built on a neighborhood of the largest complex set. Suppose a total computable integer function bounded this infimum for all trivial words of each length, even just in the largest space. Multiplying by a fixed integer exceeding $C/b$ gives a computable upper bound on the required number of relations. Existence of that integer suffices since it can be hardwired.

\textbf{Why bounded relation area is decidable.}
By the van Kampen diagram lemma \cite[Ch.~V]{lyndon1977}, a freely reduced boundary word of length $\ell$ that is a product of at most $M$ conjugates admits a connected planar simply connected diagram with at most $M$ relator faces. Allow spurs and cut vertices. Each bounded face has perimeter at most three. Counting both sides of every edge, including bridges twice, bounds the edge count by $(3M+\ell)/2$. Thus one can enumerate finite connected plane maps up to this bound, with distinguished outer face, boundary start and oriented edge labels (inverse labels on reverse orientations). For example enumerate cyclic orders at vertices and retain spherical embeddings by Euler characteristic. Check the exterior word and all interior face words up to cyclic shift and inversion. The empty reduced word is accepted directly. Conversely a passing diagram certifies triviality by the same lemma.

Applying this finite test to the free reduction of $W(v)$ would decide the original word problem. This contradiction proves part 4, and it also applies to the more restrictive class of Lipschitz fillings, since finite-area Lipschitz witnesses exist for every trivial input. \hfill$\square$

\textbf{Why multiplicity matters.}
If area means only the Hausdorff measure of the image, the claimed strengthening would be false for these loops. All trivial inputs fill inside $J(|K|)$, of finite two-dimensional measure because $K$ is a finite two-complex and $J$ is Lipschitz. Parametric area measures repeated sheets and needs no restriction on mesh, speed, or regularity of the continuous disk.

\part*{II. Sharp filling laws and long-word uniformity}

\section{Exact geometric cost of a relation}

Write $A_s^\F(v)$ for the infimum in Section 6 and $a=a(W(v))$. Use the same fixed tree and triangular presentation. In particular this count refers to the expanded graph word, without changing presentations.

\begin{theorem}\label{result:3}
For every trivial word over either field, an optimal real Lipschitz disk attains
\[
A_0^\R(v)=A_0^\C(v)=2\pi c\,a.
\]
Throughout $0\leq s\leq\epsilon$, area is comparable to $a$ by fixed positive constants. More precisely, for sufficiently small $s>0$,
\[
(1-O(s^{1/4}))\,2\pi c\,a
\ \leq\ A_s^\F(v)\ \leq\
(1-\kappa\sqrt{s})\,2\pi c\,a.
\]
Here $\kappa>0$ and all constants are independent of the word. Section 9 sharpens the upper bound for a fixed choice of alphabet.
\end{theorem}

\textbf{Upper bound.} Identify $K$ with its spherical model by $x\mapsto x/\|x\|$. Each triangle becomes a positive octant of the unit two-sphere, of area $\pi/2$. For unit nonnegative $z$ on that model put $u=z\otimes z$ and write $J(z)=uu^*M$ by homogeneity. Within a face,
\[
\norm{J(z)-J(y)}^2=2c(1-\langle z,y\rangle^4).
\]
Indeed both tensor squares lie in the range of $P$. Thus lengths scale infinitesimally by $2\sqrt{c}$ and areas by $4c$.

Take a minimal product of $a$ conjugated triangle words. A polygonal disk with $a$ triangular holes maps piecewise linearly to the graph with the prescribed outer edge loop and each inner boundary traversing its corresponding triangle once. To see this, cut along paths from the outer basepoint to the holes. Map the paths to graph paths realizing the conjugators (use tree paths to reach each face basepoint). Order and orient the holes according to the product identity. The cut boundary is null in the graph since tree collapse identifies its fundamental group with the free group. Free edge cancellations give a piecewise linear extension, and identical cut sides glue. For $a=0$ use just that extension.

Cap each hole by its affine triangle in probability coordinates, then apply $J$ throughout. This gives the stated rational boundary timing by subdividing at breakpoints. The graph part contributes zero and each cap costs at most $2\pi c$. Indeed on each smooth piece, affine interpolation on shape-regular refinements converges in derivative by Taylor's formula, so its triangle sums converge to the integral of the two-dimensional Jacobian. The graph pieces have derivative rank at most one.

\textbf{Strict savings at positive slack.} On each octant fix the same smooth nonzero bump $0\leq\phi\leq1$ supported in its interior. Replace $J$ on each cap by $\lambda J$, where $\lambda=1-\alpha\phi$ and $\alpha=\sqrt{s/c}$. All seams and the prescribed boundary stay fixed. The new loss is $1+c(1-\lambda)^2$ by orthogonality, hence at most $1+s$. Since $\norm{J}^2=c$, the radial direction is perpendicular to the derivatives. Relative to the unit sphere metric $g$, the new metric is
\[
4c\lambda^2 g+c\,d\lambda\otimes d\lambda .
\]
Thus the area density relative to the original is $\lambda^2\sqrt{1+|\nabla_g\lambda|^2/(4\lambda^2)}=1-2\alpha\phi+O(\alpha^2)$ uniformly. The positive integral of $\phi$ yields the asserted saving after summation. Monotonicity extends strict improvement to every allowed positive slack when $a>0$.

\textbf{A sharp local readout.} Regard matrices as real Euclidean spaces throughout. For a unit complex vector $z$ let
\[
B(z)=(z\otimes z)(z\otimes z)^*,\qquad
V=\{B(z):\|z\|=1\}.
\]
This is a compact smoothly embedded complex projective space: the projector determines the line (partial trace gives $zz^*$), and $\norm{B(z)-B(y)}^2=2(1-|\langle z,y\rangle|^4)$. Consequently on horizontal tangents $\langle z,\dot z\rangle=0$ the derivative has norm $2\|\dot z\|$. In a tubular neighborhood let $\Pi$ be smooth nearest projection. Its derivative on $V$ is orthogonal projection onto the tangent space, hence at distance $d$ its norm is at most $1+O(d)$ by compactness and bounded second derivatives.

Set $L(Y)=YM^*/c$, of operator norm at most $1/\sqrt c$. For $Y$ optimal with first line $z$, symmetry forces its second line equal to the first and $L(Y)=B(z)$. For small $s>0$, every $Y\in N_s^\C$ with unit factors $z,b$ satisfies
\[
\norm{L(Y)-B(z)}=O(\sqrt{s}).
\]
Indeed for $u=z\otimes b$ the projection identity gives $\norm{Y-uu^*M}\leq\sqrt{s}$ and $\|(I-P)u\|\leq\sqrt{s/c}$. Section 2 gives $\|b-z\|\leq2\sqrt{s/c}$ after phase adjustment. Apply $L$ and use $L(uu^*M)=uu^*P$.

For $t>0$ smooth the modulus readout on $V$ by
\[
R_t(B(z))_i=\sqrt{|z_i|^2+t^2}.
\]
Its differential norm is at most $1/2$, since each smoothed modulus is 1-Lipschitz in its scalar argument and horizontal lifts have half the projector speed. Thus $R_t\Pi L$ has derivative norm at most $(1+O(\sqrt{s}))/(2\sqrt c)$ on a sufficiently small neighborhood of $N_s^\C$, uniformly in $t$. Its value at $Y$ differs from $(|z_i|)_i$ by $O(t+\sqrt{s})$: the partial traces of the two nearby projectors differ by $O(\sqrt{s})$, hence so do phase-aligned unit representatives by the rank-one projector distance formula.

\section{Recovering the full octant area}

Take $t=\sqrt{s}$ and $r=(s/c)^{1/4}$. On a compact neighborhood of the allowed set inside the preceding tube, approximate $R_t\Pi L$ by a piecewise affine map $U$ with value error and piecewise derivative error at most $\sqrt{s}$. For fixed $s$ this follows by interpolating on sufficiently fine regular grid simplices meeting the neighborhood, using uniform continuity of the derivative on a slightly larger compact set. No mesh condition is imposed on the filling.

Assume $A(f)<\infty$, since otherwise the lower bound is automatic. Take an arbitrarily close ambient piecewise affine approximant $g$ to a continuous filling $f$, with area sum at most $A(f)+\eta$ as in Section 4, requiring $\|U(g)-U(f)\|_\infty\leq\sqrt{s}$. At each domain point, if $z$ represents the first line of $f$ there, then
\[
U(g)_i=|z_i|+O(\sqrt{s})\quad\text{uniformly.}
\]
Set
\[
w_i=(U(g)_i-4r)_+,\qquad H=w/\|w\|.
\]
For sufficiently small $s$, positive entries require $|z_i|>3r$. Two such entries on a nonedge would give $|z_i b_j|>3r(3r-2r^2)>r^2$, impossible since the omitted norm is at most $r^2$. Also $\|w\|\geq1-O(r)$ by the triangle inequality. Thus $H$ maps into the spherical model, preserving boundary edge supports and prescribed breakpoint vertices.

Subdivide as in Section 4 so $w$ is affine on each triangle. Its radial normalization covers the spherical hull of the normalized corner vectors, contained in one face. If the three vectors are independent this parametrization is one-to-one with smooth interior inverse by barycentric rescaling. Otherwise the image lies on a great circle or is a point. On each piece the positive-part operation has norm at most one on derivatives and radial normalization has derivative norm $1/\|w\|$. The chain rule for two-dimensional Jacobians therefore bounds the sum of spherical image areas by
\[
\frac{1+O(r)}{4c}\,(A(f)+\eta).
\]
This follows by integrating on each triangle, including rank-deficient pieces with zero Jacobian. Equivalently the area factor is bounded by the square of the derivative bound after the affine map $g$.

Choose one ordinary interior point per octant as in Section 5, ignoring finitely many image arcs and degenerate images. The same puncture argument now uses spherical area $\pi/2$ per face. Consequently
\[
(\pi/2)a\leq(1+O(r))(A(f)+\eta)/(4c).
\]
Let $\eta$ decrease to zero and take the infimum. Every exact disk qualifies for every positive $s$, so passage to zero yields the sharp lower bound without interchanging a limit and an infimum. Sections 6 and 7 supply the remaining bounds. \hfill$\square$

\section{The sharp uniform slack exponent}

Write $K=\operatorname{sd}K_0$ for the subdivision in Section 2, where $K_0$ is the finite two-skeleton. Choose the basepoint and generator loops in the graph of $K_0$, then traverse each old edge as its two successive subdivided edges. This is a permitted fixed choice in Section 2. It changes neither the tensor nor the group. The preceding results continue to apply to arbitrary choices of edge representatives.

\begin{theorem}\label{result:4}
For this alphabet there are $k_1,k_2>0$ such that for every fillable word $v$ with $a>0$, every $0<s\leq\epsilon$ and either field,
\[
k_1 s^{1/4}\leq 1-\frac{A_s^\F(v)}{2\pi c\,a}\leq k_2 s^{1/4}.
\]
For $a=0$ the area remains zero. The strict saving can be realized by Lipschitz real competitors with unchanged boundary.
\end{theorem}

\textbf{Counting before subdivision.} Let $a_0$ be the minimal conjugated triangle count for the original loop in the graph of $K_0$, using any spanning tree of that graph. We claim $a=6a_0$.

Use the punctured polygon construction of Section 7 in $K_0$, before applying $J$. Each of its $a_0$ triangular caps subdivides into six small triangles. Removing a small disk in each small triangle and retracting the punctured small faces onto their boundaries gives a product of $6a_0$ conjugates in the subdivided graph as in Section 5. Thus $a\leq6a_0$.

Conversely take the corresponding graph-and-caps disk for $a$ in $K$. In each old face pick a small triangle occurring least often among its six types in this disk, counting both orientations. Choose a point in its interior. It has precisely that many preimages, all in cap interiors, since the rest maps to the subdivided graph. Summing gives at most $a/6$ preimages. Identify the subdivision with the old realization by the canonical piecewise affine homeomorphism. Puncture at these preimages and retract the old faces from the chosen points. The boundary was in the old graph, so the argument of Section 5 now gives $a_0\leq a/6$.

Consequently a minimum-area disk can be built in groups of six caps. More explicitly, use the old graph disk with $a_0$ holes, subdivide its caps and map each small triangle affinely to its probability simplex in $K$ before applying $J$. The old graph part uses the subdivided edges with the prescribed timing. Its cost is zero. Each group costs $12\pi c$ at zero slack by Section 7.

\section{Rounding one internal edge per group}

In each group choose two small triangles sharing an internal edge. Number the common vertices 1, 2 and the opposite vertices 3, 4 locally. The only missing pair is 3, 4 since the flag complex has dimension two. In the positive unit sphere the pair of octants has coordinates
\[
z(\theta,x,y)=\sqrt{1-x^2-y^2}\,(\cos\theta\, e_1+\sin\theta\, e_2)+xe_3+ye_4,
\]
with $0\leq\theta\leq\pi/2$ and $(x,y)=(t_+,(-t)_+)$, $-1\leq t\leq1$. We change only a strip away from the endpoints. Let $\psi$ be a fixed smooth nonnegative bump supported inside $(0,\pi/2)$, bounded by one and with positive integral. Put $r=(s/c)^{1/4}$ and $h(\theta)=r\psi(\theta)$. For $|t|\leq h(\theta)$ replace the two axes by the chord
\[
x=(h(\theta)+t)/2,\qquad y=(h(\theta)-t)/2.
\]
This agrees at both strip boundaries. Use $Y=B(z)M$ even off the complex. It has rank at most one, and Section 2 gives squared loss
\[
1+2cx^2y^2\leq1+ch^4/8\leq1+s.
\]
No outer cap edge of the pair changes. Thus the modifications glue independently with the rest of the disk.

\textbf{The area difference.} At $x=y=0$, the three coordinate derivatives of $B(z)M$ are orthogonal of length $2\sqrt c$. Indeed the derivatives of $z\otimes z$ use only diagonal and allowed entries there, so multiplication by $M$ scales the projector derivative norms by $\sqrt c$ on their span. The horizontal norm computation of Section 7 then applies. Uniform smoothness gives the metric $4cI+O(r)$ throughout the strip in $(\theta,x,y)$ coordinates. Originally the two parameter derivatives in these coordinates are orthonormal almost everywhere. After replacement they are
\[
(1,h'/2,h'/2),\qquad (0,1/2,-1/2).
\]
Since $h'=O(r)$, the area density changes from $4c+O(r)$ to $4c/\sqrt2+O(r)$. Integrating in $(\theta,t)$ saves per group at least
\[
8c(1-1/\sqrt2)\,r\int_0^{\pi/2}\psi(\theta)\,d\theta-O(r^2).
\]

\section{Uniformity and scope}

For clarity, these integrals bound the relaxed area of actual competitors. The spherical coordinates on either side of the seam are smooth nonsingular charts up to the seam on the modified compact patch. They are obtained from the affine probability triangles by radial normalization. The signed parameter $t$ glues continuously, and the chord rule is Lipschitz since $x=(\max(|t|,h)+t)/2$ and $y=x-t$. Thus each disk is Lipschitz, with no need for a common Lipschitz constant across words.

One may take $\psi$ positive on a single interval and zero outside it. Away from the finitely many seam and strip curves and the original triangulation edges the disk is piecewise smooth. Affinely interpolate it on shape-regular quasi-uniform refinements of a fixed triangulation of the polygon. Derivatives converge at almost every point by differentiability there and bounded shape ratios. They are bounded by a fixed multiple of the disk's Lipschitz constant. Dominated convergence gives convergence of triangle sums to the integral of the Jacobian, hence the required upper bound for parametric area. Change of variables on each half-strip justifies the coordinates used in Section 10.

The unmodified integral is $12\pi c\,a_0$. The leading coefficient of the saving in Section 10 is positive and independent of the group, orientation, and word. For sufficiently small $s$, summing over $a_0$ groups and dividing by $12\pi c\,a_0$ gives the lower bound on relative saving. The upper bound follows from Theorem 3. For larger $s$ up to $\epsilon$, keep the same competitor at a fixed sufficiently small $s_0>0$ and decrease $k_1$ by a factor $(s_0/\epsilon)^{1/4}$. The relative saving is at most one, so increasing $k_2$ to at least $s_0^{-1/4}$ suffices. This proves the theorem. \hfill$\square$

\textbf{Scope.} The exact zero-slack formula counts relations in the specified presentation. The sharp slack law uses the alphabet of Section 9 so that each filling can be arranged in complete subdivided faces. The next sections establish field equality and quantify the gain available from internal edges.

\section{Exact field equality at every slack}

The comparison admits a simpler general principle, independent of the presentation and the topology of the complex.

\begin{theorem}\label{result:5}
Let $T$ be any entrywise nonnegative real tensor of any finite order. At any fixed squared Frobenius loss threshold, the nonnegative rank-at-most-one sublevel is a 1-Lipschitz retract of the complex rank-at-most-one sublevel, and likewise of the real one. For any prescribed nonnegative boundary loop the infimal parametric filling areas in all three spaces agree, allowing infinity. Disk existence agrees as well.
\end{theorem}

\begin{proof}
Take entrywise moduli $P_+(Y)=|Y|$. On a pure tensor this takes the modulus of each factor, and it preserves zero. The reverse triangle inequality coordinatewise gives
\[
\norm{P_+(Y)-P_+(Z)}\leq\norm{Y-Z},\qquad
\norm{T-P_+(Y)}\leq\norm{T-Y}.
\]
It fixes all nonnegative arrays and therefore the required boundary.

For completeness we check contraction of the relaxed area directly. For an integer $n\geq2$ approximate scalar modulus by the maximum of the real projections onto $2n$ equally spaced directions in the plane. This nonnegative piecewise linear function is 1-Lipschitz and converges uniformly on bounded sets to modulus. Apply it coordinatewise to get $P_n$. Given finite-area $f$, choose uniform piecewise affine approximants $g_n$ with triangle sums at most $A(f)+1/n$ and uniform error below $1/n$, by the infimum and lower limit in Section 4. Then $P_n g_n$ converges uniformly to $P_+ f$. Subdivide each triangle into affine pieces of the composition. On every piece the image area can only decrease by the Lipschitz inequality, and the original affine image areas add under subdivision. Hence $A(P_+f)\leq A(f)$. The reverse comparison of infima follows by inclusion, since real approximants also serve in complex space.
\end{proof}

In this paper $M$ and all boundary vectors $x$ are nonnegative, so $J(x)$ is entrywise nonnegative too. The minimum losses already agree. Consequently, for every encoded word and every $s\geq0$,
\[
A_s^\R(v)=A_s^\C(v)=A_s^+(v).
\]
Here $+$ restricts every filling value to nonnegative rank-at-most-one arrays. This equality extends to the Lipschitz-disk infima considered separately, since the retraction preserves Lipschitz regularity. The undecidability gap still concerns the interval $[0,\epsilon]$.

\section{The limiting transverse problem}

We now improve the numerical lower bound on relative saving. The local calculation uses two nonnegative coordinates. In the chart of Section 10 put $x=rX$, $y=rY$, $r=(s/c)^{1/4}$. The loss constraint for that ansatz becomes $XY\leq1/\sqrt2$. In orthonormal coordinates
\[
u=(X-Y)/\sqrt2,\qquad v=(X+Y)/\sqrt2
\]
this is the corridor $|u|\leq v\leq F(u)=\sqrt{u^2+\sqrt2}$.

\begin{lemma}\label{result:6}
Let $d_L$ denote the infimal Euclidean length of rectifiable paths in this corridor from $(-L,L)$ to $(L,L)$. Then
\[
\lim_{L\to\infty}(2\sqrt2 L-d_L)
=D:=2\int_0^\infty
\left(\sqrt2-\sqrt{1+\frac{u^2}{u^2+\sqrt2}}\right)du.
\]
\end{lemma}

\begin{proof}
Write $p=F'$, $b=p/\sqrt{1+p^2}$ and $a=1/\sqrt{1+p^2}$. On the corridor define
\[
\Phi(u,v)=\int_0^u\sqrt{1+p(t)^2}\,dt+b(u)(v-F(u)).
\]
Then $\nabla\Phi=(a+b'(v-F),b)$. Since $b'\geq0$ and $b'F/a=F''F/(1+p^2)\leq1$, the first component lies in $[0,a]$. Thus the gradient norm is at most one. Integration along any rectifiable path bounds its length below by
\[
\int_{-L}^{L}\sqrt{1+p^2}\,du-2b(L)(F(L)-L).
\]
The correction is $O(1/L)$. Conversely the graph $v=\min(F(u),L)$ on $[-L,L]$ stays in the corridor and has length no greater than the integral. The positive deficit integrand is $O(u^{-2})$ at infinity. Subtraction gives the formula.
\end{proof}

Thus $D$ is the exact limiting saving in this planar problem. The lower estimate applies even to curves that reverse direction. We next use only the explicit graph competitor to obtain a bound on unrestricted filling area.

\section{A uniform coefficient from all internal edges}

For the alphabet in Section 9, write $A_s$ for the common infimum. Then
\[
\liminf_{s\downarrow0}\ \inf_{v:\,0<a(W(v))<\infty}
\frac{1-A_s(v)/A_0(v)}{(s/c)^{1/4}}\geq D.
\]
Here and below unfillable words have infinite relation count.

\begin{proof}
Fix $L>2$. In one old triangle the six small faces form a cycle around the barycenter, with six internal edges. On each edge choose the same smooth cutoff $0\leq\psi\leq1$ compactly supported in $(0,\pi/2)$ as in Section 10. The six closed supporting subarcs are disjoint. For fixed $L,\psi$ and sufficiently small $r$, their strips are therefore disjoint in the domain, even where the incident triangles are shared.

On $|t|\leq\sqrt2 Lr$ set $u=t/(\sqrt2 r)$ and take
\[
v=(1-\psi(\theta))|u|+\psi(\theta)\min(F(u),L),\qquad
(x,y)=r\left((v+u)/\sqrt2,(v-u)/\sqrt2\right).
\]
At the two ends and off the support these are the original axes. Convexity of each vertical interval preserves feasibility. The disk remains Lipschitz and the interpolation argument of Section 11 applies, with only finitely many extra break lines in $u$.

In parameters $(\theta,u)$ the transverse derivative has Euclidean norm $r\sqrt{1+v_u^2}$ in the $(x,y)$ plane and the longitudinal derivative there is $O_{L,\psi}(r)$. By the metric computation of Section 10 the area density is therefore $4cr\sqrt{1+v_u^2}+O_{L,\psi}(r^2)$. Convexity of $q\mapsto\sqrt{1+q^2}$ bounds the integrated saving per edge below by
\[
4cr\left(2\sqrt2 L-\operatorname{length}\bigl(\min(F,L)|_{[-L,L]}\bigr)\right)
\int_0^{\pi/2}\psi\,d\theta-O_{L,\psi}(r^2),
\]
where length means graph length. Multiply by $6a_0$ and divide by $12\pi c\,a_0r$. Take the lower limit first, then let the cutoff integral approach $\pi/2$ and $L$ tend to infinity. All errors after division are uniform in the word. Section 13 proves the assertion.
\end{proof}

The estimate does not exclude further savings across old faces or by disks outside the chart construction. We next compute the two extremal global coefficients.

\section{Sharp global envelopes}

Write $r=(s/c)^{1/4}$ and define, on fillable words of positive area,
\[
Q_r(v)=\frac{1-A_s(v)/A_0(v)}{r}.
\]
We use one fixed choice allowed in Section 2. Before subdivision attach a single filled triangle at the base vertex, otherwise disjoint from the old complex. This contractible addition preserves the fundamental group. Include its boundary and the reverse traversal as inverse letters representing the identity. Use the alphabet convention of Section 9 throughout. The old undecidable subalphabet remains available. This choice is made once, independently of slack and word.

\begin{theorem}\label{result:7}
For this fixed tensor and alphabet, over either field,
\[
\lim_{r\downarrow0}\inf_v Q_r(v)=D,\qquad
\lim_{r\downarrow0}\sup_v Q_r(v)=\tfrac32 D.
\]
The first limit is witnessed by one fixed letter. The second holds even without the extra triangle and letter for the Section 9 construction. The two limits distinguish extremal savings from a common word-independent asymptotic formula.
\end{theorem}

\textbf{A scalar cutoff with optimized slope.} Fix a large number $L$. Use the potential $\Phi$ of Section 13 and set
\[
P(X,Y)=\Phi((X-Y)/\sqrt2,(X+Y)/\sqrt2),\quad
X,Y\geq0,\quad XY\leq1/\sqrt2 .
\]
Its gradient norm is at most one. It vanishes when $X=Y$, and is nonpositive for $X\leq Y$ because the smooth formula gives $\partial_u\Phi=a-b'F+b'v\geq0$ for every $v\geq0$, even outside the corridor. For $X\geq L$ we have uniformly
\[
P(X,Y)=X-D/2+O(1/X).
\]
Indeed $Y=O(1/X)$, the integral in $\Phi$ differs from $\sqrt2u-D/2$ by an $O(1/u)$ tail and $v-F(u)=O(1/u)$. Choose a fixed sufficiently large $B$ and put
\[
\lambda_L=\frac{L}{L-D/2-B/L},\qquad
W(X,Y)=\min\{X,\lambda_L(P(X,Y))_+\}.
\]
Then $W=X$ for $X\geq L$, $0\leq W\leq X$, and $W>0$ requires $X>Y$. Its local differential bound is $\lambda_L$ on this corridor, by the displayed smooth formula and the active branches of the minimum and maximum.

\section{A weighted area estimate}

Take finite-area $f$ and the approximations $g,U$ of Section 8 at fixed small $r$. Put $x_i=(U(g)_i-r^{3/2})_+$. The $O(r^2)$ error there and $\|b-z\|\leq2r^2$ imply
\[
x_i\leq\min(|z_i|,|b_i|),\qquad
2x_i^2 x_j^2\leq r^4\quad\text{on every nonedge}.
\]
The latter uses both omitted entries. Write $y_i$ for the maximum $x_j$ over nonneighbors distinct from $i$, taking zero for the empty set. Use
\[
w_i=rW(x_i/r,y_i/r),\qquad H=w/\|w\|.
\]
Positive coordinates form a clique since $x_i>y_i$ for each. Also $w_i=x_i$ for $x_i\geq Lr$, and $\|w\|=1+O_L(r^{3/2})$: truncating the original readout costs $O(r^{3/2})$ in norm and changing the small coordinates costs $O_L(r^2)$ in squared norm. Thus $H$ is Lipschitz on the polygon and preserves the boundary edge supports and vertices.

We allow one refinement for the added triangle. For each of its six small faces let $i$ be opposite the outer edge $jk$ (an edge on the old triangle boundary after subdivision). If $x_j,x_k$ are both large we may use $x_i$ directly. Precisely, blend $w_i$ toward $x_i$ with weight rising linearly from zero to one as $\min(x_j,x_k)$ goes from $d=r^{2/5}$ to $2d$, clipped outside. Use the maximum of eligible weights for the same $i$. On the active region, every positive $x_\ell$ other than $x_j,x_k$ must complete that edge: a nonneighbor of either has original modulus $O(r^2/d+r^2)<r^{3/2}-O(r^2)$ by the omitted-entry bound, since $r^2/d=r^{8/5}$. The edge has only one completion. Thus the support remains a clique. The extra derivative from the blend is $O_L(r/d)=o(1)$ and occurs only when $x_i\leq Lr$.

On each open spherical face call a coordinate small if it is at most $T=(L+1)r$. Give the face a weight $\rho$ as follows:
\begin{enumerate}
\item With no small coordinates give weight one. With two or more give weight zero.
\item With just one small coordinate give weight $1/\lambda_L$, except that a small coordinate opposite an added outer edge gets weight one when both other coordinates exceed $3d$.
\end{enumerate}

\section{Accounting for multiplicity}

Give the graph weight zero. On the preimage of an open face with no small coordinates, the two-dimensional Jacobian of $H$ is bounded by $(1+o_L(r))J_2g/(4c)$, where $L$ is held fixed. Indeed the three active rows are unchanged after truncation, the normalization costs $1+O_L(r^{3/2})$ in operator norm, and the derivative bound before truncation is $(1+O(r^2))/(2\sqrt c)$ by Section 8. Inactive rows vanish almost everywhere on their zero sets.

With one small coordinate the same estimate holds with an extra factor at most $\lambda_L+o_L(1)$, or one in the full-weight exception. The two large rows are coordinate projections. The third row before normalization uses only its own coordinate and a maximizing nonneighbor, disjoint from the other two, with row norm at most $\lambda_L$ before the possible blend error. Hence the product of the two largest singular values is at most $\lambda_L+o_L(1)$. In the exception the blend is identically one locally. These chain-rule bounds hold almost everywhere: at ties of Lipschitz branches their derivatives agree almost everywhere on the tie set. Thus, reducing the weight $1/\lambda_L$ by $o_L(1)$ if needed to absorb the blend error, we have
\[
\int_Q \rho(H)J_2H\leq\frac{1+o_L(r)}{4c}(A(f)+\eta).
\]
By the Lipschitz area formula \cite[Ch.~3]{evansgariepy} the left side integrates multiplicity with this weight. In each face take the essential minimum $n_F$ of the preimage count. Almost every interior value has finite preimage consisting of differentiability points of full rank: null exceptional domain sets have null images and the area formula discards rank-deficient points. Choose such a value attaining $n_F$ in each face. Every preimage has local degree $\pm1$ by comparison on a small circle with the invertible derivative in face coordinates. Thus the puncture argument of Section 5 gives $\sum_F n_F\geq a$. For the extra letter alone each of the six added faces has $n_F\geq1$: collapsing the rest to the attachment vertex gives a disk in the added triangle with boundary winding once around each interior point.

Spherical area in a coordinate band $0<z_i\leq T$ on an octant is $(\pi/2)T$ by height integration. Two-band overlaps cost $O(T^2)$ near the vertices. For the outer-edge exception the uncovered end pieces cost $O(Td)=o_L(r)$. Consequently each face has weighted area at least
\[
\frac{\pi}{2}\left[1-j_F(L+1)(1-1/\lambda_L)r-o_L(r)\right],
\]
with $j_F=2$ for the six added faces and three otherwise.

\section{Matching the upper envelope}

Sum the weighted areas with multiplicities $n_F$, send $\eta$ to zero and use $A_0=2\pi c\,a$. Since $(L+1)(1-1/\lambda_L)\to D/2$, taking $r$ down to zero first and then $L$ to infinity gives
\[
\limsup_{r\downarrow0}\sup_v Q_r(v)\leq3D/2 .
\]
For the added letter $a_0=1$ by the triangle boundary and its nontriviality in the graph, hence $a=6$. Its six individual lower bounds give $\limsup Q_r\leq D$. Section 14 supplies the reverse lower envelope.

\textbf{Words with many paired edges.} For a fixed trivial word with $a>0$ let $n$ be its length in old graph edges. There is a planar minimal diagram with $a_0$ triangular faces over the old complex, allowing spurs and cut vertices. Here is a way to keep the graph labels before tree collapse. Present a group with one symbol per oriented old edge (reverse means inverse) and all triangle boundaries as relators. A product of $a_0$ conjugates in the graph gives the same number of conjugates in this free edge alphabet by reading paths, since graph homotopies reduce by backtracks. Conversely deleting tree letters gives the opposite inequality. Thus the two minimum counts agree. Use the planar diagram lemma, restoring boundary cancellations by spurs. Its labels map consistently to the old graph on the one-skeleton: at each vertex successive edge germs match vertex labels in their intervening triangular or exterior corner. The exterior reads the original composable loop.

No two incident faces fold onto the same old triangle across a shared edge. Such a cancellable pair could be removed by the usual diagram reduction \cite[Ch.~V]{lyndon1977}, contradicting minimality. After subdividing, each paired small edge therefore has distinct opposite vertices. There are at least $(3a-2n)/2$ paired small edges by counting sides. For a diagram with pinches, take a thin planar regular neighborhood, a disk since the diagram is contractible. Extend the map over the outer collar by projection to the boundary walk, including both sides of spurs, with vertex sectors constant. Equivalently use the mapping cylinder of the exterior walk, whose added annulus-like strips separate the boundary occurrences. This adds only graph-valued pieces; the outer walk can be retimed by a piecewise linear graph homotopy. The occupied face interiors and internal seams remain intact.

\textbf{Sharpness.} Apply the strips of Section 14 to every paired small edge. Their trimmed supports are disjoint for sufficiently small $r$ for this fixed diagram. The same computation gives
\[
\liminf_{r\downarrow0} Q_r(v)\geq (3/2-n/a)D .
\]
The ratios $a/n$ are unbounded by Section 6 and the bounded edge length per letter. Taking words with arbitrarily large ratios proves the remaining lower bound on the supremum. \hfill$\square$

\section{Interpretation}

The endpoints describe different boundary data for the same tensor. One old triangle has a fixed boundary and six internal seams. For words with large relation count compared with boundary length, almost every small triangle side is paired with another triangle side. Counting each pair once gives up to nine seams per six triangles. The calibrated estimate prevents any larger leading relative saving, even for unrestricted continuous disks.

In particular the interval between the two constants cannot be replaced by one coefficient valid for all words. We next determine the individual limit using a planar pairing invariant. The special letter is needed here only to exhibit the lower endpoint. The upper envelope and all earlier undecidability statements use the original hard loops.

\section{The coefficient of a fixed word}

Work in the small triangles of $K$. Use the actual boundary edge walk of a fixed fillable word, including any backtracking. Put $a=a(W(v))>0$. We describe a finite invariant.

Draw $a$ disjoint triangular holes in a polygonal disk. Label each by a face of $K$, in either orientation. Mark one port on every hole side and on each boundary traversal. Join the ports in pairs by disjoint simple polygonal arcs in the punctured disk, interior except at their endpoints. Require identical unoriented edge labels at paired ports. Require also that each complementary region carries a single vertex label matching every incident corner and each side of every arc, with the two sides carrying the two distinct endpoints of its edge. In this description a port cuts its side into two segments labelled by the adjacent corners. Call such a system a pairing. Count one internal pair whenever both ports are on holes. Let $p(v)$ be the maximum count.

\begin{theorem}\label{result:8}
For every such fixed word, over both fields, the limit exists and equals
\[
\lim_{r\downarrow0}\frac{1-A_{cr^4}(v)/A_0(v)}{r}
=D\,\frac{p(v)}{a}.
\]
The statement uses no special choice of edge representatives. The convergence asserted here is pointwise in the word.
\end{theorem}

\textbf{Pairing facts.} The graph disk with holes from Section 7 gives a pairing by taking preimages of generic interior edge points under its piecewise linear graph map. These are arcs and circles. The complementary labels follow by cutting the graph at those points. Closed curves can be retained temporarily. They can be eliminated as follows. For an innermost circle, interchange the side adjacent to its interior with the outside label by deleting the circle only if the interior contains no holes. In fact a circle enclosing holes is impossible at minimum count: its constant image permits filling the corresponding subdisk by a constant, contradicting the count by Section 5. The same argument applies whenever a circle maps to a contractible tree.

Conversely, thicken the arcs to disjoint bands mapping across their labelled edges, with the longitudinal direction constant. Map remaining regions to their vertices, adjusting edge timing on collars. Cap the holes by their faces. This realizes the pairing. Two internally paired holes cannot carry the same face: the two triangles and their connecting band form a disk whose exterior word cancels in the graph (the common sides have opposite orientations). Replacing it by a graph disk removes two faces. A single hole has no repeated edge. Thus each internal pair has distinct opposite vertices.

\section{Realizing the saving}

The maximum is over a finite set of possible counts. It can also be found by enumerating finite combinatorial embeddings. Include the polygon boundaries and pairing arcs as graph edges, subdividing at ports. Cap the boundary circles and record the rotation orders of each connected component, with the caps as specified faces. For disconnected graphs one can add at most one fewer connecting arc than components in complementary regions to make the graph connected, then forget these auxiliary edges. Such connecting arcs exist by joining components incident to a common region, subdividing edges at endpoints if needed. Spherical embeddings are tested by Euler characteristic, and region labels are checked after forgetting the connectors. Thus no bound on polygonal bend counts is needed.

In a maximizing pairing put the caps in probability coordinates as in Section 7. For clarity about the band maps, use a boundary collar of each cap in the graph to retime each side so that only its band attachment interval traverses the edge. Near any fixed compact interior subarc of the target edge we can take the entire passage from one cap to the other to be a rectangular product over that subarc, with constant values along each crossing fiber. Indeed use linear interpolation between the two monotone side timings, strictly increasing over interior edge values, and use the edge value as longitudinal coordinate there. This is bi-Lipschitz on compact interior subarcs with piecewise linear timings of positive slope on their moving parts. The rest of the collar is graph-valued.

Apply Section 14 on the two half-strips of each paired cap. At their central line $t=0$ they prescribe identical new values. Extend these values constantly across the corresponding product fibers of the band and collars, keeping edge values unchanged off the cutoff support. This extension factors through one parameter and costs zero area. All remaining graph pieces are unchanged. The finitely many modified strips are disjoint for fixed cutoffs and sufficiently small $r$. The resulting Lipschitz disk has the original boundary. The area estimate follows by the same affine interpolation argument as in Section 11, using almost everywhere differentiability for Lipschitz pieces \cite{evansgariepy}.

Each paired strip saves asymptotically at least $4cr(\pi/2)D$ in the iterated cutoff limits of Section 14. Dividing by $2\pi c\,ar$ yields
\[
\liminf_{r\downarrow0}Q_r(v)\geq Dp(v)/a.
\]
We prove the opposite inequality by extracting pairings from transverse slices. The pairing may vary from slice to slice. Its internal count is always bounded by the same maximum.

\section{Separating the face interiors}

Take disks within $o(r)$ of the area infimum, and approximants with error in area $o(r)$ as in Sections 8 and 16. Use the piecewise affine nonnegative vector $x$ of Section 16, before its scalar cutoff. With $J_2$ denoting the area Jacobian, the previous derivative and norm estimates give
\[
\int_Q J_2x\leq (1+O(r^2))(A_s(v)+o(r))/(4c),\qquad
\|x\|=1+O(r^{3/2}),\qquad x_ix_j\leq r^2/\sqrt2
\]
on nonedges for the last inequality. Boundary supports lie in the prescribed edges, and breakpoint vectors are supported on their prescribed vertices.

Use a different decoder $H=w/\|w\|$, setting $w_i=0$ for $x_i\leq r$, $w_i=2(x_i-r)$ up to $2r$, and $w_i=x_i$ thereafter. The support is a clique. Its norm before normalization is $1+O(r^{3/2})$. In each octant call the region with all three spherical coordinates greater than $T=Lr$ the core, with fixed $L>5$. There all three surviving coordinates are unchanged before normalization. Thus $J_2H\leq(1+O(r^{3/2}))J_2x$ over the cores.

Let $n_F$ be the essential minimum of multiplicity on the core of face $F$. As in Section 17, $\sum_F n_F\geq a$. Each core has area $\pi/2-3(\pi/2)T+O(T^2)$ by the band calculation there. Since $\int J_2x\leq(\pi/2)a+o(1)$, integrality gives $\sum_F n_F=a$ for sufficiently small $r$ with this word fixed. Moreover the total integrated multiplicity in excess of these minima on the cores is $O_{v,L}(r)$. We may therefore choose a generic center in a fixed small neighborhood of each face barycenter with exactly $n_F$ preimages. These can be chosen off all images of subdivision edges and rank-deficient pieces. The map is radial normalization of affine pieces, so each such preimage has a neighborhood mapped homeomorphically onto a neighborhood of the center.

The core contribution alone is at least
\[
\int_{H^{-1}(\text{cores})}J_2x
\geq a(\pi/2)(1-3Lr)-o_{v,L}(r).
\]
The missing first-order term will be recovered by slicing outside the cores.

\section{Spokes and preimage arcs}

Fix $0<\beta<\pi/4$. For each unoriented edge $ij$ fix an ordering and choose one angle $\theta_{ij}\in[\beta,\pi/2-\beta]$. Mark the corresponding point on the positive quarter-circle from $e_i$ to $e_j$. On edges without incident faces retain the mark alone. In each incident face join this mark to its chosen center by a spoke. Near the edge use the constant angle $\arg(H_i+iH_j)=\theta_{ij}$ until the third coordinate exceeds $T$. Continue the three spokes disjointly to the center except for their common endpoint, inside the core.

Here are details ensuring regularity. Use probability coordinates obtained by dividing by the coordinate sum. Run straight constant-ratio segments to the sides of a smaller concentric triangle with each probability coordinate at least $q$, for a fixed sufficiently small $q$ depending on $\beta$. The third probability coordinate first reaches $q$ while the other two exceed $q$. From these three distinct landing points use straight segments to the interior center. The inner triangle lies in the core for small $r$.

The decoder in probability coordinates is piecewise projective with positive denominator. Subdivide at breakpoints and attach a graph-valued annulus retiming the decoded boundary to the original edge walk. In probability coordinates this annulus can be taken piecewise projective on triangles: on the inner rim retain the affine homogeneous vertex data $w$, on the outer rim use the prescribed vertices and interpolated edge values, and interpolate homogeneous data on the collar triangulation before dividing by their sum. Each cell stays within one edge.

For almost every angle tuple the preimages of the spokes, cutting out small neighborhoods of center preimages, are disjoint arcs and possibly circles. To see this, avoid marks at images of vertices and avoid segments through image vertices or coinciding with image edges in face interiors. Bends can be chosen off rank-deficient images and image edges by a generic choice of $q$ and angles (or a small move of each bend along its constant-ratio ray). In full-rank cells inverse segments are straight in projective coordinates. In rank-one cells transverse crossings give ordinary line segments. Across an edge mapped to the graph, all incident spokes meet the same mark, so a transverse preimage continues across that edge regardless of the incident face labels. Constant cells are avoided. These observations also apply in the annulus.

Choose tiny polygonal neighborhoods around the center preimages, each inside one full-rank cell and meeting each of the three terminal spokes once on its boundary. The three sectors at the target center correspond to the three vertices, and along any face edge these labels agree on each side of its mark across all incident faces. Each component away from the holes maps into the tree of spokes of a single edge, truncated before the face centers. Closed components enclosing holes contradict minimality by filling their images in that tree, which avoids every chosen center, and applying Section 5 to the remaining preimages. Remove the others innermost first. Complementary sectors carry the vertex labels cut out by the spokes, so the remaining arcs give a pairing of the $a$ holes with the prescribed boundary as in Section 20.

\section{Charging transverse length}

In the original polygon, for an edge $ij$ consider the band where $H_i,H_j>0$, the angle $\theta=\arg(x_i+ix_j)$ is in the trimmed interval, the other decoded coordinates have norm at most $T$, and $x_i,x_j$ are at least $\sin(\beta)/2$. Use the part where the decoded angle agrees with $\theta$ (automatic for small $r$). Distinct edge bands are disjoint and outside the cores up to their boundaries. On a band all coordinates outside $ij$ are $O_L(r)$ since $w=x$ above $2r$. Hence $x_i^2+x_j^2=1+O_L(r^{3/2})$. The coarea formula \cite{evansgariepy} gives
\[
\int_{\rm band}J_2x\geq
(1-O_L(r^{3/2}))\int_\beta^{\pi/2-\beta}\ell_{ij}(\theta)\,d\theta,
\]
where $\ell$ sums the lengths traced by $x$ along domain level sets in the band, counting repetitions. Indeed along a unit level tangent the image derivative is orthogonal to the angular direction in the $ij$ plane. The derivative along the normal has angular component of magnitude $\sqrt{x_i^2+x_j^2}\,|\nabla\theta|$. Their parallelogram area gives the inequality, with critical points contributing a nonnegative remainder.

An arc joining holes starts and ends in cores of different faces incident to its edge. At every core crossing the opposite coordinate $x_k$ is $T(1+O(r^{3/2}))$. Outside the cores its image follows the constant-angle segments or the edge mark, so it lies in the corresponding band or auxiliary annulus. There are finitely many excursions by piecewise projectivity (a segment on the threshold can be treated as part of the band).

Between the two centers the arc can make several excursions out of the band. Each such excursion is on a single face spoke, and returns to the same side of the band. Record the successive core-side labels including the initial and final ones. At some consecutive pair the label changes. Between that pair the arc stays in the band and the two transverse coordinates for their distinct labels satisfy the corridor constraint after division by $r$. The potential of Section 15 takes values at least $L-D/2-O(1/L)-o(1)$ and at most its negative at opposite ends, by antisymmetry. This costs length at least $r(2L-D-O(1/L)-o(1))$.

\section{Boundary charges and the limit}

An internal arc can also enter the auxiliary annulus. There the preceding length argument needs a convention: on the annulus set all transverse coordinates for its edge to zero. This agrees with their actual boundary values wherever the arc enters or leaves, because there it meets the interior mark of that edge. Thus the transverse path is continuous, and its length is charged entirely inside the polygon. Equivalently, if the selected segment touches the annulus, the two end portions separately cost at least $T(1+O(r^{3/2}))$ each by displacement to zero.

For an arc from a hole to the exterior use its last exit from a face core before reaching the exterior. The remaining arc stays in the band or annulus and reaches transverse zero. It costs at least $r(L-o(1))$ inside the polygon. Arcs between exterior ports require no charge. The estimates apply to the disjoint arcs themselves; deleting empty circles in the pairing argument changes none of these arcs.

If there are $p'$ internal arcs there are $3a-2p'$ hole-to-boundary arcs. Summing the level lengths over the angle tuple gives at least
\[
r\bigl[3aL-p(v)(D+O(1/L))-o_{v,L}(1)\bigr],
\]
since $p'\leq p(v)$. Average over independent uniform angles on the trimmed interval and apply Section 24. Each edge integral is its expectation times $\pi/2-2\beta$. Together with the core estimate this yields
\[
\int_Q J_2x \geq \frac{\pi}{2}a-r\left[6aL\beta+\frac{\pi}{2}p(v)(D+O(1/L))\right]-o_{v,L,\beta}(r).
\]
Using Section 22 and dividing by $(\pi/2)ar$ bounds $\limsup Q_r(v)$ by $12L\beta/\pi+(p(v)/a)(D+O(1/L))$. Send $\beta$ to zero for fixed $L$, then $L$ to infinity. Section 21 gives equality. \hfill$\square$

\textbf{The upper endpoint is not attained.}
If all hole ports were internally paired, the exterior ports would form a noncrossing matching in the full disk after ignoring the holes. Each matched pair traverses the edge in opposite directions by the region labels. Removing successive adjacent matched pairs freely reduces the entire walk to the empty walk, contradicting $a>0$. Hence $2p(v)\leq3a-1$. The lower endpoint is attained by the extra letter, while Section 18 gives fixed words with coefficients arbitrarily close to $3D/2$.

The formula distinguishes the unrestricted continuous optimization from the finite calculation on each promised fillable word. One can search for $a$ using Section 6 and then enumerate the pairings. This procedure need not terminate on an unfillable input. The next result gives a uniform estimate by allowing competing triangle counts.

\section{Uniform approximation across all words}

At fixed positive slack a comparison restricted to exactly $a$ triangles needs justification. We retain the triangle count in the minimization. Allow the pairings of Section 20 to have any number $h$ of holes, and let $p$ count their internal pairs. Each pairing gives a disk by the band construction, so $h\geq a$. Call a pair folded if it joins holes with the same target face. Define
\[
E_r(v)=\min_{\text{pairings without folds}}\{h-Drp\},
\qquad r=(s/c)^{1/4}.
\]
The symbol $h$ here counts holes and is unrelated to the mesh tolerance in Section 1.

\begin{theorem}\label{result:9}
There exist $C,r_0>0$ depending only on the fixed construction such that for every fillable word with $a>0$, either field and $0<r<r_0$,
\[
\left|\frac{A_{cr^4}(v)}{2\pi c}-E_r(v)\right|\leq Car^{4/3}.
\]
Only counts $a\leq h\leq a/(1-3Dr/2)$ need be searched. In particular there are constants $C_1,C_2>0$ such that if $ar<C_1$ and $r<r_0$ then
\[
|Q_r(v)-Dp(v)/a|\leq C_2 r^{1/3}.
\]
\end{theorem}

The search range follows from $p\leq3h/2$ and a minimum-hole pairing of cost at most $a$. Such a pairing has no fold by Section 20. If $(a+1)(1-3Dr/2)>a$, only $h=a$ can minimize, giving the second assertion from the first. Finiteness for each count follows from Section 21. This is a mathematical minimum over finite data, without assuming an oracle for comparing arbitrary real inputs.

\textbf{Scales.} Take
\[
L=r^{-1/3},\qquad T=rL=r^{2/3},\qquad \beta=100T.
\]
All estimates below are for small enough $r$. The error budget per face is $O(T^2)$ since $r/L=T^2=r^{4/3}$. Constants are independent of the word and diagram. We give both directions because controlling just the explicit rounded surfaces would leave arbitrary continuous competitors untreated.

\section{Uniform construction and cancellation}

\textbf{Realizing a pairing.} In each cap use Section 14 with a cutoff supported in $[\beta,\pi/2-\beta]$, equal to one on $[2\beta,\pi/2-2\beta]$, monotone in each transition. The strip width in the opposite spherical coordinate is $\sqrt2T$. The two edge coordinates in its support exceed $\sin(\beta)/2>\sqrt2T$, so these strips are disjoint within each cap. The collars and bands of Section 21 transmit the new seam values at zero area cost regardless of how narrow the bands must be.

In the notation of Section 14, $|v_u|\leq1$ almost everywhere because both profiles are 1-Lipschitz. The longitudinal change in $(x,y)$ has magnitude at most $r|\psi'|\,|v_{\rm graph}-|u||$, where $v_{\rm graph}=\min(F(u),L)$. This is $O(T|\psi'|)$, uniformly bounded and supported on angle intervals of total length $O(T)$ using $|\psi'|=O(1/\beta)$. In the seam metric $4cI+O(T)$ the transverse speed is $O(r)$. Thus replacing the metric by $4cI$ and dropping the longitudinal change makes an integrated error at most
\[
O\left(rL\left[T+T\int|\psi'|\,d\theta\right]\right)=O(T^2)
\]
by the triangle inequality for exterior products. The finite corridor deficit is $D+O(1/L)$ by Section 13, and the cutoff integral differs from $\pi/2$ by $O(T)$. Each internal pair therefore saves at least $2\pi cDr-O(T^2)$. Since a minimizing pairing has $h\leq2a$, summation proves the upper bound.

\textbf{A cancellation estimate.} For an arbitrary pairing let $b$ count folds and give it temporary cost
\[
H=h-Dr(p-b)-2Tb.
\]
Then $H\geq E_r(v)$. Indeed eliminate a folded pair of holes together with its connecting band. A thin disk around them has four remaining ports, two for each of the other face sides. In cyclic order the labels read $e,f,f^{-1},e^{-1}$ up to orientation and cyclic shift. Match the adjacent inverse pairs inside this disk. The matching respects all region labels and splices the remaining arcs. Newly closed curves can be erased, together with their enclosed holes if any, assigning the exterior label to the cleared region. This last operation is needed only for circles with no ports left on them. The next section records the cost accounting, including nested components.

\section{Extracting a diagram at variable count}

The surgery removes two holes, changes at most five old pairs incident to them, and loses a discount at most $2T$ per such pair for small $r$. Arcs disjoint from the surgery retain their discounts unless enclosed by an erased circle. If $k$ further holes are erased, at most $3k$ further pairs are lost, since nothing inside a closed circle reaches the exterior boundary. Use outermost circles first. The total cost change is bounded above by
\[
-(2+k)+2T(5+3k)<0.
\]
New discounts can only help. The replacement is performed inside a thin neighborhood meeting the remaining arcs only in their port stubs. Any discarded circle has one consistent exterior vertex label by the edge and side rules. Iteration ends with a pairing without folds, proving the estimate.

\textbf{Core count.} Take a disk and approximants as in Section 22 with combined additive area error at most $aT^2$ in units of $2\pi c$; we may approximate the infimum arbitrarily closely. Write $I=\int_Q J_2x$. The same estimates give
\[
I\leq A_s(v)/(4c)+O(aT^2),\qquad
\int_{H_{\rm dec}^{-1}(\text{cores})}J_2x
\geq h_*(\pi/2)(1-3T)-O(h_*T^2).
\]
Here $H_{\rm dec}$ is the Section 22 decoder and $h_*$ is the sum of the essential minimum multiplicities on the cores of height $T$. Indeed the Jacobian distortion there is $1+O(r^{3/2})$ independently of $L$, and $r^{3/2}\leq T^2$. The band overlaps cost $O(T^2)$. Since $A_s(v)\leq2\pi ca$ we have $a\leq h_*\leq2a$ for small $r$.

We need no central-location assumption on points realizing these minima. Each core is open and convex in probability coordinates: the inequalities are $z_i>T\|z\|$ for probability vectors $z$. Choose a generic minimum-multiplicity point anywhere in each core. For each edge mark in the trimmed interval run the constant-angle ray to the core boundary of its incident face, then slightly beyond into that core. The other two coordinates there exceed $T$ since $\sin\beta$ is much larger than $T$. Connect the landing points to the center inside the core. One precise way to keep the spokes disjoint is to use an inner core of height $T'>T$ containing the chosen center, with $T'$ arbitrarily close to $T$. Stop the rays at its boundary and use straight segments to the center. These lie in the open inner core except at the landing points.

\section{The uniform lower bound}

The generic choices in Section 23 remain available by varying $T'$ slightly and excluding null sets of angles. The probability-coordinate segments are still straight. We obtain the same arcs, possibly with closed components. Ignore the interiors of outermost circles and relabel the cleared regions by their exterior vertex. Discarding those holes leaves $h\leq h_*$ and a genuine pairing: a closed preimage curve separates sectors of a single edge with consistent side labels, and no port arc from its interior crosses it. The arcs kept are unchanged, so their coarea costs are still valid. In particular $h\geq a$.

For each generic tuple of angles write $p,b$ for the internal and folded counts of the retained pairing. The estimates in Sections 24 and 25 hold with the following uniform errors.
\begin{enumerate}
\item On the band the length of the $ij$ projection is $1+O(T^2)$ since the other coordinates are $O(T)$ and $\|x\|=1+O(r^{3/2})$. The coarea comparison thus loses only $O(T^2)$ in relative factors.
\item At a core exit the transverse coordinate is $T(1+O(r^{3/2}))$. A hole-to-exterior arc costs at least $T-O(T^2)$. A nonfolded internal arc costs at least $2T-Dr-O(T^2)$ by Section 24, since the tail error is $O(r/L)$ and $Tr^{3/2}=O(T^2)$. For a fold use zero.
\end{enumerate}
Consequently the sum of sliced lengths is at least
\[
3hT-Dr(p-b)-2Tb-O(aT^2)\geq E_r(v)-h(1-3T)-O(aT^2).
\]
Use $h\leq h_*$ to replace $h$ on the right by $h_*$, independent of the angle tuple. This lower bound before the error term is at most $3h_*T$ since $E_r(v)\leq a\leq h_*$. Averaging and multiplying by the trimmed interval length therefore costs at most $O(aT^2)$ compared with using $\pi/2$; a negative lower bound needs no correction. Adding the core estimate gives
\[
I\geq(\pi/2)E_r(v)-O(aT^2).
\]
This proves the claimed approximation over all word lengths. \hfill$\square$

The uniform estimate uses a minimum of affine functions of $r$. We now show why replacing that minimum by the single line $a-Drp(v)$ cannot give an $o(ar)$ error uniformly over all words. The fixed-word formula and both sharp envelopes are unchanged.

\section{Maximal failure of uniform convergence}

Keep the fixed complex and alphabet of Section 15, with the added triangle attached at the base vertex. For a fillable word of positive area let
\[
q(v)=Dp(v)/a(v),\qquad a(v)=a(W(v)).
\]
Recall that $r=(s/c)^{1/4}$ and $Q_r$ measures the relative saving divided by $r$. Theorem 8 says $Q_r(v)\to q(v)$ for each fixed word.

\begin{theorem}\label{result:10}
Over either field,
\[
\lim_{r\downarrow0}\sup_v|Q_r(v)-q(v)|=D/2.
\]
The supremum ranges over all fillable words of positive area. There is a sequence $v_j$ with $a_j=a(v_j)\to\infty$ and $q(v_j)=D$ such that for any $r_j\downarrow0$ with $a_jr_j\to t\in[0,\infty]$,
\[
\lim_j Q_{r_j}(v_j)=
\begin{cases}
D,&0\leq t\leq24/D,\\
3D/2-12/t,&24/D<t\leq\infty,
\end{cases}
\]
where $12/\infty=0$. The sequence need not depend on the chosen scales.
\end{theorem}

\textbf{The two blocks.} Write $u$ for the added triangle letter. Let $w$ be a fillable word in the original alphabet with $b=a(w)>6$, and let $n$ count its old edge traversals. The count $b$ is unchanged by adjoining the triangle: collapse the added complex to the attachment vertex to erase all its face relations, and conversely retain any old filling. Section 9 gives $6\mid b$. Put
\[
m=b/6-1,\qquad v=u^mwu^{-m}w^{-1},\qquad A=12m=2b-12.
\]
Inverses reverse the actual boundary paths. Both blocks are null in the complex. The point of this order is that a band connecting the two copies of one block separates the two copies of the other.

Filling each copy of the added triangle separately uses $A$ small faces. The two remaining $w$ paths cancel in the graph. More precisely, take triangular cap disks for the $2m$ letters and a graph homotopy cancelling the residual backtracking word, as in Section 7. Hence $a(v)\leq A$.

\section{A boundary dichotomy}

Consider any pairing for $v$ with $h$ holes and $p$ internal pairs, as in Section 26. Each of the two $u$ blocks contributes $6m$ exterior ports. Call an arc joining those blocks a bridge.

\textbf{No bridge.} A port of either $u$ block cannot pair with a port of $w$ or its inverse, since the edge alphabets are disjoint. It cannot pair within its own block either: every occurrence of each boundary edge has the same orientation there, whereas a band between exterior ports requires opposite orientations by the two region labels. Thus all $12m=A$ such ports pair to holes. Each small triangle incident to the added boundary has only one such side, so these require at least $A$ distinct holes. Counting hole ports gives
\[
h\geq A,\qquad 2p\leq 3h-A.
\]

\textbf{A bridge exists.} Use the graph-and-caps realization of Section 20, keeping the middle line of the bridge band constant at an interior point of its edge. Cut the disk along this arc. The two resulting disks partition the holes, and their exterior boundaries contain respectively $w$ and $w^{-1}$, together with portions in the added triangle. Collapse that triangle to the base vertex. The boundaries become the two original walks up to pauses and cyclic starting points. Every remaining cap costs one relation, and the graph pieces still map into the graph. By the puncture argument each side needs at least $b$ holes, since reversing a word does not change its count. Therefore
\[
h\geq 2b=A+12,\qquad 2p\leq 3h.
\]
This cut uses only the topological pairing, with no metric assumption on the originating disk.

Together the two cases give $a(v)=A$ and $p(v)\leq A$. Equality in the pairing count follows already from the lower envelope and the fixed-word formula ($q(v)\geq D$). More directly, the six internal seams of each subdivided added triangle can be paired across those seams, using one hole per small face. This gives $p(v)=A$ and $q(v)=D$.

\textbf{The alternative filling.} Instead fill the two $w$ blocks and cancel the $u$ blocks. In terms of disks, compose the two based fillings with graph cancellation along thin bands. The boundary loop consists of a conjugated copy of $w$ and a reversed copy. A disk can be split into these two disks with a strip for the conjugating path, mapped constantly across its width, and constant vertex sectors. Graph collars restore the prescribed timing. The construction adds no area for the piecewise Lipschitz competitors of Sections 18 and 21.

\section{Computing the transition}

For precision, a pairing for the alternative filling can be read directly from the two minimal diagrams of Section 18. Put a hole inside each small face. Join its three ports through the three side midpoints to the opposite hole or to the exterior, labelling the intervening sectors by corners. Edge occurrences along a spur are paired to each other through the thickened edge; vertex neighborhoods have constant labels. Equivalently use the spoke construction in each triangle, extended across the boundary collar. This gives at least $(3b-2n)/2$ internal pairs in each copy. No pair folds by minimality. Place the two diagrams in successive boundary sectors for $w,w^{-1}$ and match the $u$ blocks by nested inverse pairs around the first sector. The common vertex is the basepoint, so the side labels agree. The combined pairing has $2b$ holes and at least $3b-2n$ internal pairs.

Since $1-3Dr/2>0$ for sufficiently small $r$, the two cases of Section 31 bound the finite minimum from below, while the two constructions bound it from above. With
\[
X=A-DrA,\qquad Y=(A+12)(1-3Dr/2),
\]
we obtain
\[
\min(X,Y)\leq E_r(v)\leq\min(X,Y+2Drn).
\]
Indeed in the first case $h-Drp\geq h(1-3Dr/2)+DrA/2$, minimized at $h=A$. In the second case use $h\geq A+12$. Theorem 9 now yields
\[
Q_r(v)=\max\left\{D,\frac{3D}{2}\left(1+\frac{12}{A}\right)-\frac{12}{Ar}\right\}
+O\left(r^{1/3}+\frac nA\right)
\]
uniformly in these blocks. Here the error includes the change from $Y$ to $Y+2Drn$ divided by $Ar$.

By Section 6 there are original trivial words $w_j$ with $b_j/n_j\to\infty$. Otherwise a constant multiple of the input length would bound their relation counts, since each generator has fixed edge length. Choose the sequence so $A_j=2b_j-12$ increases to infinity. Then $n_j/A_j\to0$ and the displayed estimate gives both branches, including the limiting cases $t=0,\infty$. Their intersection is $t=24/D$.

\section{Order of limits}

For every sufficiently small $r$ choose an index $j=j(r)$ tending to infinity with $A_j\geq r^{-2}$. The estimate of Section 32 gives $Q_r(v_j)\to3D/2$, whereas $q(v_j)=D$ identically. This gives a lower limit of at least $D/2$ for the supremum of the absolute difference. Theorem 7 puts all $Q_r$ in $[D-o(1),3D/2+o(1)]$ uniformly, and their pointwise limits belong to $[D,3D/2]$. This proves the reverse inequality and completes the proof. \hfill$\square$

\textbf{A sharp scale for the simpler formula.} Theorem 9 gives uniform convergence of $Q_r-q$ on words with $a(v)r<C_1$. For every fixed $t>24/D$ the family above violates convergence along $r_j=t/A_j$. Thus the scale $a(v)$ of order $1/r$ is where uniformity can first fail up to constant factors. The next section proves that $24/D$ is the sharp threshold for uniform convergence with this alphabet.

Equivalently, the two orders of taking the worst case and the small-slack limit give
\[
\sup_v\lim_{r\downarrow0}|Q_r(v)-q(v)|=0,\qquad
\lim_{r\downarrow0}\sup_v|Q_r(v)-q(v)|=D/2.
\]
The tensor, permissible loops, rank, and boundary convention are identical on both sides. The discrepancy comes from a change of filling. An alternative with twelve additional small triangles can use nearly all available side pairings. For a fixed word its extra cost eventually dominates as slack vanishes. Across words the gain from those pairings can dominate instead.

\section{The sharp threshold for uniformity}

Use the old-edge alphabet of Section 15 and set
\[
B_r(t)=\sup_{0<a(v)\leq t/r}|Q_r(v)-q(v)|,\qquad
G(t)=\max\{0,D/2-12/t\}\quad(t>0).
\]
The supremum is zero for an empty class. As before we consider fillable words.

\begin{theorem}\label{result:11}
For each $t>0$ we have $\lim_{r\downarrow0}B_r(t)=G(t)$. In particular convergence is uniform on $a(v)r\leq24/D$, including equality, and fails on $a(v)r\leq t$ for every larger fixed $t$. No extra free generator is required.
\end{theorem}

\textbf{A congruence for all competitors.} In any pairing without folds let $h$ count the holes. For each old face $F$ the six small face labels occur equally often, say $k_F$ times each. Indeed, the side shared by consecutive small faces lies in the interior of $F$. No exterior port has its label. There are precisely two incident small face types, and pairing to the same type would be a fold. Hence the corresponding two counts agree all around the cycle. Thus $h=6\sum_F k_F$.

On each old edge select one of its two halves. Count ports on selected halves modulo two, including both the exterior and holes. The total is even by matching. Each old boundary traversal contributes one, and each group of six contributes three. Thus for exterior length $n$ in old edges,
\[
h/6\equiv n\pmod 2.
\]
Minimum pairings are without folds, so any larger count in Theorem 9 satisfies $h\geq a+12$.

\textbf{Upper estimate.} In $E_r$ the minimum-count line gives $q(v)$ after subtracting from $a$ and dividing by $ar$. Every larger count costs at least $(a+12)(1-3Dr/2)$. Since $q(v)\geq D$, Theorem 9 yields
\[
|Q_r(v)-q(v)|\leq\max\left\{0,D/2-\frac{12-18Dr}{ar}\right\}+O(r^{1/3}).
\]
On $ar\leq t$ this is at most $G(t)+O_t(r^{1/3})$. Taking the words of Section 32 at $r_j=t/A_j$ gives the reverse upper-limit inequality. This proves the upper limit. Section 39 supplies the lower limit.

\section{Realizing every scale in one complex}

For a preliminary proof of the full limit in a special case, choose the initial presentation in Section 2 to have one additional free generator $z$ with no new relation. Equivalently wedge a simplicial circle at the base vertex of the original two-complex before subdivision. Use the circle and its reverse as generator paths. The old group embeds by the retraction collapsing the circle, so its undecidable word problem persists. Include the separate added triangle of Section 15 as before. This construction is fixed independently of $t$ and $r$.

Take the hard original words $w_j$ from Section 32, before adjoining the circle. Their counts $b_j$ are unchanged by the retraction. For each integer $k\geq1$ put
\[
W_{j,k}=(w_j z)^kz^{-k}.
\]
Its old edge length is $k(n_j+2\ell)$ with $\ell$ the length of the circle. Its small relation count is exactly $kb_j$. The upper bound fills the $k$ copies individually. For the lower bound use the covering obtained by unwinding the circle to a line and attaching a copy of the remaining based complex at each integer vertex, with the same subdivisions. Every graph-and-caps disk lifts because the disk is simply connected. The $k$ copies of $w_j$ occur in distinct levels. Retract to any one visited copy carrying such a loop by collapsing the rest to its basepoint. The boundary then reads $w_j$ up to pauses. Only caps at that level survive, so there are at least $b_j$ there. Summing over levels proves equality.

Fix $t>0$. Choose $j=j(r)\to\infty$ slowly enough that $rb_j\to0$, for instance the largest index with $b_j\leq r^{-1/2}$ in the increasing sequence. Choose
\[
k=\left\lfloor\frac{t/r+12}{2b_j}\right\rfloor.
\]
For small $r$ this is positive. In the construction of Section 30 use $W_{j,k}$ instead of $w$. Then $A=2kb_j-12$ satisfies $t-2rb_j<Ar\leq t$ and $k(n_j+2\ell)/A\to0$. The uniform estimate in Section 32 gives discrepancy tending to $G(t)$ along all small scales. This proves the limit assertion in this special case. \hfill$\square$

\section{Filling areas at every large scale}

We remove the free circle. The needed fact concerns the old simplicial two-complex, before subdivision and before adding the separate triangle. Count triangular relations after tree collapse as in Section 9. For an edge loop not based at the chosen vertex, transport it along a tree path; conjugation does not affect the count.

\begin{lemma}\label{result:12}
Suppose the ratios of minimum triangle count to loop length among nonempty null edge walks are unbounded in a fixed finite connected simplicial two-complex. For every large integer $M$ there is a null edge walk of length $o(M)$ whose minimum triangle count lies between $M$ and $M+o(M)$ (indeed exactly $M$ by Section 40). For any prescribed finite generating alphabet of based edge loops and their reversals, there are also words of edge length $o(M)$ and count $M+o(M)$.
\end{lemma}

All little-oh bounds refer to $M\to\infty$ for this fixed complex. They need not have effective moduli. In particular the proof uses finiteness of the worst filling cost at each fixed perimeter, without a procedure for computing it.

\textbf{Planar partition.} We use the following consequence of the planar separator theorem \cite{lipton1979}. In a planar graph with $N$ vertices and degree at most three, one can cut $O(N/\sqrt k)$ edges to obtain connected pieces of size at most $k$. Indeed recursively remove $O(\sqrt m)$ separator vertices in a component of size $m>k$, leaving components of size at most $2m/3$. Isolate the removed vertices and charge the incident cuts equally to the $m$ vertices. The charges on each descending chain sum to $O(1/\sqrt k)$ by geometric decay read backwards. Parallel edges cause no difficulty by simplifying for separation and counting original degrees for cost.

Take a minimum plane diagram as in Section 18 of area $N$ and perimeter $P$ with $P/N\leq M^{-2}$. Such diagrams exist by hypothesis; in particular $N\geq M^2$. The graph of triangular faces joined across sides is planar of degree at most three. Each of its connected components has an exposed side, so their number is at most $P$. Here a triangle has distinct vertices and sides by its simplicial labels. Spurs do not count as faces.

Put $k=\lfloor\sqrt M\rfloor$. Apply the partition and in each original component choose a spanning tree containing a spanning tree of every small piece. Root the resulting forest. From the bottom up detach the remaining subtree at a vertex as soon as its size reaches $M$. Each detached group has between $M$ and $3M$ faces, since at most three child remnants each have size below $M$. Fewer than $PM$ faces remain in the root remnants.

\section{Isolating a connected patch}

There are at most $N/M$ cuts of forest edges. Any small piece split between groups contains at least one such cut in its own spanning tree. Charging all edges of split pieces therefore adds at most $3kN/M$ cuts. Every other edge between groups was already counted by the partition. Consequently the sum of exposed side counts of the detached groups is at most
\[
P+O(N/\sqrt k+kN/M)=o(N).
\]
Since the groups contain $N-o(N)$ faces, one connected group of size between $M$ and $3M$ has $o(M)$ exposed sides.

Partition this group again at size $k$. The new cut count is $O(M/\sqrt k)=o(M)$. The adjacency graph of its pieces is connected. Accumulate pieces in connected order until reaching $M$ faces. Their union $S$ is side-connected and satisfies
\[
M\leq|S|<M+k,\qquad |\partial S|=o(M),
\]
where $|\partial S|$ counts exposed sides, including those facing unselected triangles. Split every vertex with disconnected incident sectors in the selected patch into one vertex per sector. This gives a connected triangulated planar surface with boundary, possibly with holes. Indeed the selected triangles lie in the plane, and locally the separated sectors can be drawn apart in arbitrarily small vertex neighborhoods. We keep the original identifications for gluing back.

\textbf{Interior growth.} We need to connect its boundary components at small cost in the intrinsic edge metric. For each fixed $K>0$ there is a fixed integer $R$ so large that every vertex of $S$ at distance greater than $2R$ from its boundary has at least $KR$ triangles touching its radius-$R$ vertex ball.

To prove this, set $H_i$ equal to the union of triangles touching a vertex at distance at most $i$ from the center. For $0\leq i<R$ its frontier edges have both endpoints at distance $i+1$, because an endpoint at distance at most $i$ would include both incident faces. No boundary vertex is reached. The frontier edge sets for different $i$ are disjoint. Their sizes sum to at most three times the number of faces of $H_R$. If that number is below $KR$, some frontier with $\lfloor R/2\rfloor\leq i<R$ has at most $\lceil6K\rceil$ edges.

\section{Short cuts between boundary components}

The mod-two boundary of $H_i$ decomposes into simple edge circuits. One encloses the center: a generic ray from a nearby point in its star to infinity crosses the boundary oddly, and the frontier misses the star for large $R$. The circuit lies entirely at interior vertices of $S$, so it is also a simple circuit in the original diagram. Its inside is a subdisk there, even if it surrounds holes of $S$. A planar simply connected diagram contains the insides of its simple circuits. This subdisk contains at least $\lfloor R/2\rfloor$ triangles up to an absolute constant factor: a shortest edge path to the boundary of $S$ stays inside until at least distance $i+1$, and each interior triangle contains at most three of its vertices.

The subdisk is minimum for its boundary word. Otherwise replacing it by a cheaper filling would contradict minimality of the original diagram. Let $F(l)$ be the maximum minimum area of null edge walks of length at most $l$, finite because the complex is finite. The upper bound $F(\lceil6K\rceil)$ contradicts the preceding lower bound for $R$ sufficiently large. This proves the growth assertion.

\textbf{Building a short network.} Choose a maximal set of vertices at distance greater than $2R$ from the boundary, mutually more than $2R+2$ apart. Their radius-$R$ face neighborhoods are disjoint, so at most $|S|/(KR)$ are chosen. Add every boundary vertex as a terminal. Each vertex now lies within $2R+2$ of a terminal. The graph of terminals joined at distance at most $4R+5$ is connected, by following paths in the surface graph and taking nearby terminals. Realize a spanning tree by shortest paths. The total number of edges used is at most
\[
(4R+5)\bigl(|\partial S|+|S|/(KR)\bigr).
\]
For fixed $K,R$ the first contribution is $o(M)$. Taking the upper limit after division by $M$ and then letting $K$ grow shows that the shortest network connecting the boundary components has length $o(M)$.

Contract each boundary component in this network together with the boundary edges, retain a tree connecting the contracted vertices and prune nonterminal leaves. Undo the contractions. Cutting on the resulting interior edges yields a disk. Indeed successive simple arcs joining different boundary components merge them and preserve connectedness in genus zero. At a branch the already cut tree becomes part of the merged boundary. The tree property after contraction allows this process to continue until a single boundary remains.

\section{Returning to the prescribed alphabet}

The slit disk uses all $|S|$ triangles and has perimeter $|\partial S|$ plus twice the cut length, hence $o(M)$. Its boundary requires exactly $|S|$ triangles. To justify replacement even with repeated boundary vertices, use the abstract cut disk as a domain. A cheaper graph-and-caps filling can be retimed to agree on each boundary traversal. It descends under the old boundary identifications because paired cut edges receive identical values and all copies of a vertex receive its original label. Gluing to the unchanged diagram would then give a cheaper filling of the original exterior loop. Equivalently, thicken pinches and spurs as in Section 18 and count caps by puncturing. This proves the edge-walk assertion.

Fix tree paths from the basepoint to every old vertex. Replace each directed edge with its based loop using these paths, then express the resulting fundamental group element by a fixed word in the prescribed generators. There are finitely many edges. The replacement costs bounded edge length and bounded triangle area per edge: the based edge loop followed by the inverse representative is null and has some finite filling. Adjacent tree paths cancel. The resulting word has length $o(M)$ and its count differs from $|S|$ by at most $o(M)$ by the two directions of replacement. This proves the lemma. \hfill$\square$

\textbf{Full limit without stabilization.} The old complex of Section 15 satisfies the hypothesis by undecidability. By Section 9 the words just produced have small counts $b=6M+o(M)$ and old edge lengths $n=o(M)$. Thus Section 30 gives $A=2b-12=12M+o(M)$ with $n/A\to0$. Fix $0<t'<t$ and choose $M=\lfloor t'/(12r)\rfloor$. Then $Ar\to t'$ and eventually $Ar\leq t$. Section 32 yields
\[
\liminf_{r\downarrow0}B_r(t)\geq G(t').
\]
Let $t'$ increase to $t$ and use continuity of $G$ together with Section 34. This proves the full limit for every original choice in Section 15, without any additional generator or effectiveness assumption. \hfill$\square$

\textbf{Uniformity of the profile.} In fact $\sup_{t>0}|B_r(t)-G(t)|\to0$. Extend both functions to zero by zero and to infinity by their suprema. Theorem 10 gives convergence at infinity. On the compact interval parametrized by $t/(1+t)$, the limit is continuous and the functions are nondecreasing in $t$. Choose a finite grid on which the oscillation of the limit in each cell is below any prescribed tolerance. Convergence at the grid points and monotonicity bracket the error everywhere by twice that tolerance for all sufficiently small $r$. This statement concerns the worst-case profile, consistent with the failure of uniform convergence for individual words.

\part*{III. Area-minimizing contractions and metric intervals}

\section{Exact area and a short optimal contraction}

The preceding argument can retain an entire sequence of minimum fillings. Count a triangle move as replacing one side of a triangle by the other two or conversely. Backtrack insertions and deletions cost zero. Length counts edges with repetitions. These are based walks, with the basepoint kept throughout.

\begin{theorem}\label{result:13}
In a fixed finite connected simplicial two-complex the following are equivalent.
\begin{enumerate}
\item Minimum triangle count divided by length is unbounded among nonempty null edge walks.
\item For every sufficiently large integer $M$ there is a contraction using exactly $M$ triangle moves, with maximum walk length $o(M)$, in which any two stages separated by $j$ triangle moves require exactly $j$ such moves to connect.
\end{enumerate}
The walks may all be based at one prescribed vertex. This statement is for edge walks; the passage to arbitrary fixed group generators in Section 39 need not preserve exact counts.
\end{theorem}

Here minimum moves agree with the triangular relation count: each move contributes one conjugated relation, and a product expression can be realized by graph backtracks and contracting the individual conjugated triangles.

\textbf{Exact selection.} In Section 37 take just enough faces from the last small piece to reach $M$ exactly. If there are preceding pieces, begin with a face touching them and grow in connected order. This costs at most $3k$ additional exposed sides. Sections 38 and 39 yield a minimum abstract disk with exactly $M$ faces and perimeter $o(M)$.

\textbf{A sparse connected graph.} Apply the planar partition of Section 36 to the face adjacency graph of this disk at size $\lfloor\sqrt M\rfloor$. Mark both endpoints of each primal side corresponding to a cut adjacency and every boundary vertex. The number marked is $o(M)$. Join them by a network of $o(M)$ edges. Indeed the interior growth proof of Sections 37 and 38 works in this minimum disk itself. Add the marked points to the terminal set there; at fixed $K,R$ this costs only $(4R+5)o(M)$ extra edges in the spanning-tree estimate. The same order of limits proves the claim.

Include the cut edges and the entire boundary in the network. The resulting connected plane graph $\Gamma$ has $o(M)$ edges. Each complementary region inside the disk contains at most $\lfloor\sqrt M\rfloor$ triangles: a path through the region between face interiors can avoid vertices and cross only edges outside the partition cuts.

\section{Sweeping one region at a time}

Choose a basepoint on the slit-disk boundary. Root a spanning tree of the planar dual of $\Gamma$ at the outside region. Process parent regions before their children. To open the next region remove the edge dual to its parent link and its incident triangle on the unprocessed side. Continue across that region by the same rule using an internal spanning tree of its triangles rooted at the first triangle. Such a tree exists by the path observation above. More formally the internal trees and the chosen inter-region links make one spanning tree of the full face dual including the outside.

At every step the chosen side is incident to the exterior on the processed side, and to the next intact triangle on the other. Removing that open triangle and side is an elementary collapse. On the exterior walk it replaces one edge by two. Delete dangling tree branches as backtracks, protecting the basepoint. The remaining complex is connected and contractible. Incidences of unprocessed triangles cannot be removed in the pruning.

We detail a length issue. Already processed regions can leave tree paths between vertices of $\Gamma$ that cannot immediately be pruned. To prevent this, use the following planar dual fact. In each region the internal edges not crossed by its triangle tree form a forest attached at single vertices of $\Gamma$. Indeed a cycle would separate interiors of triangles, contradicting connectivity of the tree. A simple path of such edges joining two boundary occurrences also separates the region, with triangles on both sides. For repeated boundary vertices use the abstract polygon obtained by separating boundary occurrences of a plane face. Its interior is a disk since $\Gamma$ is connected and contains the outside boundary. The same argument forbids a path joining two occurrences of one vertex. Thus all remaining internal branches of a completed region can be pruned, keeping their attachment vertices. Equivalently the triangle tree opens the region into a polygon with only hanging trees left in its interior.

After pruning, every exterior traversal uses an edge of $\Gamma$ or of the currently processed region, with at most two occurrences per edge. The bound $2|E(\Gamma)|+6\sqrt M$ also holds during pruning of that region. At the end only a tree remains. Contract it to the basepoint. A fixed connecting path and its reverse transport the whole sequence to any desired basepoint at bounded extra length.

If a stretch of $j$ triangle moves admitted a shorter replacement, splicing it into the contraction would violate the minimum count $M$. Conversely the stated short contractions force unbounded count-to-length ratios by taking initial walks. \hfill$\square$

Filling length, studied for example in \cite{gerstenriley}, measures the largest intermediate length needed for contraction. Here the quantifier is existence at every prescribed minimum area, with the additional requirement that the contraction spend no extra area.

\section{Exact intervals of tensor deformation costs}

Apply Section 40 directly to the subdivided complex $K$, where ratios are unbounded by Section 9. Use $J$ on its entire realization. For two based loops define their deformation cost to be the infimal parametric area of a continuous homotopy relative to the basepoint in the optimum set. The parameter square has the two loops on opposite edges and constant values on the other two.

\begin{theorem}\label{result:14}
For each sufficiently large $M$ there is a continuous contraction of nonnegative optimal tensor loops with a continuous nondecreasing progress function from 0 to $2\pi cM$, onto this interval. The deformation cost between any two of its stages equals the absolute difference of their progress values, over both fields. The intervening homotopy attains that cost. Every loop has Frobenius length $o(M)$ uniformly along the contraction.
\end{theorem}

These statements concern paths in the actual optimum set, allowing intermediate arcs beyond the finite input alphabet. Zero-cost pauses may have different parametrized loops. The theorem asserts an interval of costs, without identifying parametrized loops pointwise.

\textbf{Construction.} Map the edge contraction into the nonnegative spherical model. For a triangle move from $AB$ to $ACB$, replace $AB$ by two segments through a moving point running from the midpoint of $AB$ to $C$ in probability coordinates. Each half of the triangular face is covered once up to its boundary. Reverse for the reverse move. Use linear edge timings and piecewise smooth retimings to concatenate the moves. Retracting a backtrack and changing timings sweep only graph arcs. Apply $J$. Each stage has length at most a fixed constant times one plus the maximum walk length in Theorem 13, since $J$ has bounded derivative on the compact probability simplex.

Define progress by integrating the area Jacobian of this explicit sweep up to the stage. The homotopy is piecewise Lipschitz with finitely many smooth pieces; its Jacobian integral is $2\pi cM$ by Section 7. The interpolation argument of Section 11 bounds relaxed area above by the corresponding integral for every subinterval. In spherical coordinates before $J$, these integrals are divided by $4c$.

\textbf{Lower bound strategy.} One must account for arbitrary continuous competitors. Instead of assuming that relaxed area is additive under gluing, we compare preimage counts away from the two interface loops.

\section{Arbitrary continuous replacements}

Let the intervening progress be $d$. Take any finite-area replacement $f$ between the two stages, relative to the basepoint. Apply Section 8 to $f$ at auxiliary slack tending to zero. In the spherical model we obtain Lipschitz maps $H_j$ with
\[
\int J_2H_j\leq(1+o(1))(A(f)+o(1))/(4c).
\]
The boundary data converge uniformly to the prescribed spherical arcs. Indeed on every nonnegative stage value $J(z)$ the first line has unit modulus vector $z$ in spherical coordinates, and the errors before and after truncation tend uniformly to zero. On the constant basepoint sides the readout is exactly that vertex for small enough slack.

Join each approximating boundary loop to its prescribed loop by a collar in $K$ of uniformly vanishing width in the target. To see this explicitly, for two close unit nonnegative vectors take their coordinatewise minimum and normalize it. The common vector is nonzero for close pairs. Join each to it by normalized straight interpolation. Both paths stay in the respective supporting faces and move a uniformly vanishing distance. They fix the common basepoint.

Use the original spherical sweep before and after the replacement and insert these collars. Capping the constant end or regarding the other three constant outer sides as pauses gives a disk of the initial edge walk of count $M$. In every face omit a shrinking neighborhood of the two interface images containing the collar images. The omitted spherical area tends to zero since the two fixed loops are rectifiable. In the remainder choose a regular value of multiplicity at most the average there, counting the explicit pieces and $H_j$ together. As in Section 17, almost every point has finitely many preimages of local degree $\pm1$; all seams can be excluded. The collars give no preimages of the selected points. Section 5 then bounds $M$ by the total chosen multiplicity. Thus
\[
M(\pi/2-o(1))\leq\frac{2\pi cM-d}{4c}+\frac{(1+o(1))(A(f)+o(1))}{4c}.
\]
For fixed $M$ the limit gives $A(f)\geq d$, proving the theorem. \hfill$\square$

\part*{IV. Function-space universality}

\section{A function space inside one optimal face}

The preceding intervals admit an infinite-dimensional counterpart. Write $\Delta_s^\F$ for the infimal parametric area of a based homotopy through $N_s^\F$ with the two prescribed loops on opposite sides of the square. In this section the common basepoint lies inside an optimal face. The finite alphabet is used for the undecidability statements only.

\begin{theorem}\label{result:15}
For each $\delta>0$ the fixed tensor admits a family of nonnegative Lipschitz optimal loops $\gamma_f$, indexed by all real Lipschitz functions on $[0,1]$, with the union of their images of diameter below $\delta$. For either field,
\[
\Delta_0^\F(\gamma_f,\gamma_g)=\int_0^1|f(x)-g(x)|\,dx.
\]
The minimum is attained. For some $C,s_0>0$ depending on the patch but independent of the functions, and $0<s<s_0$,
\[
(1-C\sqrt s)\|f-g\|_1\leq\Delta_s^\F(\gamma_f,\gamma_g)\leq\|f-g\|_1.
\]
For each fixed distinct pair the saving is of order $\sqrt s$, with a pair-dependent lower constant. The two fields give identical infima at every slack.
\end{theorem}

\textbf{A rectangle of constant area density.} Choose one small face inside the separately attached triangle of Section 15. Denote its three vertices by 1, 2, 3. In its spherical interior take a closed rectangle with coordinates
\[
z=(\sqrt{1-h^2}\cos\theta,\sqrt{1-h^2}\sin\theta,h),\qquad
\theta=\theta_0+\alpha x,\quad h=h_0+\lambda y,
\]
where $0\leq x\leq1$, $-1\leq y\leq1$ and $\alpha,\lambda>0$. All other coordinates vanish. Take the rectangle strictly inside the face and so small that $J$ maps it to a set of diameter below $\delta$. The spherical area element is $d\theta\,dh$. By Section 7 the tensor area element is
\[
\mu\,dx\,dy,\qquad \mu=4c\alpha\lambda.
\]
In the following construction, paths in the rectangle are always sent to arrays by this chart followed by $J$.

\section{Encoding signed heights}

For $k=0,1,\ldots$ put
\[
f_k(x)=\operatorname{sgn}(f(x))\min\{1,(|f(x)|/\mu-k)_+\}.
\]
These are Lipschitz, with only finitely many nonzero layers for each function. Starting at $(0,0)$, go vertically to $(0,f_k(0))$, follow the graph to $(1,f_k(1))$, return vertically to $(1,0)$ and traverse the baseline backwards. Concatenate the layers in increasing order through the last nonzero layer. Use the constant loop for the zero function. This defines $\gamma_f$ with any fixed equal-piece timing convention.

For each $x$, the layer functions are nondecreasing functions of the scalar input, and $\sum_k f_k(x)=f(x)/\mu$. Thus
\[
\mu\sum_k|f_k(x)-g_k(x)|=|f(x)-g(x)|.
\]
Append zero layers as necessary; their retraced paths can be inserted by a zero-area Lipschitz homotopy. Linear interpolation between corresponding graph heights sweeps the vertical segment between them once at each $x$. The vertical end pieces and baseline contribute zero. These are Lipschitz homotopies with the basepoint fixed, and retiming costs zero. By affine interpolation as in Section 11 the relaxed area is at most the Jacobian integral, here exactly $\|f-g\|_1$ for the integral.

\textbf{What any competing disk must cover.} In the spherical rectangle, let $m(x,y)$ be the winding number of the first loop followed by the reverse of the second, in chart coordinates. Off the finitely many boundary curves the winding of each layer is its signed vertical interval indicator, up to one common orientation convention. This follows by counting oriented crossings of the vertical ray at $x$, or by homotoping the graph to a constant height equal to its value at $x$ without crossing the test point. For each $x$ the differences of these indicators have the same sign across layers by monotonicity. Hence
\[
\int_{\text{rectangle}}|m|\,d\operatorname{area}_{\rm sphere}
=\alpha\lambda\sum_k\int_0^1|f_k-g_k|\,dx
=\frac{\|f-g\|_1}{4c}.
\]
There is no cancellation between oppositely directed changes at different horizontal positions. The integral counts multiplicity at each position separately.

\section{Local readout with a global degree bound}

Let $F$ be a competing continuous square of finite area at small positive slack $s$. We use the projector readout of Section 7 with smoothing parameter tending to zero independently of $s$. On a sufficiently small neighborhood of $N_s^\C$, the derivative bound for $R_t\Pi L$ is $(1+O(\sqrt s))/(2\sqrt c)$, uniformly in $t$. Its values near an array with first unit factor $a$ differ from $|a|$ by $O(\sqrt s+t)$, plus an error tending to zero with the neighborhood width.

Take ambient piecewise affine approximants $F_j$ with triangle sums at most $A(F)+1/j$ and uniform errors tending to zero. Use $t_j\downarrow0$ and let $u=R_{t_j}\Pi L(F_j)$ pointwise. Put $r=(s/c)^{1/4}$. Apply a coordinate cutoff which is zero up to $4r$, equals the identity above $8r$, and is linear between. Normalize the resulting vector to unit length to obtain $H_j$. For fixed sufficiently small $s$ and sufficiently large $j$, positive coordinates require $|a_i|>3r$, hence form a clique by Section 8. The pre-normalization norm is at least $1-O(r)$, so $H_j$ is a Lipschitz map to the spherical complex.

On the boundary $F$ is exactly optimal with positive coordinates on our three vertices bounded away from zero in spherical coordinates. There $L(F)=B(z)$, and the cutoff leaves the three large coordinates unchanged and removes all others for large $j$. Thus the decoded boundaries converge uniformly to the true spherical paths even with $s$ held fixed.

For the area estimate restrict attention to preimages of the open rectangle. Its three coordinates are bounded below by a fixed positive number. Hence the corresponding uncut $u_i$ and $|a_i|$ are also bounded below independently of small $s$. Every outside vertex is nonadjacent to at least one of these three, since $K$ is flag of dimension two. The omitted-entry and phase bounds of Section 7 give $|a_\ell|=O(\sqrt s)$ for each outside vertex $\ell$. The same bound holds for $u_\ell$ for large $j$ at fixed $s$. Now $\|u\|^2=1+Nt_j^2$, so the norm on the three retained coordinates is at least $1-O(s)$. Locally the readout on this preimage is just projection to three coordinates and normalization after the smooth map. Therefore
\[
\int_{H_j^{-1}(\text{rectangle interior})}J_2H_j
\leq\frac{1+O(\sqrt s)}{4c}\bigl(A(F)+1/j\bigr).
\]
All implied constants are independent of the loops.

\section{Degree, attainment and sharpness}

Collapse the rest of the complex to the attachment vertex, keeping the whole added triangle fixed. Identify that subdivided triangle with an ordinary planar triangle by undoing spherical normalization and subdivision. Interior test points of the chosen rectangle have no extra preimages under this collapse. Their planar boundary degrees agree in absolute value with the chart winding numbers: the chart is a homeomorphism onto its image with a fixed orientation sign.

Off the two limiting boundary curves the degrees of the decoded maps stabilize by uniform boundary convergence. For each $j$, almost every interior test point has at least the absolute degree many preimages by the local degree argument of Section 17, applied inside the face. Integrate with spherical area, use the area formula, and take the lower limit by Fatou's lemma. Sections 45 and 46 give
\[
\frac{\|f-g\|_1}{4c}\leq\frac{1+O(\sqrt s)}{4c}A(F).
\]
This proves the uniform lower bound after adjusting the constant. Exact disks qualify at every positive slack, giving equality and attainment at zero by the constructed homotopy. Modulus contraction from Section 12 works with this prescribed square boundary at every slack.

For $f\ne g$ one layer differs on an open interval. Choose a smooth nonnegative bump, at most one and positive somewhere, supported strictly inside the open region between those two graphs. On this layer's interpolating sheet multiply the tensor value by $1-\sqrt{s/c}\,\varphi$ at chart position $(x,y)$. The change leaves all prescribed boundaries fixed. Section 7 gives feasibility and relative area density $1-2\sqrt{s/c}\,\varphi+O(s)$ on that sheet. Its integral saves a positive constant times $\sqrt s$ for all sufficiently small $s$. This proves the final assertion. \hfill$\square$

\textbf{Consequences.} At zero slack the deformation cost on this family is an actual metric. Its metric completion is isometric to $L^1[0,1]$ by density of piecewise linear functions. This does not assert that every completion point is a continuous tensor loop. For every finite $d$, choose $d$ disjointly supported piecewise linear nonnegative tents of integral one. Their linear combinations give an exact copy of $(\R^d,\|\cdot\|_1)$ in the same patch. Large distances are possible because loops can traverse the patch repeatedly; no uniform length bound is imposed on this family.

\section{Exact first variation inside a face}

The square-root law in Section 44 has a coefficient independent even of the pair, provided the pair is held fixed in the limit.

\begin{theorem}\label{result:16}
For any distinct Lipschitz functions in Theorem 15 and either field,
\[
\lim_{s\downarrow0}
\frac{1-\Delta_s^\F(\gamma_f,\gamma_g)/\|f-g\|_1}{\sqrt{s/c}}=\frac3{\sqrt2}.
\]
In the lower estimate on cost the remainder is uniform: $\Delta_s^\F\geq(1-3\sqrt{s/(2c)}-O(s))\|f-g\|_1$.
\end{theorem}

\textbf{The relevant curvature.} By Section 12 it suffices for the lower bound to use real nonnegative competitors. In the real three-dimensional coordinate space of the chosen face set
\[
q(z)=M^*(z\otimes z),\qquad X(z)=z\otimes z\otimes q(z)
\]
for unit $z$. This extends the face parametrization smoothly across its edges. In this section $q$ is a vector in the third mode. Work locally in the positive patch. Write $H$ for the trace, without averaging, of the second fundamental form of the surface $X$ in the real array space, with the convention that the normal component of acceleration gives the second fundamental form.

Choose an orthonormal tangent basis $e_1,e_2$ at $z$ on the unit sphere. The induced metric is $4c$ times the spherical metric. Therefore $H$ is the sum of second derivatives along the two unit great circles divided by $4c$. Its projection onto the tangent space of the manifold of nonzero rank-one arrays at $X(z)$ is
\[
z\otimes z\otimes V(z),\qquad
V(z)=\frac{-8q(z)+2q(e_1)+2q(e_2)}{4c}.
\]
Indeed $z''=-z$ and the second derivative of the quadratic factor is $2q(e_i)-2q(z)$. Terms with two differentiated factors are orthogonal to the rank-one tangent space, since each derivative is perpendicular to its factor. That tangent space consists of sums varying one factor at a time. The three displayed $q$ vectors are mutually orthogonal of norm $\sqrt c$ by $MM^*=cP$. Hence
\[
\|V\|=\sqrt{72c}/(4c)=3/\sqrt{2c}=:\kappa.
\]
The sum $q(e_1)+q(e_2)$ depends only on the tangent projector. The field $z\otimes z\otimes V$ is smooth and normal to the surface.

\section{Cost of projection onto the exact surface}

Use nearest projection $\pi$ onto the smooth surface on a compact neighborhood of the chart rectangle inside the face, allowing a larger open patch for the projection. For a point $X(z)+n$ in the tube, with $\pi(X(z)+n)=X(z)$, the two-dimensional Jacobian of $\pi$ is
\[
J_2\pi=\det(I-S_n)^{-1}=1+\langle H,n\rangle+O(\|n\|^2),
\]
where $\langle S_nu,v\rangle=\langle n,II(u,v)\rangle$ for surface tangent vectors. Indeed differentiating the orthogonality of the nearest-point residual to tangent vectors gives $(I-S_n)D\pi$ equal to tangent projection. The determinant is positive in a sufficiently small tube.

Suppose $Y=a\otimes b\otimes w$ is a nonnegative competitor in the relevant patch, with unit first factors. More precisely assume the three coordinates of $a$ in the face are bounded below by a fixed positive constant. Section 2 gives
\[
\|a-b\|=O(\sqrt s),\qquad w=M^*(a\otimes b)+e,\qquad\|e\|\leq\sqrt s.
\]
All other coordinates of $a$ are $O(\sqrt s)$ by the nonedge estimate of Section 46. Normalizing its restriction to the face thus exhibits an exact surface point within $O(\sqrt s)$ of $Y$. Consequently for $\pi(Y)=X(z)$ one has $\|n\|=O(\sqrt s)$ and $\|a-z\|+\|b-z\|=O(\sqrt s)$ by smooth local inversion of $X$. Here the tube is used only inside the enlarged patch.

The chord $Y-X(z)$ differs from a rank-one tangent vector by $O(s)$, by expanding the three factors about $z,z,q(z)$. Thus
\[
\langle H,n\rangle=\langle V,w-q(z)\rangle+O(s)
=\langle V,e\rangle+O(s)\leq\kappa\sqrt s+O(s).
\]
For the first equality use $\langle a,z\rangle\langle b,z\rangle=1+O(s)$. For the second, $MV$ is a linear combination of $z\otimes z$ and the two tangent squares, since $P$ fixes them. Its pairing with $a\otimes b-z\otimes z$ is $O(s)$ by the same unit-vector identities. This last cancellation is needed because the loss controls $e$ directly but only bounds the full chord up to a constant.

\section{Sharp lower and upper estimates}

To use this local estimate globally, take the Lipschitz decoders $H_j$ of Section 46 for a nonnegative competitor, with real approximants. Choose nested open sets in the spherical face containing the closed rectangle, with closures inside successively larger open sets compactly contained in that face. On the preimage of the larger set the nearest projection is defined for large $j$ and small $s$: there $H_j$ is within $O(\sqrt s)+o_j(1)$ of the restricted first unit factor, using the three large entries as in Section 46. Thus Section 49 applies with a fixed margin. In spherical coordinates $X^{-1}\pi(F_j)$ and $H_j$ differ there by $O(\sqrt s)+o_j(1)$.

Blend them by normalized linear interpolation with a Lipschitz cutoff of $H_j$, equal to one on the smaller set for the nearest readout and zero outside the larger one. In the transition region the image cannot reach the rectangle by its positive separation from that region. The new decoder is Lipschitz, retains uniform boundary convergence and agrees exactly with the spherical nearest readout over the rectangle. The estimate for $J_2\pi$ at $F$ holds at $F_j$ with an additional $o_j(1)$ by smoothness for fixed $s$. Passing to spherical area divides this bound by $4c$. Repeating Section 47 gives
\[
\|f-g\|_1\leq(1+\kappa\sqrt s+O(s))A(F).
\]
This is the required lower bound on cost.

For the opposite direction replace the map on a graph-interpolation sheet by
\[
z\otimes z\otimes\bigl(q(z)+\sqrt s\,\varphi(z)V(z)/\kappa\bigr),
\]
with a smooth cutoff $0\leq\varphi\leq1$ supported inside the region between that layer's graphs. Its loss is exactly $1+s\varphi^2$ by orthogonal projection on the first two factors. Real signed factors are allowed. Relative area density is $1-\kappa\sqrt s\,\varphi+O_\varphi(s)$: differentiating the metric gives half-trace equal to minus the pairing of the normal variation with $H$, since tangent vectors are perpendicular to the variation. Each sheet covers its open region once. Use separate cutoffs on the finitely many sheets. First let $s$ tend to zero, then exhaust each open region by cutoffs with integrals tending to its area. The resulting lower limit of the saving divided by $\sqrt s$ is at least $\kappa\|f-g\|_1$, as required. \hfill$\square$

\section{Complete sequence spaces and countable metrics}

We now allow continuous loops with countably many excursions. The area convention remains unchanged.

\begin{theorem}\label{result:17}
Inside the patch of Theorem 15, the zero-slack deformation cost realizes isometrically:
\begin{enumerate}
\item the entire Banach space $\ell^1$ of absolutely summable real sequences;
\item every countable subset of $L^1[0,1]$ with its inherited metric.
\end{enumerate}
These are realizations by actual continuous loops. Every pair has a minimum-area homotopy. The realizations work over both fields, with the uniform lower estimate of Theorem 16 and the same exact square-root coefficient for each fixed distinct pair. For the countable metric assertion the encoding may depend on the subset.
\end{theorem}

\textbf{The common construction.} Inside the coordinate rectangle of Section 44 lay out countably many closed rectangles $R_i$ in the upper half, with disjoint horizontal projections, based on the baseline $y=0$, tending to the point $(0,0)$. For example take horizontal intervals $[2^{-i},3\cdot2^{-i-1}]$ and heights $2^{-i}$ for $i\geq1$. Write $\nu_i>0$ for their tensor areas, namely $\mu$ times their coordinate areas. The area measure on each rectangle becomes $\nu_i\,du\,dv$ in its own unit square coordinates.

A loop visits each rectangle in order from the common basepoint along the baseline, executes a finite sequence of based paths there and returns by the same route. Use consecutive time intervals of lengths $2^{-i}$. Inside a rectangle a basic excursion traverses the boundary of a vertical strip $[a,b]\times[0,1]$, using a retraced baseline path to reach its lower left corner. Call the clockwise traversal positive here (up the left edge first), and the counterclockwise traversal negative. Winding numbers may use the corresponding reversed sign throughout since only absolute values enter. A zero-width strip may be represented by a constant or a retracing. The resulting loops are continuous at the limiting time by shrinking diameters, though no finite total length is claimed.

If $m_i$ denotes the signed multiplicity function of the strips in rectangle $i$ for one loop minus that for another, the winding argument of Section 47 still gives
\[
\Delta_0^\F\geq\sum_i\nu_i\int_{[0,1]^2}|m_i|.
\]
Indeed the two traces are countable unions of segments in chart coordinates plus their limiting point, and have area zero. At every interior test point off the traces, the tail contracts away from the point. Winding is thus the finite strip count there.

\section{Exact costs for infinite concatenations}

More explicitly, degree stabilizes at each test point off the limiting traces under the uniform boundary approximation of Section 46. Apply Fatou on the union of the open rectangles. The projection proof of Sections 48--50 uses only the fixed enclosing compact patch, so the same lower bound holds at positive slack multiplied by $1-\kappa\sqrt s-O(s)$. All constants are independent of the number of strips.

We spell out the upper constructions. Splitting a positive strip into two adjacent positive strips in left-to-right order adds only graph backtracking: the internal vertical sides cancel, as do the intervening baseline paths. For example the shared side is traversed in opposite directions on the two boundaries after those baseline cancellations. For a reversed strip reverse the concatenation as well. Such cancellations and insertions are based Lipschitz homotopies of zero area. A strip can be erased by moving its right edge to its left edge while the top and bottom shorten. This sweeps its area once. End paths are retraced and then deleted. Reversal creates a strip for the same cost.

Suppose in each rectangle a finite homotopy made of these operations sweeps exactly the indicated absolute multiplicity, with total cost finite. Paste the homotopies in their time intervals along the loop parameter, using constant basepoint sides. The limiting side is continuous because of shrinking supports. To bound relaxed area, retain the first $N$ rectangles and use the constant map afterwards. Each truncated homotopy is Lipschitz and has ambient piecewise affine approximants of area sum at most its Jacobian integral plus $1/N$, with uniform error below $1/N$ by Section 11. This diagonal sequence converges uniformly to the full homotopy. Thus the continuous map attains the lower bound. No additivity assumption for relaxed area along infinite seams is needed.

\textbf{Sequence coordinates.} Given $x\in\ell^1$, use rectangle $i$ for $x_i$. Traverse $\lfloor|x_i|/\nu_i\rfloor$ full strips and one left-anchored strip of the remaining fractional width, all oriented by the sign of $x_i$. For two inputs of like sign the multiplicities are ordered pointwise. Work from larger to smaller magnitude and reverse time if needed. Write their magnitudes in units of $\nu_i$ as $k+p+\alpha$ and $k+\beta$, with integer parts $k+p,k$ and fractions in $[0,1)$. If $p=0$ shrink the fractional width directly. If $p\geq1$ erase the larger input's fractional turn and $p-1$ full turns, then shrink the remaining extra full turn to width $\beta$. The cost in these units is $\alpha+(p-1)+(1-\beta)$. For opposite signs erase and rebuild. The total cost in the rectangle equals $|x_i-y_i|$. Summing proves the first assertion, including attainment for infinite sequences.

\section{Coding a countable family of measurable cuts}

Let $f_0,f_1,\ldots$ be a countable family in $L^1[0,1]$, repeating entries for finite families. On $[0,1]\times\R$ let $E_j$ be the symmetric difference of the strict subgraphs of $f_j$ and $f_0$. With product Lebesgue measure $m$,
\[
m(E_j)=\|f_j-f_0\|_1,\qquad
m(E_j\mathbin\triangle E_k)=\|f_j-f_k\|_1.
\]
This follows by taking vertical sections. Partition the strip into unit-measure blocks indexed by $i\geq1$, using the integer height bands in any enumeration.

On each block represent the first $j$ membership bits by intervals in $[0,1]$. Start with the full interval. At each step split every interval into a left and a right child of lengths equal to the measures of the two refined atoms, in the order zero then one. Zero lengths may be omitted. The set $E_j$ on this block is now represented by a finite union $S_{ij}$ of intervals corresponding to bit one at its own stage. Refinement preserves these unions up to endpoints. Thus
\[
|S_{ij}\mathbin\triangle S_{ik}|=m\bigl((E_j\mathbin\triangle E_k)\cap\text{block }i\bigr).
\]
To give the whole block weight one in a tiny rectangle, take an integer $N_i$ with $N_i\nu_i\geq1$ and put $\sigma_i=1/(N_i\nu_i)$. On the horizontal interval $[0,\sigma_i]$ use the rescaled set $\sigma_iS_{ij}$. Traverse its strips positively in increasing order, and repeat this entire list $N_i$ times. The empty list is constant. For a pair of functions, refine each list to the common later partition by the zero-area splitting operation. The shared strips then occur in the same order in each repetition. Delete the unshared strips from the first list, retain the common list, and insert the missing strips of the second. Retimings sweep only curves. This costs exactly
\[
N_i\nu_i\sigma_i|S_{ij}\mathbin\triangle S_{ik}|=|S_{ij}\mathbin\triangle S_{ik}|,
\]
which equals the absolute winding lower bound there. Section 52 gives a continuous minimizer of the required total cost.

The same argument works for countably many points in any real $L^1$ space. First restrict the underlying measure to the sigma-finite union of sets $\{|f_j-f_0|>1/n\}$ over $j,n\geq1$, which preserves all distances. Then the union of their finite-measure cuts is sigma-finite and can be partitioned into countably many finite-measure blocks. For a block of mass $b>0$, use normalized atom lengths and choose $N_i\nu_i\sigma_i=b$, with $0<\sigma_i\leq1$.

\section{First variation and scope}

For either construction write $d>0$ for the realized distance. At zero slack the explicit homotopy consists of countably many moving strips, together with maps into curves. The strip areas sum to $d$. Given $\eta>0$, keep finitely many of these sheets with total area at least $d-\eta$. Choose smooth cutoffs supported in their interiors whose integrals in tensor area sum to at least $d-2\eta$. Apply the normal perturbation of Section 50 to these finitely many sheets, leaving the rest unchanged. It respects all seams and the prescribed boundary. The same truncation argument bounds the resulting area from above by
\[
d-\kappa\sqrt s(d-2\eta)+O_\eta(s)
\]
for this fixed pair. The lower estimate in Section 52 and the successive limits $s\downarrow0$, $\eta\downarrow0$ prove the coefficient. Modulus contraction preserves field equality. \hfill$\square$

\textbf{A consequence for finite data.} Every finite metric admitting an isometric $L^1$ representation can be realized by Lipschitz loops in the same patch. For a finite family the union of cuts has finite measure, so one rectangle and finitely many repetitions suffice. The construction requires no bound on that metric's diameter. The ambient diameter of the loop images can be arbitrarily small.

\textbf{Scope.} The sequence-space result gives one family for all of $\ell^1$. The measurable-cut construction gives one family for each countable metric. Neither argument identifies the whole nonatomic $L^1[0,1]$ with one family of actual loops. The completion statement of Section 47 remains distinct.

\subsection*{Regularity and limits of the realization}

\section{Countable metrics with Lipschitz representatives}

One can improve the regularity in the countable part of Theorem 17. No bound on the diameter or any finite-dimensional hypothesis is needed.

\begin{theorem}\label{result:18}
Every countable metric space admitting an isometric embedding into a real $L^1$ space admits an isometric realization for zero-slack deformation cost by based Lipschitz loops in the arbitrarily small patch of Section 44. Every pair admits a Lipschitz minimizer. The field equality and the fixed-pair first variation persist.
\end{theorem}

\textbf{Proof.} Use the finite-measure cuts $E_j$ of Section 53, indexed from zero with $E_0$ empty. In place of horizontal bands take the disjoint blocks
\[
B_i=E_i\setminus\bigcup_{j<i}E_j,\qquad i\geq1.
\]
Discard zero-mass blocks. Each has finite mass since it lies in $E_i$, and $E_j$ is supported up to null sets on the first $j$ blocks. Apply the normalized partition and finite repetition construction of Section 53 to each positive block. On the $i$th block all previous cuts have zero mass; take their codes empty. Use the constant based loop, with no connecting excursion, for each empty code.

Every point of the metric now uses only finitely many nonconstant excursions. Each is a finite concatenation of Lipschitz paths, so the full loop is Lipschitz after assigning positive time to these pieces. For any pair the common refinement on the finitely many relevant blocks gives a Lipschitz homotopy of the exact area, including the insertion or removal of retraced connecting paths. The degree lower bound and normal variation proof are unchanged. \hfill$\square$

There is no uniform Lipschitz constant in the statement. For instance the set of all rational finite sequences in $\ell^1$ is countable and dense. We next show that one cannot extend its realization to the whole Banach space while keeping every representative rectifiable, even allowing unbounded lengths. The obstruction uses only the availability of local competitors. It does not assume that winding numbers compute the distance.

\section{A sharp variation threshold}

For a continuous curve $\gamma$ in a Euclidean space put
\[
V_p(\gamma)=\sup_{0=t_0<\cdots<t_m=1}\sum_{i=1}^m
\|\gamma(t_i)-\gamma(t_{i-1})\|^p.
\]
Variation is measured in the array norm. The closed coordinate rectangle of Section 44 and its tensor image are bi-Lipschitz: the smooth chart is injective with injective derivative on a larger compact rectangle, giving local lower bounds and then a global one by compactness.

\begin{theorem}\label{result:19}
The whole space $\ell^1$ is realized by loops of finite 2-variation in that patch, with the attainment and first variation of Theorem 17. Conversely, in an isometric realization of any infinite-dimensional Banach space by based loops contained in this patch, the points represented by loops with finite $p$-variation for some $1\leq p<2$ form a meagre subset of the Banach space. Both assertions refer to zero-slack cost with arbitrary continuous competitors.
\end{theorem}

\textbf{Upper construction.} In the sequence construction of Section 52 the rectangles have both side lengths comparable to $2^{-i}$, tensor area comparable to $4^{-i}$ and distance $O(2^{-i})$ from the basepoint. For input $x$, the $i$th excursion has diameter at most $C2^{-i}$ and length at most $C2^{-i}(1+|x_i|/\nu_i)$. Its squared variation sum is at most diameter times length. For any partition, increments crossing between excursions are split at the basepoint and use $(a+b)^2\leq2a^2+2b^2$. Thus
\[
V_2(\gamma_x)\leq C'\sum_i(4^{-i}+|x_i|)<\infty.
\]
The same loops have finite $p$-variation for all $p>2$ by bounded diameter.

\textbf{Below the threshold.} Work in planar coordinates. Fix $1\leq p<2$ and $B<\infty$. For all loops with $V_p\leq B$ in these coordinates we will prove total boundedness in any isometrically realized metric. Use successive first exits from radius $\rho$ about the last sampled point, including the final endpoint. This gives at most $1+B\rho^{-p}$ subintervals, each of image diameter at most $2\rho$. Linearly interpolate on that partition. Refine each interval by the same rule at radius $\rho/2$, and iterate.

\section{Finite nets in deformation cost}

At level $j$ put $\rho_j=2^{-j}\rho$. Each new full exit consumes $\rho_j^p$ of the variation budget. Inherited endpoints add only the preceding count. Hence the number of segments is $O_p(1+B\rho_j^{-p})$ by summing the geometric series. The nested interpolants converge uniformly to the loop.

Between levels use a strip of the homotopy square triangulated according to the finer partition, subdividing the older interpolant along its straight pieces. Every triangle maps into the convex hull of the older interval image, of diameter at most $2\rho_j$. Thus, including the fixed chart factor, the area cost of passing from level zero to the limit is at most
\[
C_p\sum_{j\geq0}\rho_j^2(1+B\rho_{j+1}^{-p})\leq C'_p(\rho^2+B\rho^{2-p}).
\]
Indeed take strips accumulating at the prescribed loop. Each finite truncation extends constantly in the homotopy direction by its last interpolant, with zero extra Jacobian. These Lipschitz truncations converge uniformly to the full homotopy. Diagonal ambient affine approximation as in Section 52 proves the claimed bound for relaxed area.

Round the initial vertices to a finite $\rho$-net of the rectangle, leaving the common basepoint fixed. Joining interpolants by the same triangulated construction costs $O(\rho^2+B\rho^{2-p})$, since all four corners over a single interval are within $4\rho$ of each other. Ignore the exact timings: two rounded lists with the same successive vertices can be retimed along their common polygon with zero Jacobian. There are only finitely many lists. For two loops with the same list, join both constructions back to back with that retiming. Simultaneously truncating the two tails gives the sum bound for this actual homotopy, without requiring a triangle inequality on arbitrary continuous loops.

As $\rho\downarrow0$ the resulting finite partition has arbitrarily small cost diameters. On any isometrically represented subset of a Banach space this proves total boundedness. The closure in the Banach space is compact by completeness and has empty interior in infinite dimension by the noncompactness of the unit ball. Take the countable union over integer bounds $B$ and rational $p\in[1,2)$. Bounded diameter implies that a finite variation sum at any exponent below two is covered by one of those rational exponents. The Baire category theorem finishes the proof. \hfill$\square$

\section{A limit of the winding-number method}

The next obstruction is about the proof mechanism, separate from the regularity obstruction. Call a family in the chart winding-calibrated if each trace has planar measure zero and every cost equals the integral of the absolute difference of winding numbers, using tensor area $\mu\,dx\,dy$. Theorems 15 and 17 have this property.

\begin{theorem}\label{result:20}
There is a compact subset of $L^1[0,1]$ of Hausdorff dimension zero which has no winding-calibrated isometric realization in the patch. Every countable subset of it does have such a realization by Lipschitz loops.
\end{theorem}

\textbf{Proof.} Use indicators with symmetric-difference distance, identifying sets modulo null sets. Include the empty set, the full interval, and every dyadic interval. Also include every union obtained by selecting at most one dyadic interval at each level $n_j=2^{2^j}$, $j\geq1$. This extra family is compact as a continuous image of a product of finite choice sets: tails have total measure at most $\sum_{j>k}2^{-n_j}$. Its Hausdorff dimension is zero since the cover by initial $k$ choices has at most $\prod_{j\leq k}(1+2^{n_j})$ members of diameter at most twice that tail sum, and $\sum_{j\leq k}n_j=o(n_{k+1})$. The dyadic intervals accumulate only at the empty set along unbounded levels. This proves compactness and the dimension assertion for the full family.

Suppose a winding-calibrated realization exists. Subtract the winding of the empty set from every winding and denote the resulting functions by $u_E$. Write $h=u_{[0,1]}$. Equality in the triangle inequality through $E$ between the empty and full sets forces $u_E$ to lie between $0$ and $h$ almost everywhere. Put $d\nu=|h|\mu\,dx\,dy$ on the chart. This is a probability measure.

At each dyadic level the functions of the intervals have disjoint nonzero supports modulo null sets, by equality of their pairwise distances to the sums of their norms and their common pointwise sign. Their norms sum to one. Hence each equals $h$ on its support, and the supports partition the chart modulo $\nu$. Denote the support associated to an interval $I$ by $P_I$. For any family member $E$, the distance identity with $I$ now gives
\[
\int_{P_I}|u_E|\mu\,dx\,dy=|E\cap I|.
\]
In particular $I\subset E$ forces $u_E=h$ almost everywhere on $P_I$.

\section{A single obstructing member}

For this last argument inclusion is modulo null sets. Take a countable basis of open balls in the chart interior with positive $\nu$-mass, discarding zero-mass balls from a countable Euclidean basis. Assign each remaining ball a different level $n_j$. At that level some $P_I$ meets the ball in positive $\nu$-mass. Choose this $I$. Their union $E$ is an allowed member of measure at most $\sum_j2^{-n_j}<1$.

On a positive-mass subset of every such ball one has $u_E=h\ne0$. Yet $\int|u_E|\mu\,dx\,dy=|E|<1$ and $|u_E|\leq|h|$. Thus the strict inequality holds on a set of positive $\nu$-mass. Choose a point of that set off the three compact null traces for the empty set, the full interval and $E$, and in the chart interior. Winding numbers are locally constant there. A sufficiently small basis ball around the point has positive mass since $h$ is locally constant and nonzero, and has strict inequality throughout. This contradicts the construction. The countable assertion follows from Sections 53 and 55, where the winding formula holds exactly. \hfill$\square$

\textbf{What this excludes.} The obstruction uses no simultaneous removal of uncountably many exceptional sets. Only the dyadic tests and one subsequently selected member enter the contradiction. In particular assigning one code to each measurable cut and proving the full distance solely by ordinary planar winding on null traces cannot realize the whole nonatomic space in this chart.

\textbf{A zero-winding example.} In the chart take two disjoint closed disks in the interior, joined to the common basepoint by simple polygonal paths disjoint except there and otherwise outside the disks. Let $a,b$ go out, circle their respective disks once and return. Write $U,V$ for the two tensor areas. The commutator $aba^{-1}b^{-1}$ has zero winding but costs exactly $2\min(U,V)$ to contract. Erasing both occurrences of the cheaper circle and cancelling the rest gives the upper bound.

For the reverse bound use Section 46 on an exact contraction with auxiliary slack tending to zero, then collapse as in Section 47. Fix smaller concentric closed disks. The decoded boundary is homotopic to the commutator off both smaller disks by uniform closeness. Each sufficiently close decoded disk covers at least one entire smaller disk: otherwise it would fill a commutator of two free generators in the plane punctured at one missed point in each disk. Almost every point of the covered smaller disk has at least two preimages since boundary degree is zero and the local degrees are $\pm1$. Integrate as in Section 47 and exhaust the interiors to obtain the lower bound.

\textbf{Limitation of winding calibration.} The proof does not preclude other homotopies or other lower-bound mechanisms from realizing the same metric. Even among null-trace loops, winding can underestimate the cost when the order of traversals matters. Theorem~37 below establishes the simultaneous realization of all of $L^1[0,1]$ by actual continuous loops, using a different construction which is not winding-calibrated. The exact $\ell^1$ realization and the $L^1$ completion result are unaffected.

\subsection*{Common moduli and metric entropy}

\section{A complete criterion for a common modulus}

Theorem 19 leaves room for a stronger phenomenon. An entire unbounded Banach space can be represented by a uniformly equicontinuous family whose members all have vanishing quadratic variation along partitions of vanishing mesh. The dividing line can be stated for an arbitrary modulus.

Work in the fixed patch of Section 44 with its common basepoint. Let $\omega$ be positive on $(0,1]$, nondecreasing and subadditive for sums at most one, with $\omega(0)=\omega(0+)=0$. Set
\[
[\gamma]_\omega=\sup_{u\ne v}\frac{\norm{\gamma(u)-\gamma(v)}}{\omega(|u-v|)},
\qquad S(\omega)=\sum_{k\geq0}2^k\omega(2^{-k})^2.
\]
Use the same seminorm on differences of array paths. The little modulus condition means that the supremum restricted to $0<|u-v|\leq h$ tends to zero with $h$.

\begin{theorem}\label{result:21}
The following dichotomy holds for both fields, with arbitrary continuous competitors.
\begin{itemize}
\item If $S(\omega)<\infty$, every family with bounded $[\gamma]_\omega$ admits a finite partition into sets of arbitrarily small pairwise deformation cost. In particular every metric realized in such a family is totally bounded.
\item If $S(\omega)=\infty$, for each $\eta>0$ there is a single family with $[\gamma_x]_\omega\leq\eta$ satisfying
\[
\Delta_0(\gamma_x,\gamma_y)=\|x-y\|_1\quad(x,y\in\ell^1).
\]
Every minimum is attained. Each loop satisfies the little modulus condition. The selection $x\mapsto\gamma_x$ is continuous in the modulus norm. The patch and the modulus constant may both be arbitrarily small.
\end{itemize}
\end{theorem}

By monotonicity on dyadic intervals, the series criterion is equivalent to finiteness or divergence of $\int_0^1\omega(t)^2\,dt/t^2$. For example, with natural logarithms the choice
\[
\omega(t)=\sqrt{t/\log(e/t)}
\]
lies on the divergent side. The sum of squared increments on any partition of mesh $h$ is then at most $\eta^2/\log(e/h)$, uniformly over all the represented sequences. The example concerns the full space of sequences. The nonatomic realization is established in Theorem~37 below by a different construction.

\section{Finite partitions and a divergent area series}

Work in the bi-Lipschitz coordinates of Section 56. Constants may depend on the chart and the fixed modulus bound. Put $\omega_j=\omega(2^{-j})$. Join successive dyadic linear interpolants of a loop by triangulated strips. Above each interval at level $j$, the two interpolants together use the endpoints and midpoint sample and a point on the old chord. The resulting bounded number of triangles have diameter $O(\omega_j)$. Passing from level $k$ to the loop therefore costs at most
\[
CT_k,\qquad T_k=\sum_{j\geq k}2^j\omega_j^2.
\]
Use successive strips accumulating at the loop, truncating and extending by the last interpolant as in Section 57. Round the level $k$ samples to a rectangular mesh of spacing comparable to $\omega_k$, keeping the basepoint fixed. This adds $O(2^k\omega_k^2)$ by the same argument. Consecutive rounded points have boundedly many relative positions. There are at most $\exp(C2^k)$ lists. Two loops with the same list are joined through the common polygon, truncating both ends simultaneously. This proves the first conclusion and supplies the quantitative estimate used below.

\textbf{Constructing the coefficients.} Suppose $S(\omega)=\infty$. Take the least concave majorant $U$ on $[0,1]$. Explicitly, take the supremum of averages of $\omega(x_i)$ over finite probability distributions of mean $t$. Mixing distributions gives concavity. Moving all $x_i$ proportionally toward 1 shows monotonicity. Subadditivity gives $\omega(x)\leq(1+x/t)\omega(t)$ for $t>0$, hence $\omega\leq U\leq2\omega$.

Interpolate $U$ linearly between consecutive dyadic points, obtaining $\Omega$. It is concave, tends to zero at zero and satisfies $\omega/2\leq\Omega\leq2\omega$ by dyadic doubling. If $s_j$ is its slope on $(2^{-j-1},2^{-j})$, put $b_0=s_0$ and $b_j=2^{-j}(s_j-s_{j-1})$ for $j\geq1$. Integrating the nonnegative slope increments from zero gives
\[
\Omega(t)=\sum_{j\geq0}b_j\min(2^jt,1),\qquad
2^{k/2}\Omega(2^{-k})=\sum_{j\geq0}2^{-|j-k|/2}2^{j/2}b_j.
\]
Thus $\sum b_j=\Omega(1)<\infty$ but $\sum2^jb_j^2=\infty$. Indeed the kernel in the second identity is summable, so a square-summable input would yield a square-summable output by the triangle inequality for translated sequences.

\section{Arbitrarily much area inside a small disk}

Identify the chart plane with $\C$ for the next calculation. All constructed tensor paths are real. Define
\[
F(z)=\sum_{j\geq0}b_jz^{2^j},\qquad
A(r)=\int_{|z|<r}|F'(z)|^2\,dx\,dy
=\pi\sum_{j\geq0}2^jb_j^2r^{2\cdot2^j}.
\]
Uniform convergence on the closed disk gives $|F|\leq B=\Omega(1)$. On every circle of radius $r<1$, the difference between values at times $u,v$ in turns is bounded by $2\pi\Omega(|u-v|)$ by the first identity of Section 61. Orthogonality gives the displayed integral, strictly increasing continuously from zero to infinity as $r$ increases to one.

For a real center $a$ and scale $d>0$, traverse the image of the circle under $a+dF$ counterclockwise in the parameter, joining its initial point to the origin by a real segment traversed out and back. The winding off the trace counts preimages inside the parameter circle with multiplicity. This follows by factoring the finitely many zeros of $a+dF-w$ on the closed subdisk for a test value $w$ off the trace. Each linear factor contributes one turn and the nonvanishing factor contracts over the disk. In particular the count increases weakly with radius. Its integral against tensor area equals $\mu d^2A(r)$ by change of variables on inverse branches away from critical values. The derivative has only finitely many zeros on each such closed subdisk. Radius zero contributes zero.

Split each real coordinate into positive and negative parts, enumerating the resulting nonnegative entries by $q_i(x)$, $i\geq1$. This preserves the sum of absolute differences. Choose
\[
L_i=2^{-i},\qquad a_i=\lambda4^{-i},\qquad d_i=a_i/(4B).
\]
The disks of radii $a_i/4$ are disjoint and lie in the chart for small $\lambda>0$. In successive slots of length $L_i$ use the excursion above with $\mu d_i^2A(r_i)=q_i(x)$, dividing time equally between outward stem, circle and return stem.

Within one slot an increment of duration $h$ costs at most $Ca_i\omega(h)/L_i$ in array norm. Indeed on the circle use concavity of $\Omega$ under time rescaling, and on a stem use $\omega(h)\geq h\omega(1)/2$. Split at the two joins when necessary. Across slots split at the basepoint and use monotonicity. The seminorm bound follows by taking $\lambda$ small.

\section{Continuity, attainment and uniform estimates}

The tail starting at slot $i$ has seminorm $O(\lambda2^{-i})$ when extended by the basepoint on earlier slots. Each finite head is piecewise smooth and Lipschitz. Divergence forces $\omega(h)/h\to\infty$, since the dyadic ratios are nondecreasing in the level and bounded ratios would give convergence. Intermediate scales follow by monotonicity. Hence the little modulus assertion follows by truncation. Each finite head depends continuously in piecewise $C^1$ on its radii, including radius zero, with fixed joins. Each radius depends continuously on the corresponding coordinate by strict monotonicity. The uniform tail estimate therefore gives continuity in the norm $\|\cdot\|_\infty+[\cdot]_\omega$.

For the lower bound the traces are null, being countably many smooth pieces and one limiting point. Off them winding is measured by a finite head since the tail contracts near zero. On each disk the two winding counts are ordered, and the other disks contribute zero. The winding estimate of Sections 46--47 and 51 therefore gives
\[
\Delta_0(\gamma_x,\gamma_y)\geq
\sum_i\mu d_i^2|A(r_i(x))-A(r_i(y))|=\sum_i|q_i(x)-q_i(y)|.
\]
For the reverse inequality interpolate each radius linearly while retaining the moving real stems. Stems have zero Jacobian and the circle part sweeps the parameter annulus once, giving exactly the displayed contribution by polar integration. The simultaneous homotopy is continuous at the accumulating slots by the disk sizes. Truncate to finitely many slots and extend constantly in the remaining slots. These Lipschitz maps converge uniformly, so the affine approximation argument of Section 52 bounds the relaxed area of the actual homotopy by the sum. This proves attainment and Theorem 21.

\textbf{Corollary.} For either field the same families satisfy, uniformly for small positive $s$,
\[
(1-C\sqrt s)\|x-y\|_1\leq\Delta_s(\gamma_x,\gamma_y)\leq\|x-y\|_1.
\]
Indeed the patch projection estimate of Sections 48--50 applies to the same null traces. Thus even families with arbitrarily small common critical modulus have unbounded deformation cost throughout a fixed interval of slack. There is no contradiction with uniform convergence of the loops to the basepoint as $\lambda$ decreases. Uniform convergence alone does not bound the area needed to join two prescribed curves.

\section{The size of finite approximations}

For $\beta>1/2$ put $\omega(t)=\sqrt t\,\log(e/t)^{-\beta}$. Only small scales matter. This function is increasing and concave near zero by differentiation, and continuing it constantly beyond a sufficiently small threshold gives a comparable subadditive modulus.

\begin{theorem}\label{result:22}
In the same patch, let $P(\epsilon)$ be the supremum of cardinalities of sets of based loops with $[\gamma]_\omega\leq1$ and all pairwise zero-slack costs at least $\epsilon$. Then for either field
\[
\log\log P(\epsilon)\asymp\epsilon^{-1/(2\beta-1)}\qquad(\epsilon\downarrow0).
\]
The lower bound already holds for Lipschitz loops, with no common Lipschitz constant required. The growth order persists for all sufficiently small slack, uniformly.
\end{theorem}

Indeed $T_k\asymp k^{1-2\beta}$. Choose $k$ of order $\epsilon^{-1/(2\beta-1)}$ with sufficiently large constant to make the cost diameter of each list in Section 61 less than $\epsilon$. This proves the upper bound also with slack.

\textbf{A grid of analytic excursions.} Let $n=4^k$ and lay out a $2^k$ by $2^k$ grid of squares of side $l=n^{-1/2}k^{-\beta}$, with the origin at the lower left of the grid. Work first in unscaled coordinates, then multiply everything by a sufficiently small fixed constant. Visit the centers in an order in which each aligned dyadic subsquare is visited consecutively and consecutive cells share a side. To see this, specify entrance and exit cells at adjacent corners, say bottom left and bottom right. Visit quadrants in order lower left, upper left, upper right, lower right. Within them choose respectively the following pairs of local corners:
\[
(BL,TL),\qquad(BL,BR),\qquad(BL,BR),\qquad(TR,BR).
\]
The joins share sides. Rotate or reflect recursively, stopping at a single cell. Any $m$ consecutive cells meet at most two consecutive blocks at the first size $4^j\geq m$, hence have diameter $O(l\sqrt m)$.

\section{Independent choices at the grid scale}

At each center insert either a wait or the based circle from the polynomial
\[
F_k(z)=n^{-1/2}\sum_{j=1}^k2^{-j/2}(k+j)^{-\beta}z^{2^j}
\]
on the unit circle, multiplied by a fixed small constant, with retraced real stem relative to the center. The supremum is $O(l)$ before that multiplier, so each excursion stays inside its cell. The winding integral per active cell, including fixed scalings, is
\[
\asymp n^{-1}\sum_{j=1}^k(k+j)^{-2\beta}\asymp n^{-1}k^{1-2\beta}.
\]
Use a straight segment to the first center, straight joins, and retrace the entire connecting path in reverse after the visits. Assign equal times to the $n$ outgoing segments, $n$ choices and $n$ reverse segments. Divide each active choice equally among the two stems and the turn.

For an increment $h\geq1/n$, the block estimate, splitting at reversal if necessary, gives displacement $O(k^{-\beta}\sqrt h)=O(\omega(h))$. For smaller increments within a circle put $u$ equal to the fraction of a turn. For $2^{-m-1}<u\leq2^{-m}$ split at $j=m$. The sum of the bounds
\[
n^{-1/2}2^{-j/2}(k+j)^{-\beta}\min(2,2\pi2^ju)
\]
is $O(n^{-1/2}\sqrt u\,(k+m)^{-\beta})$. For the head use $(k+m)/(k+j)\leq1+m-j$ and sum a polynomial times a geometric sequence. The tail is geometric. This gives $O(\omega(h))$ since $u$ is a fixed multiple of $nh$ on a circle. Linear segments obey the same bound by concavity at small scales. A short increment crosses only boundedly many pieces. The common final scaling therefore enforces the unit seminorm in array coordinates.

Greedily select binary strings at Hamming distance at least $n/4$, deleting each selected ball of radius $\lfloor n/4\rfloor$. Its size is at most $3^{n/4}(1+1/3)^n<2^{0.82n}$ by the binomial theorem. This leaves a code of size at least $2^{0.18n}$. Connecting paths cancel in winding. Disjoint cells and Section 47 give separation at least $c_0k^{1-2\beta}$, retained up to a constant under small slack. Taking $k$ of order $\epsilon^{-1/(2\beta-1)}$ with sufficiently small constant proves the lower bound. \hfill$\square$

\subsection*{Halfspaces, winding calibration and uniform parametrizations}

\section{Which Banach spaces can winding realize?}

The obstruction in Section 59 concerns one particular compact metric. We now give a necessary and sufficient condition on a separable real Banach space. The distinction is between cuts on a dense list and cuts that extend to continuous affine inequalities on the entire space.

A continuous halfspace representation of $X$ means a $\sigma$-finite measure $\nu$ on pairs $(l,b)$, with $l$ a nonzero bounded real linear functional on $X$ and $b$ real. Use the sigma algebra generated by evaluations and the intercept. Write $H_x(l,b)=\mathbf 1_{l(x)>b}$. Require
\[
\|x-y\|=\int |H_x-H_y|\,d\nu,
\qquad \nu\{(l,b):l(x)=b\}=0\quad(x\in X).
\]
The exceptional set may depend on $x$. No common bound on the functional norms is required.

\begin{theorem}\label{result:23}
For a separable real Banach space $X$ the following are equivalent.
\begin{enumerate}
\item $X$ has a winding-calibrated isometric realization in the patch of Section 44, in the sense of Section 58.
\item $X$ has a continuous halfspace representation.
\item In every such patch $X$ has a winding-calibrated realization with attained minimum areas in both fields and the uniform small-slack lower estimate of Section 52.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{result:24}
Every finite-dimensional real normed space admitting a linear isometry into real $L^1$ satisfies these conditions. So does every countable $\ell^1$ sum of such spaces. In contrast $\ell^p$ fails them for every $1<p<\infty$, as does any space containing a linear isometric copy of such a space. This exclusion concerns winding calibration only.
\end{theorem}

\begin{theorem}\label{result:25}
All measurable subsets of the unit square having a representative with null boundary, modulo equality almost everywhere, admit one simultaneous isometric realization for symmetric-difference area by uniformly $1/2$-H\"older loops in an arbitrarily small patch. Every minimum is attained. More generally the same holds for any family of cuts of finite total underlying measure representable by continuity sets of a Borel measure on a compact metric space.
\end{theorem}

\section{What local constancy forces}

Suppose (1) holds. Take a countable dense rational vector subspace $V$ of $X$. Write $w_x(z)$ for the integer winding at a planar chart point $z$, using zero on the null trace. By calibration the integral of $|w_x-w_y|$ in tensor area is $\|x-y\|$. Use the countable levels $m\in\mathbb Z$ with counting measure and the bits
\[
B_x(z,m)=\mathbf 1_{w_x(z)>m}.
\]
The measure of disagreement is the norm distance. On $V$ discard common null exceptions. Each color class is closed under rational convex combinations since along each rational segment the bit triangle inequality is an equality in integral and hence almost everywhere. There are countably many tests. Also, for every $v,d\in V$, the bits at $v+2^{-j}d$ eventually agree with the bit at $v$, since the disagreement measures sum to at most $2\|d\|$. Drop cuts constant on $V$.

\textbf{Claim.} Almost every remaining cut has a monochromatic relative ball in $V$. Suppose the cuts having both colors dense have positive measure. Fix a level $m$ where their planar set $E$ has positive tensor area. This set is measurable by countable basis tests. For every planar basis ball $U$ with $|E\cap U|>0$ consider
\[
O_U=\{x:|\{z\in E\cap U:B_x(z,m)\ne B_0(z,m)\}|>0\},
\]
where bars denote tensor area. This is open by the disagreement estimate. It is dense since the countably many tests from $V$ in any open ball of $X$ detect every point of $E$ between them. Baire \cite[pp.~97--130]{kesavan} gives an $x$ in all these open sets with $\|x\|<|E|$. On a positive part of $E$ its bit still agrees with that of zero. Choose there a point in the measure support of $E$, off both compact null traces and off the chart boundary. Both bits are locally constant near it. A smaller basis ball contradicts membership in $O_U$.

\textbf{Separation.} Call the classes $A,B$, with $A$ containing a relative ball centered at $a\in V$. Every $v\in A$ has a relative neighborhood in $A$. Indeed $v+2^{-j}(v-a)$ belongs to $A$ for large $j$. Mix that point with the ball at $a$ in proportions $1:2^{-j}$. Rational convexity gives a relative ball centered at $v$.

\section{From rational cuts to measurable halfspaces}

The closures of $A,B$ in $X$ are convex by rational approximation. The nonempty open interior of the closure of $A$ misses $B$, since the relative neighborhoods just obtained exclude $B$ from that interior as follows. If $v\in V$ is interior to the closure of $A$, take a small rational $\delta>0$ with $v+\delta(v-a)$ still interior. Approximate this last point by $u\in A$ so closely that $v+(v-u)/\delta$ belongs to the ball at $a$. Mixing with $u$ gives $v\in A$. Thus the open interior misses $B$ and hence its closure.

Hahn--Banach separation \cite[pp.~67--95]{kesavan} now gives a nonzero continuous linear functional and a threshold weakly separating the two closures. No $v\in V$ lies on the separating hyperplane. Otherwise, choosing $d\in V$ pointing strictly to the opposite side contradicts eventual bit agreement along $v+2^{-j}d$.

Orient the upper side as color one. The parameters can be chosen measurably without any selection theorem. Choose the first pair $a_0,a_1$ of opposite colors in a fixed enumeration, in order zero then one. Normalize $l(d)=1$ for $d=a_1-a_0$. Then
\[
b-l(v)=\inf\{t\in\mathbb Q:B_{v+td}=1\}\quad(v\in V).
\]
This determines $b$ and every evaluation measurably, by density also outside $V$. The pushforward measure is $\sigma$-finite since countably many finite-measure disagreement events on $V$ cover the parameters.

For any fixed $x\in X$ partition by the chosen pair and by integer bounds $K$ on $\|l\|$, measurable by density. For $t>0$ pick $v\in V$ with $\|v-x\|<t/(2K)$. Every tie at $x$ in this piece separates $v-td$ from $v+td$ for rational $t$, costing at most $2t\|d\|$ in measure. Let $t$ decrease to zero. Ties are null.

Finally approximate any pair by points of $V$. Fatou first gives disagreement measure at most norm distance for every pair. The triangle inequality with this bound and equality on $V$ gives equality everywhere. This proves (1) implies (2).

\section{A Hilbert space obstruction}

Consider a linear isometric copy of $\ell^p$, $1<p<\infty$, with its unit vectors $e_j$. Assume a continuous halfspace representation. For $T>0$ compare the two differences of bits on the segments
\[
[0,e_1],\qquad [Te_j,Te_j+e_1]\quad(j>1).
\]
Their product is the indicator that both segments cross the cut. Indeed the direction of change is determined by the sign of $l(e_1)$. Expanding the product using squared bit differences, which are absolute differences, gives its integral as
\[
\tfrac12\bigl(\|Te_j+e_1\|+\|Te_j-e_1\|-2\|Te_j\|\bigr)=(1+T^p)^{1/p}-T.
\]
For each continuous $l$, $l(e_j)\to0$. Otherwise summing $n$ suitably signed vectors with evaluations bounded away from zero gives growth of order $n$ against norm $n^{1/p}$. Thus almost every cut crossing the first segment eventually crosses both, since its endpoints are strict. Fatou gives $1\leq(1+T^p)^{1/p}-T$, impossible for $T>0$.

In particular the obstruction already occurs within $L^1[0,1]$. Independent standard normals $g_j$ can be obtained by dividing the independent binary digits into infinite subsequences and applying the normal quantile to the resulting uniforms. The finite sums $\sqrt{\pi/2}\sum x_jg_j$ have expected absolute value $\|x\|_2$ by the normal density and independence. Completeness extends this isometry to all of $\ell^2$.

For the positive assertion choose measurable representatives of the images of a basis under a finite-dimensional linear isometry into $L^1$. Evaluation gives bounded functionals $l_z$ off a common null set. Integrate the cuts $l_z(x)>b$ over $z$ and Lebesgue $b$. Vertical sections give exactly the norm distance and ties have measure zero. Restrict to the union of the supports of the basis functions, a $\sigma$-finite set by integrability, omitting zero functionals. For countable $\ell^1$ sums take the disjoint union of the representations composed with coordinate projections. This proves Theorem 24 once the converse of Theorem 23 is established.

\section{One path for each continuity set}

Work first in a unit square with ordinary area. For a measurable set $E$ with a representative of null boundary, label a closed dyadic square zero or one if the corresponding bit holds almost everywhere on it. Otherwise label it mixed. The total area of mixed squares at depth $n$ tends to zero, since they lie in the $\sqrt2\,2^{-n}$ neighborhood of the representative's closed null boundary. Labels depend only on the measure class.

Construct an open path between adjacent corners of each square. First use bottom left to bottom right. Zero takes the bottom edge and one the other three edges at constant speed. In a mixed square use four equal time intervals, visiting quadrants in the order lower left, upper left, upper right, lower right. Use the following local endpoints.
\[
\begin{array}{lccc}
&\text{start}&\text{finish}&\text{exchange bits}\\
\text{lower left}&BL&TL&\text{yes}\\
\text{upper left}&BL&BR&\text{no}\\
\text{upper right}&BL&BR&\text{no}\\
\text{lower right}&TR&BR&\text{yes}
\end{array}
\]
Transport the rule by square symmetries. Exchange means to apply the path rule to the complement throughout that child. The endpoints match. If all four physical bits are zero, the path visits the bottom midpoint, center, left midpoint, center, right midpoint, center and bottom midpoint before finishing. It reduces to the bottom edge. For all ones it follows the three outer sides with a retracing from the top midpoint to the center. Thus a pure path can always be expanded to its children by a zero-area fixed-endpoint graph homotopy.

Truncate at depth $n$ by setting unresolved physical bits to zero. The paths converge uniformly since later changes stay in squares of diameter $\sqrt2\,2^{-n}$. Every time interval of the level $n$ partition has image diameter at most $3\cdot2^{-n}$, also when contained in an earlier pure piece by its speed bound. Comparing an arbitrary interval with at most two consecutive intervals at a comparable scale gives a uniform $1/2$-H\"older bound. Close the root path by returning along the bottom in half the total time. Its trace is null: outside countably many grid edges the image lies in the decreasing mixed-square unions.

\section{Exact cost and attainment}

At finite depth the winding is the indicator of the selected squares up to one overall sign, off the grid. Indeed expand every pure piece to the last depth. Changing a single physical leaf from zero to one adds a perimeter. Its orientation agrees with that of the root change since changing all leaves takes the bottom path to the other three sides up to retracing, and only the given leaf affects its interior. In the limit use uniform convergence off the trace and eventual purity off the limiting mixed set. This gives the indicator almost everywhere. Thus Section 47 supplies the symmetric-difference lower bound after scaling to the patch.

To join two paths, stop on a square where both are pure. Equal paths require no area. Opposite paths sweep the square once: triangulate a parameter disk with its two endpoint sides collapsed, using a fan from the center to the successive boundary segments of the square. Equivalently use a fan in the parameter rectangle, sending the two end sides to their fixed corners and the center to the square center. This is piecewise affine with the prescribed speeds. Where at least one path is mixed, expand any pure side in the first or last quarter of homotopy time as appropriate. On the middle half place the four child homotopies side by side, keeping the joining corners fixed. All operations stay inside their respective squares.

Keep the original recursion decisions through depth $n-1$. At depth $n$ replace still unresolved endpoint paths by the truncations of Section 70. Join the resulting pure pairs as above. These finite homotopies are Lipschitz and their area integrals are exactly the symmetric differences of the truncated sets. Indeed expansion has zero area, complementation preserves disagreement, and terminal squares have disjoint interiors.

Deeper constructions change the maps only within unresolved squares of diameter at most $\sqrt2\,2^{-n}$, with all earlier expansion maps fixed. The uniform limit therefore has the prescribed sides. The cost tends to the symmetric-difference measure since the unresolved area tends to zero. Through the smooth chart, affine approximation as in Section 52 gives the desired upper bound for the relaxed area of the limit. This proves attainment without assuming additivity across infinitely many seams.

For a desired weight $M>0$ choose a square of side $d$ and an integer $N$ with $N\mu d^2=M$, taking $N$ as large as needed. Repeat the entire closed path $N$ times. The common H\"older constant is at most $Cd\sqrt N$ by splitting increments at the common basepoint. Winding and the repeated homotopy give exact cost $M|E\triangle F|$. This proves the square assertion of Theorem 25.

\section{Simultaneous coding and the converse}

For a probability measure on a compact metric space, choose nested finite Borel partitions of diameters tending to zero by refining finite covers by small balls. Give the atoms successive intervals of matching lengths in $[0,1]$, with children successive inside parents. Omit zero atoms. Off the countable endpoints a nested chain determines a unique point in the intersection of the atom closures. The resulting map is continuous there, even allowing endpoint values if at each endpoint one chooses a consistent branch through its closed intervals. At a nonendpoint all sufficiently close parameters select the same atom at each fixed depth. Its law is the given measure by uniform approximation of continuous functions by atom samples. Consequently the inverse image of each continuity set has boundary contained in the endpoints and the inverse image of its null boundary.

Take the product with the full vertical interval to obtain a planar set of null boundary. Use Borel representatives throughout, replacing sets by their interiors modulo null sets if necessary. The same map works for all sets, with the boundary exception separately null for each. This proves the remaining assertion of Theorem 25 by normalization.

For (2) of Theorem 23, partition the parameter space into countably many finite positive measure blocks on which $\|l\|$ and $|b|$ are bounded, discarding null blocks. Each block measure can be viewed on a compact metric space by taking the closure of the bounded parameters in the product of their evaluation intervals on $V$ and the intercept interval. Limits retain rational linearity and the uniform norm bound and thus extend continuously to $X$. Evaluation at any $x$ is continuous there by uniform approximation from $V$. The cut $H_x\ne H_0$ is a continuity set for this measure since ties at $x$ and zero are null. Its total mass over the blocks is $\|x\|$.

Use Section 71 in disjoint squares tending to the origin along the baseline as in Section 51, one per block with weight its mass. Connect each by a retraced baseline stem. Assign successive slots of lengths $2^{-i}$. The loops and the pasted homotopies are continuous by shrinking diameters. Their traces remain null, and winding on each square gives the corresponding block distance. Truncating to finitely many slots and then taking finite-depth homotopies there gives uniform approximants of limiting area at most the sum of block distances, by a diagonal choice as in Section 52. The sum equals $\|x-y\|$. Sections 47--50 give the matching lower bound at zero and the uniform factor $1-C\sqrt s$ for small slack. This proves (3), which implies (1) directly. \hfill$\square$

\section{Linearization at a single direction}

The threshold in Theorem 23 can be removed. The entire norm is recovered from the cuts crossing just one segment.

\begin{theorem}\label{result:26}
A nonzero separable real Banach space admits winding calibration as above if and only if there is a probability law on bounded linear functionals $f$ such that
\[
\|x\|=\mathbb E|f(x)|\quad(x\in X).
\]
One can require $f(v)=1$ almost surely for some fixed unit vector $v$. Every such space has the Schur property.
\end{theorem}

The reverse construction integrates $f(x)>b$ over Lebesgue thresholds $b$ and applies Theorem 23, dropping zero functionals. For necessity choose a unit vector $v$ at which the norm has equal left and right directional derivatives in every direction. For a fixed direction $x$ the gap at $u$ is the infimum over $t>0$ of
\[
\frac{\|u+tx\|+\|u-tx\|-2\|u\|}{t}.
\]
It is upper semicontinuous and vanishes densely by one-variable convexity along parallel lines. Baire applied to gaps below $1/n$ for countably many dense directions gives a nonzero $u$ with all gaps zero, since the quotients are uniformly $2$-Lipschitz in $x$. Normalize by homogeneity.

Take the cuts of Theorem 23 with $l(v)\ne0$, put $f=l/l(v)$ and $q=b/l(v)$, and retain the original measure on this part. The $q$ marginal is Lebesgue measure because the mass between any two parameters on the line through $v$ is their distance, with ties null. Restriction to $0<q<1$ is thus a probability. No independence is assumed.

Fix $t>0$ and $x\in X$. Compare the segment from $av$ to $(a+h)v$ with its translate by $htx$, where $h>0$. As in Section 69 the mass crossing both is
\[
hC(t),\qquad C(t)=\tfrac12\bigl(\|v+tx\|+\|v-tx\|\bigr)-t\|x\|.
\]
Cuts parallel to the segments contribute zero. For each fixed $a$ the crossing conditions up to null ties are $q,q-htf(x)\in(a,a+h)$.

\section{A restriction on weak convergence}

Average over $0<a<1$ and divide by $h$. For each cut the fraction obtained is the length of the intersection of $(0,1)$ with two intervals of length $h$ ending at $q$ and $q-htf(x)$, divided by $h$. For $h<1$ it is bounded by $\mathbf 1_{(0,2)}(q)$, integrable for the unrestricted marginal. As $h\downarrow0$ it tends almost everywhere to $\mathbf 1_{(0,1)}(q)(1-t|f(x)|)_+$. Hence, in the restricted probability law,
\[
\mathbb E(1-t|f(x)|)_+=C(t),\qquad
\mathbb E\min\{|f(x)|,1/t\}=\frac{1-C(t)}{t}.
\]
By the choice of $v$ the right side tends to $\|x\|$ as $t\downarrow0$. Monotone convergence proves the representation. It uses the same probability law for all $x$.

\textbf{Weak convergence.} Suppose $x_n$ is weakly null but a subsequence has norms at least $\delta>0$. Write $g_n(f)=f(x_n)$ along that subsequence. Then $g_n\to0$ pointwise and $\int |g_n|\geq\delta$. The map into $L^1$ is a linear isometry.

Put $\epsilon=\delta/8$. Inductively choose indices $n_j$ increasing and sets $E_j=\{|g_{n_j}|>\epsilon\}$ so small that
\[
\int_{E_j}|g_{n_i}|<\epsilon 2^{-j}\quad(i<j).
\]
This is possible by convergence in measure and absolute continuity of the finitely many earlier integrals. The disjoint sets $D_j=E_j\setminus\bigcup_{k>j}E_k$ then carry all but at most $2\epsilon$ of the respective absolute integrals. Set $G=\operatorname{sgn}(g_{n_j})$ on $D_j$ and zero elsewhere. The single bounded linear functional $x\mapsto\mathbb E[Gf(x)]$ takes values at least $\delta-4\epsilon$ on $x_{n_j}$, a contradiction. Subtracting a weak limit gives the Schur property. \hfill$\square$

Thus no infinite-dimensional reflexive Banach space admits such calibration. Indeed its closed unit ball is weakly sequentially compact by the Eberlein--\v{S}mulian theorem \cite[pp.~17--23]{diestel}, whereas norm compactness of that ball would force finite dimension. For a nonseparable space apply the argument to a closed separable infinite-dimensional subspace.

\section{A common bound for unbounded countable data}

The Lipschitz representatives of Section 55 need not have a common Lipschitz constant. If one allows less regular paths, the bound can be uniform even for inputs of unbounded diameter.

\begin{corollary}\label{result:27}
Fix $0<\alpha<1/2$ and $\eta>0$. Every countable real $L^1$ metric admits a simultaneous winding-calibrated realization with $[\gamma]_{t^\alpha}\leq\eta$ for every input. The same conclusion holds for every space in Theorem 23 satisfying its equivalent conditions. Minimum areas are attained over both fields.
\end{corollary}

\noindent\textbf{Proof.} For countable data take the blocks of Section 55. Each positive block of mass $M_i$ has a simultaneous interval representation by Section 53. Each input uses a finite union of intervals there, hence a continuity set after crossing with the vertical unit interval. For Theorem 23 use the blocks of Section 72. In both cases we have unit-square codes for which the weighted sum of symmetric differences is the distance.

Assign block $i$ a time slot of length $L_i=2^{-i}$, padding by constant paths if necessary. Put its square at horizontal coordinate $a_i=\lambda4^{-i}$ on the baseline. Reserve thirds for the outward segment, the repetitions and the return segment. Take $N_i$ repetitions in a square of side $d_i=\sqrt{M_i/(\mu N_i)}<a_i/4$. Their joint $\alpha$-H\"older constant on that slot is bounded by
\[
Cd_i(N_i/L_i)^\alpha=C\sqrt{M_i/\mu}\,L_i^{-\alpha}N_i^{\alpha-1/2}.
\]
Indeed within a repetition use the unit-square $1/2$-H\"older bound, and across repetitions split at the common corner. Each baseline segment costs at most $Ca_iL_i^{-\alpha}$ in seminorm. All constants include the chart distortion. Split at joins and at the basepoint between slots, which incurs only a fixed factor independent of the indices. Choose $\lambda$ sufficiently small and then each $N_i$ sufficiently large.

This proves the bound. The area and attainment arguments of Section 72 apply unchanged. \hfill$\square$

The repetition estimate loses its decay at $\alpha=1/2$. This proof does not give an arbitrarily small common critical constant for general countable data. The stronger modulus theorem for $\ell^1$ uses analytic multiplicities in place of repetition.

\part*{V. Order-sensitive deformation geometry}

\section{Distances invisible to winding numbers}

Section 59 gives one positive contraction cost invisible to winding. Entire metric spaces can be encoded this way. We keep the same tensor, the same patch and the same based deformation cost, allowing arbitrary continuous competitors in either field.

\begin{theorem}\label{result:28}
Every free group on finitely or countably many generators with positive finite generator weights admits an exact realization of its weighted cancellation metric by smooth loops of real optima. On every bounded subset one can require every loop to have winding zero everywhere off its trace. Minimum areas are attained by Lipschitz homotopies. All images can be confined to any prescribed smaller neighborhood of the basepoint in the patch.
\end{theorem}

\begin{theorem}\label{result:29}
The metric graph consisting of countably many internally disjoint intervals of length two joining the same two vertices occurs isometrically for zero-slack deformation cost. Its least $L^1$ distortion is exactly $3/2$.
\end{theorem}

\begin{theorem}\label{result:30}
A single compact family of smooth loops with identically zero winding off their traces has Hausdorff dimension zero in deformation distance and admits no bi-Lipschitz embedding into any real $L^1$ space. It can be chosen homeomorphic to the Cantor set, compact even in the smooth topology. All pairwise minima are attained. The failure of bounded distortion persists for every sufficiently small positive slack in the sense of two-sided distance comparison.
\end{theorem}

The planar connection between minimum area and cancellation of words is established in earlier work on curve homotopies \cite{nie}. Our use of it requires a based version, control over arbitrary continuous tensor competitors, and a construction keeping all ordinary winding numbers zero. We give the argument for the specific systems of circles needed here. The nonembedding conclusion also uses the external edit-distance theorem cited in Section 82.

\textbf{Convention.} For a word $w$ pair inverse letters along nonintersecting chords between their positions in cyclic order, using each position at most once. Define $N(w)$ to be the least total weight of the unpaired positions. Equivalently delete positions of least total weight so the remainder freely reduces to the identity. Indeed a free reduction gives nested or disjoint pairs, and an innermost pair can always be cancelled after the deletions.

\section{Weighted words as optimal loops}

Inserting an adjacent inverse pair cannot increase $N$. Removing it cannot increase $N$ either. If only one position has a partner, leave that partner unpaired instead. If both have distinct partners, join the partners along the former chords through the vacated adjacent positions. This gives an inverse pair without crossings. The other cases are immediate. Concatenation gives subadditivity, and pairing the two sides of a conjugation gives conjugation invariance by applying the inequality in both directions. Thus $d(u,v)=N(u^{-1}v)$ is a bi-invariant metric. Equivalently $N$ is the minimum sum of generator weights in an expression as a product of conjugates of signed generators. Each deletion removes one such conjugate, and the opposite inequality follows by subadditivity.

Choose finitely many disjoint closed round disks in chart coordinates. Join them to the common basepoint by embedded stems disjoint except at their start, meeting disk boundaries only at their designated endpoints and avoiding all interiors. One letter follows its stem, traverses the circle positively and returns. Its weight is the disk's tensor area. Inverse letters reverse the path. Use smooth increasing timings flat to all orders at joins. Countably many such letters can be arranged in disjoint angular sectors with vertex at the basepoint, choosing radii sufficiently small. Only finitely many occur in a given comparison.

For words $u,v$ the cost is at most $N(u^{-1}v)$. Insert the retracing $uu^{-1}$ before $v$, then contract the suffix $u^{-1}v$ using optimal deletions. Each deleted circle contracts by a single sweep of its disk while keeping its starting point fixed, followed by stem cancellation. For example cone the perimeter to its starting point along chords, which cover the interior once. Retiming, insertions and cancellations have zero area. These are Lipschitz based homotopies, reversible in time.

\textbf{Testing all disks at once.} Apply Sections 46--47 and 50 to an arbitrary competitor of area $A$ at small slack $s$, taking absolute values first as in Section 12. After collapse to the planar triangle the resulting approximating disks have boundaries converging uniformly to the prescribed boundary. Write $n_j(z)$ for the count of preimages in the $j$th decoded map. For the union $U$ of the finitely many active disk interiors the area formula there gives, with the approximating areas chosen to approach $A$,
\[
\limsup_j\int_U n_j\,d\mathrm{area}_T\leq(1+\kappa\sqrt s+O(s))A,
\qquad \kappa=3/\sqrt{2c}.
\]

\section{Counting punctures and changing weights}

Shrink each active disk concentrically to the same fraction $1-\delta$ of its area. Pick one puncture independently and uniformly from each smaller disk. For all large $j$ the boundary represents the prescribed word up to conjugation or inversion in the punctured plane, by uniform closeness away from the punctures. The stemmed circles give a free basis, as is seen by retracting onto the circles and stems. Almost every tuple has finitely many regular preimages with local degrees $\pm1$ by the local counting argument of Sections 17 and 47. Removing small disks about them expresses the outer word as a product of conjugates of the individual puncture letters with these signs. Thus $\sum_i w_i n_j(z_i)\geq N(u^{-1}v)$, where $w_i$ are the original disk areas. Averaging and then letting $\delta$ decrease to zero gives
\[
\frac{N(u^{-1}v)}{1+\kappa\sqrt s+O(s)}\leq\Delta_s(u,v)\leq N(u^{-1}v).
\]
In particular equality holds at zero. The lower bound is independent of the number and sizes of disks. For each fixed positive distance the coefficient $\kappa$ is sharp by Section 50 applied to interior cutoffs on the finitely many swept disks, exhausting their areas away from seams.

\textbf{Power substitution.} To realize arbitrary weights $w_i$, take disks of areas $w_i/m_i$ for sufficiently large positive integers $m_i$ and replace each occurrence by $m_i$ copies of the same signed letter. This preserves $N$. One inequality follows by matching paired blocks in reverse order. For the other, project an expanded matching onto the original positions, giving each edge between opposite blocks of type $i$ the number of matched pairs between those blocks divided by $m_i$. Incident fractions sum to at most one.

For each type the resulting fractional matching is bipartite by sign. Its total is at most the size of a maximum matching on its support. Indeed from unmatched left vertices of a maximum matching follow alternating paths, first on unmatched edges. Unreached left and reached right vertices form a cover of size the matching size since no augmenting path exists. Sum the fractional constraints on this cover. The integral choices across all types cannot cross: a crossing on four distinct positions would have crossed in the expanded matching. Their total saved weight is therefore at least the expanded saving.

\section{A commutator with an exact price}

Let $Z$ be a fresh letter of weight $b$. Write $C(u)=uZu^{-1}Z^{-1}$. After free and cyclic cancellation, $C(u)^{-1}C(v)$ has the same norm as $C(u^{-1}v)$. For every word $w$ in the original letters,
\[
N(C(w))=2\min\{N(w),b\}.
\]
If the two new positions pair, their chord separates the two copies of the old word, forcing cost at least $2N(w)$. Otherwise both are unpaired. Both alternatives are achieved by the respective deletions. Thus halving the original weights and taking $b$ at least half the diameter gives the asserted isometry on every bounded subset. Every commutator has zero exponent sum in each letter, hence zero winding. This completes Theorem 28.

\textbf{A continuous graph of geodesics.} For Theorem 29 first work with two disks of equal area $w$. Denote the based loops by $a,b$ and let $g=ab$. Use nested subdisks tangent at the stem endpoint with area fraction $t$, giving loops $a_t,b_t$ for $0\leq t\leq1$. They can be joined at cost at most the difference of their areas by sweeping the intervening annulus with the tangency fixed and radius varying linearly. At zero cancel the retraced stem. On branch $k=0,1,\ldots$ use
\[
g^ka_tg^{-k}\quad(0\leq t\leq1),\qquad
g^kab_{t-1}g^{-k}\quad(1\leq t\leq2).
\]
Use common representatives $1,g$ at the endpoints, differing only by graph cancellations. At $t=1$ the two descriptions also differ by at most a retracing. Same-branch distance is $w|t-s|$ by sweeping and winding.

For distinct branches and $t\leq s$ winding gives the cost $w(s-t)$ on the difference region. In addition, consider the common occupied part of the first disk and the common unused part of the second. Their areas are $w\min(t,1)$ and $w\min(1,2-s)$. If both are positive, take compact interior subregions exhausting them, avoiding the finitely many traces. Missing one point in each would identify two distinct conjugates $(ab)^ka(ab)^{-k}$ in the twice punctured plane. These are distinct by free reduction. Thus every sufficiently close decoded disk covers one whole subregion.

\section{Branching and distortion}

The degree is zero on these subregions, so the covered one costs twice its area by Section 59. Equivalently the puncture argument of Section 78 gives a sum of preimage counts at least two at almost every such pair of test points, since the two distinct words have the same abelianization. Averaging, adding the disjoint difference region and exhausting gives
\[
w(s-t+2\min(t,2-s,1))=w\min(t+s,4-t-s).
\]
Going through the cheaper endpoint attains this price. For exact unit scaling use $w=1/m$ with a large integer $m$, replacing each letter, including each partial circle, by its $m$th power. The winding term and upper costs multiply by $m$. For the two test points the words are now the power substitutions of the previous conjugates. Their unit-weight cancellation distance is $2m$ by Section 78, since before substitution it is at most two via the identity and at least two by equal abelianization and distinctness. Thus averaging multiplies the extra lower bound by $m$ as well.

\textbf{Distortion.} Normalize an embedding to be noncontracting, with expansion at most $D$. For $n$ midpoints $p_i$ and endpoints $A,B$, every $L^1$ distance $d$ satisfies
\[
\frac1n\sum_i(d(A,p_i)+d(B,p_i))
\geq\frac1{n^2}\sum_{i,j}d(p_i,p_j)+\tfrac12d(A,B).
\]
Integrate scalar threshold cuts. A separating cut gives $1\geq2p(1-p)+1/2$ with $p$ the fraction of midpoints on one side. A nonseparating cut gives $2p\geq2p(1-p)$ with $p$ opposite the endpoints. Hence $2D\geq3-2/n$.

Conversely take one uniform $U$ on $[0,1]$ and independent fair coins per branch, independent of $U$. Set threshold $T_i$ to $U$ or $2-U$ according to coin $i$. Map $(i,t)$ to $2\mathbf 1_{t>T_i}$ in probability $L^1$ plus a private coordinate $\min(t,2-t)/2$ in an $\ell^1$ summand. Endpoints agree across branches. Same-branch distances are between one and $3/2$ times the original. For distinct branches assume by symmetry $t\leq s$, $t+s\leq2$. Both indicators are active with probability $t/4$. The first distance is $s$ and the private contribution lies between $t$ and $(t+s)/2$. This proves Theorem 29.

\section{Binary edit distance with no winding}

For positive words in two letters the only possible pairs in $u^{-1}v$ go between the two words. Their noncrossing condition is exactly the order condition for a common subsequence, because the first word was reversed. With unit weights,
\[
N(u^{-1}v)=|u|+|v|-2\,\mathrm{LCS}(u,v)=d_{\mathrm{insdel}}(u,v).
\]
Here the last distance counts single-letter insertions and deletions. Surviving original letters form a common subsequence and conversely any common subsequence gives the displayed edit script. Ordinary unit-cost edit distance allowing substitutions lies between half and all of this distance.

At level $n\geq1$ use three new disks of equal area $w_n$ and denote their letters by $a_n,b_n,z_n$. For every binary word $u$ of length $n$ on the first two letters use the loop
\[
uz_n^{2n}u^{-1}z_n^{-2n}.
\]
Its winding is zero. By the separating chord argument of Section 79 its distance to the loop for $v$ is $2w_n d_{\mathrm{insdel}}(u,v)$: one matched marker pair separates the old word and its inverse after cyclic reduction, and deleting all markers costs $4nw_n$. In fact this block is bi-Lipschitz to ordinary edit distance up to scaling by a factor at most two.

\textbf{A compact product.} Let an input $x$ choose one binary word $x_n$ of length $n$ at every level. Concatenate the corresponding loops in consecutive time slots of lengths $2^{-n}$. Use a distinct triple of disks per level, with all stems and disks in pairwise disjoint angular sectors apart from their common basepoint. At any finite set of levels the distance is the sum of the block distances. Upper homotopies act separately. For the lower bound a deletion reducing the comparison word to the identity must reduce every projection onto a single level to the identity as well. Deletion weights add over levels.

For infinite inputs the same lower bound holds on every finite initial set. Choose punctures only in those disks. The other blocks are null in this punctured plane, since they remain in their sectors and the tail contracts in a small neighborhood of the basepoint. Section 78 therefore applies without any truncation of the prescribed boundary. Taking increasing initial sets gives the lower estimate for the full series, with the same factor at small positive slack.

\section{Smooth compact families far from \texorpdfstring{$L^1$}{L1}}

Choose the scales as follows. In the sector for each level first fix a model triple and smooth letter paths with all derivatives flat at joins. Use equal letter times within its slot. There are finitely many paths and pairs at that level. Fix Lipschitz optimal planar homotopies for the pairs as in Section 77, with the actual slot timing. Now shrink the entire model about the basepoint by a common factor for that level. In chart coordinates arrange that the displacements, the first $n$ derivative norms of the paths and the Lipschitz constants of those homotopies are at most $2^{-n}$, and $w_n\leq2^{-n^4}$. This is possible by linear scaling before applying the chart.

The infinite paths are smooth, with all positive derivatives zero at the final endpoint by uniform convergence of every derivative of the finite truncations. Dependence on the product input is continuous in every smooth seminorm. The homotopies paste to a Lipschitz homotopy by splitting increments at slot boundaries. By truncation as in Section 52 it attains
\[
\Delta_0(x,y)=2\sum_{n\geq1}w_n d_{\mathrm{insdel}}(x_n,y_n).
\]
Each loop has zero winding off its trace since a tail is confined near the basepoint. Positivity of all weights and summability of $nw_n$ give exactly the product topology in deformation distance. The product is the Cantor space by listing its binary digits. Its continuous injection into the smooth path space is a homeomorphism onto a compact image. The $2^{N(N+1)/2}$ cylinders through level $N$ have cost diameter at most $4\sum_{n>N}n2^{-n^4}$, so their Hausdorff sums tend to zero for every positive exponent.

Khot and Naor \cite{khotnaor} prove that the $L^1$ distortion of binary edit distance on length-$n$ strings tends to infinity. Holding all other levels fixed would contradict this result under any two-sided $L^1$ comparison with finite distortion. The same argument applies at small slack by the uniform lower estimate and the zero-slack upper bound. This proves Theorem 30. The dimension assertion is for the deformation metric.

\subsection*{Random punctures and quantitative area recovery}

\section{A finite experiment for rough paths}

Replace the circles of Section 77 by arbitrary based loops in the rectangle $R=[0,1]\times[-1,1]$ of Section 44. Identify coordinates with arrays by that chart and use tensor area $\mu\,dx\,dy$. For related work on the planar Lipschitz Plateau problem with arbitrary self-intersections see \cite{carocciascala}. Here the boundary can be rough and competitors can leave the patch.

Tile $R$ by squares of side $h=1/n$. Sample one independent uniform interior point per square. In the plane punctured at these points take the based word of $\gamma^{-1}\xi$. Let $Z_h$ be its cancellation norm with each meridian weighted by $\mu h^2$. The product-of-conjugates description makes the norm independent of paths to the meridians. For null traces this variable is defined almost surely and measurable, since moving punctures slightly off the traces preserves the marked norm by a local isotopy fixing the traces.

\begin{theorem}\label{result:31}
Suppose the two coordinate loops have finite $p$-variation for $1\leq p<2$. Write $B=V_p(\gamma)+V_p(\xi)$ and $d=\Delta_0(\gamma,\xi)$. For either field,
\[
0\leq d-\mathbb E Z_h\leq\mathbb E|Z_h-d|\leq C_p\mu(h^2+Bh^{2-p}).
\]
Means increase under nested refinement. Along dyadic scales convergence holds almost surely for each fixed pair. The order $h^{2-p}$ is sharp on bounded variation budgets, even for smooth loops of zero winding.
\end{theorem}

\begin{theorem}\label{result:32}
For every such pair with $d>0$,
\[
\lim_{s\downarrow0}\frac{1-\Delta_s(\gamma,\xi)/d}{\sqrt s}=3/\sqrt{2c}.
\]
The lower bound on area has uniform remainder as in Section 48.
\end{theorem}

\begin{theorem}\label{result:33}
The entire class above, allowing the exponent to vary below two, has a simultaneous exact copy in continuous loops with zero winding off their null traces. The copy may have unbounded diameter. The same first variation holds there. Distances here are pseudometric distances, with zero-distance pairs identified if desired.
\end{theorem}

\section{The lower estimate and refinement}

A loop with finite $p$-variation has null trace: successive exits at distance $h$ cover it by at most $1+V_ph^{-p}$ disks of radius $h$. We first use only null traces. Allow any finite disjoint system of measurable sampling regions of positive area in the rectangle. Weight each sampled meridian by the tensor area of its region.

For any continuous competitor of finite relaxed area $A$ at slack $s$, the decoded maps of Sections 47 and 50 have boundaries converging uniformly to the prescribed boundary after planar collapse. For almost every fixed tuple the boundary word stabilizes up to inversion and conjugation because it has positive distance from all punctures. The weighted sum of regular preimage counts therefore dominates the word norm eventually, by Section 78. Apply Fatou on the product of the uniform laws and use the area formula there. This gives
\[
\mathbb E Z\leq(1+\kappa\sqrt s+O(s))A,
\qquad\kappa=3/\sqrt{2c}.
\]
The estimate at zero also follows by letting auxiliary slack tend to zero. The constants depend only on the patch. For ordinary planar Lipschitz disks the same argument bounds the expectation by the integral of the planar Jacobian in tensor units. If a smooth cutoff $0\leq\phi\leq1$ equals one on the sampled regions, this bound holds with the integral weighted by $\phi$ of the image point. Uniformly converging boundary approximations give the corresponding lower limit inequality.

\textbf{Refinement.} Sample the fine cells, then select one child per parent independently with probabilities proportional to area, retaining its point. This has the coarse law. Forgetting punctures removes the corresponding factors from any product of conjugate meridians. Given the fine points, use an optimal fine expression. Each occurrence in a child of area $a$ survives with probability $a/b$ and then costs the parent area $b$. Thus the conditional mean coarse cost is at most the fine cost. No measurable choice of expression is needed since the inequality holds pointwise for the finite conditional average.

\textbf{Localization.} For a fixed mesh, trim each cell to compact subsets of its interior away from the two traces, increasing to full measure. With the trimmed weights and normalized laws the expectations tend to the original one whenever finite. Integrate on the original product space with the restrictions and their normalizing factors. Each weight lies between $1-o(1)$ and one times its original value, so the same comparison holds for every word norm. Dominated convergence applies.

\section{Closing the upper bound}

Cut a loop at successive first exits of radius $h$ and include its endpoint. Let $P$ be its chordal interpolant. Section 57 supplies a homotopy from $P$ to the loop of cost at most $C_p\mu(h^2+V_ph^{2-p})$. Its truncations are planar Lipschitz strips with this bound on their Jacobian integrals, converging uniformly to the strip with the true endpoint. At refinement radius $2^{-j}h$ there are $O_p(1+V_p(2^{-j}h)^{-p})$ intervals and each comparison triangle costs $O(\mu4^{-j}h^2)$. Use $P,Q$ for the two interpolants and $E=C_p\mu(h^2+Bh^{2-p})$ for the combined budget, increasing constants when needed.

For almost every tuple retract each punctured square radially from its puncture onto its boundary. On the polygons the straight-line homotopy to this retraction costs at most $E$. Each segment of length at most $h$ splits into boundedly many cell pieces. On a noncollinear piece the radial sweep has multiplicity at most one since each ray meets the piece at most once. A collinear piece costs zero. The maps are Lipschitz for each fixed tuple avoiding the polygons. The basepoint is a grid vertex.

The resulting graph paths have a planar Lipschitz comparison costing at most $Z_h(P,Q)$. The punctured rectangle retracts to the grid, and enlarging to the punctured plane induces the same fundamental group by clamping the exterior to the boundary. Each meridian becomes a conjugate of a cell perimeter. Express the difference by an optimal product, perform graph reductions, and sweep each required cell once. Radially projected polygon pieces are finite concatenations of monotone edge pieces and can be retimed at zero cost. This construction fixes both endpoint sides.

Paste the outer strips to this comparison. Truncate only at the external ends, keeping the polygon seams exact. Uniform limits and Section 52 give
\[
d\leq Z_h(P,Q)+2E\leq Z_h(\gamma,\xi)+Z_h(\gamma,P)+Z_h(\xi,Q)+2E.
\]
In particular $d$ is finite. The last two random errors have total mean at most $E$ by Section 84 on the outer strips. Hence $\mathbb E(d-Z_h)_+\leq3E$. Since $\mathbb E Z_h\leq d$, the absolute error is at most $6E$ in mean. Summability on dyadic scales implies almost sure convergence. The limiting formula gives the triangle inequality by applying it to three fixed loops at once.

\section{Sharpness and localization of almost all area}

Inside the first cell adjacent to the origin place two disks of tensor area $b\mu h^2$ each for fixed small $b>0$, with stems from the origin. Traverse $a^kb_1^ka^{-k}b_1^{-k}$, where $a,b_1$ denote their letters and $k=\lfloor h^{-p}\rfloor$. Use flat smooth timings. The trace has diameter $O(h)$ and length $O(kh)$, so its $p$-variation is $O(kh^p)$. The sampled word is trivial since it stays in a region containing only one puncture and has zero winding there. The true contraction price is $2kb\mu h^2$ by Sections 78--79. This proves sharpness against the constant loop.

\textbf{An extension.} If both loops have a common modulus bound with $S(\omega)<\infty$ as in Section 60, use the dyadic polygons of Section 61 with $2^k$ segments. Take $h$ comparable to $\omega(2^{-k})$, within a fixed factor accounting for the bound. The polygon error is $O(2^kh^2)$ and the strip cost is $O(T_k)$ in that notation. The traces are null by the dyadic cover. Consequently the mean absolute error tends to zero along these meshes and is $O(T_k)$. This suffices for the arguments below for pairs in such a common class.

\textbf{Proof of Theorem 32.} The lower bound follows from Sections 84--85. For the reverse estimate we do not assume a minimizing disk exists. There are continuous planar comparison maps with the exact boundary, each obtained as a uniform limit of Lipschitz maps whose Jacobian integrals in tensor units are at most $d+\epsilon$, for arbitrary $\epsilon>0$. Indeed average the polygon comparison budget including the outer strips in Section 85, then select a tuple within $\epsilon/2$ of that average from above after taking the mesh sufficiently fine. The same budget holds on the truncations. Every comparison lies in the rectangle.

Fix $\eta>0$. Choose a finite test whose expectation is at least $d-\eta$ by Theorem 31, then trim as in Section 84 at loss less than $\eta$. Choose a smooth cutoff $\phi$ in the chart interior, one on these compact regions and zero near both prescribed traces and outside the chart interior. For every one of the comparisons just constructed, the lower limit of the $\phi$-weighted integrals on its truncations is at least $d-2\eta$. Crucially this same cutoff works for all $\epsilon$.

\section{A variation independent of the resolution}

Postcompose the entire comparison with the map of Section 50,
\[
X(z)\longmapsto z\otimes z\otimes\bigl(q(z)+\sqrt s\,\phi(z)V(z)/\kappa\bigr).
\]
It fixes the prescribed boundary, is admissible and has relative area density $1-\kappa\sqrt s\,\phi+O_\phi(s)$. For fixed $s$ pass to the limit of the postcomposed truncations using affine approximation. The relaxed cost is at most
\[
(1+C_\phi s)(d+\epsilon)-\kappa\sqrt s\,(d-2\eta).
\]
First let $\epsilon$ decrease to zero at fixed $s,\eta$, then let $s$ decrease to zero and finally $\eta$ decrease to zero. This proves Theorem 32. Localization uses the full word test, so no condition on signs of winding was needed.

\textbf{A fixed auxiliary loop.} For Theorem 33 compress the rectangle by the coordinate similarity $L$ of ratio $1/\sqrt2$ about the origin. Choose a small rectangle entirely in $x>1/\sqrt2$ inside the original chart, separated from the compressed rectangle. Connect its basepoint by a fixed straight stem. Construct in this smaller rectangle a continuous loop $Z$ with null trace for which
\[
\int|\mathrm{wind}_Z|\,d\mathrm{area}_T=\infty.
\]
For example, in successive shrinking disjoint disks use positive repetitions of circles of total weighted area at least one per disk, connected by retraced stems as in Section 51. Include the common approach stem and its reverse in $Z$. Alternatively use Section 62 in local coordinates, prescribing mass one in each slot. The estimates on individual slots and on tails of the seminorm in Section 63 do not use summability of the masses. Taking $\omega(t)=\sqrt{t/\log(e/t)}$ gives a marker with little modulus $\omega$. Its trace is still null, being countably many smooth pieces and their limiting point. Each disk contributes one by the same argument principle. Each input of finite $p$-variation can also be retimed to be $1/p$-H\"older by the variation clock, though no such retiming is needed here.

Use the same four fixed time slots for every output:
\[
\Psi(\gamma)=(L\gamma)Z(L\gamma)^{-1}Z^{-1}.
\]
All these loops have zero winding off their null traces. The rule is continuous in the uniform topology.

\section{Exact preservation without a diameter bound}

For the upper bound compare the two input slots and their reversals using the scaled planar comparisons of Section 86. Keep $Z$ fixed on its slots. In the Lipschitz truncations approximate these fixed strips by polygonal paths constant in the deformation direction, preserving the basepoint. They contribute no area. The other two slots each cost at most $(d+\epsilon)/2$. This proves the upper bound without contracting the auxiliary loop. For the first variation use the cutoff of Section 86 transported by $L$ and extended by zero, applied only to the two moving slots. It vanishes near their traces. The two weighted lower integrals together are at least $d-2\eta$ in the limit, so Section 87 gives the same first-order saving.

For the lower bound sample the scaled old grid and independently take a finite set of tests in the auxiliary rectangle. The latter can force the auxiliary word $z$ to have cancellation norm at least any prescribed $M$ for every tuple in the chosen regions. Indeed, away from the null trace the absolute winding is locally constant. Finitely many compact subsets of positive area of its level sets can be chosen with the sum of area times absolute winding exceeding $M$, by inner regularity and the divergent integral. Take one puncture per subset with that weight. The absolute exponent sums give the bound.

Discard the null event of a puncture on the approach stem. The punctured plane has a free basis adapted to the two separated rectangles: choose meridians in the old rectangle and meridians transported from the new one along the common approach stem. Equivalently split by a vertical strip free of punctures and use the fundamental group of a union with contractible overlap. Thus $z$ uses only new letters, and the old words $u,v$ use only old letters. The comparison reduces cyclically to $wzw^{-1}z^{-1}$ with $w=u^{-1}v$. Its norm is
\[
2\min\{N(w),N(z)\}.
\]
If a chord joins the two new blocks, it separates the old blocks and costs at least $2N(w)$ in old deletions. Otherwise the new deletions cost at least $2N(z)$. Both choices are available by reducing one pair of blocks to the identity.

As $N(w)=Z_h/2$, Section 84 gives the lower bound $\mathbb E\min(Z_h,2M)/(1+\kappa\sqrt s+O(s))$. Let $M$ increase to infinity and then take the mesh limit. This proves Theorem 33 and its first variation.

On any family of diameter at most $D$ the marker can instead be a finite circle power of weighted area above $D/2$: take the mesh limit first with fixed $M>D/2$, using mean absolute convergence. This preserves finite $p$-variation.

\subsection*{Continuous boundary data and area attainment}

\section{Continuous boundary data and attainment}

The variation assumption in Section 83 controls a rate. It can be removed entirely for attainment. Let $b$ be any continuous map of the perimeter of the unit square $Q$ to the chart rectangle $R$. For a based comparison it records the two loops and the two constant sides. Put
\[
P(b)=\inf_{F_j|_{\partial Q}\to b}\liminf_j\mu\int_Q|\det DF_j|,
\]
using piecewise affine maps into $R$ and uniform boundary convergence. No interior convergence is imposed.

\begin{theorem}\label{result:34}
For every continuous boundary in the patch the zero-slack area infimum over arbitrary continuous tensor disks equals $P(b)$ in both fields. If finite it is attained by a continuous disk inside the patch. Even a boundary of positive planar area is allowed. At small slack the cost is at least $P(b)/(1+\kappa\sqrt s+O(s))$.
\end{theorem}

\begin{theorem}\label{result:35}
When the trace is null, the increasing dyadic grid expectations of Section 83 converge to $P(b)$, possibly infinite. For finite cost convergence also holds in mean absolute error, and the square-root coefficient of Theorem 32 holds at every positive finite cost. Theorem 33 extends to continuous null-trace inputs for finite pairwise costs, with attainment at zero.
\end{theorem}

\textbf{Planar compactness lemma.} Given piecewise affine maps $F_j:Q\to R$ with uniformly convergent boundaries and bounded area integrals, there are piecewise affine maps converging uniformly on all of $Q$ to a continuous map with the prescribed limiting boundary, with limiting upper area at most the original lower limit. This also holds with a fixed continuous positive density on $R$ replacing $\mu$.

Pass to a subsequence realizing the lower limit. Positivity on the compact rectangle bounds unweighted area. We will discard interior extrema of the two coordinates, then straighten finitely many level curves at each resolution. The number of boundary oscillations at a single level need not be bounded.

\section{Clipping and simultaneous levels}

For a scalar coordinate $u$ consider a maximal connected cluster of vertices at one value $a$, joined by equal-valued edges. Suppose it misses the boundary and all neighboring vertices outside it are lower. Let $c$ be the largest neighboring value. In the component of $\{u>c\}$ containing the cluster replace $u$ by $c$. This component stays in the triangles incident to the cluster: any exit face disjoint from it has values at most $c$. Thus no boundary value changes. Retriangulate at the cut. On the modified open set the Jacobian becomes zero, and elsewhere it is unchanged almost everywhere. Raise interior minimum clusters symmetrically.

For termination keep the finite original list of vertex heights for this coordinate. Cuts introduce only heights on this list. In each gap choose a test level $t$. Sum over these tests the numbers of components of both $\{u>t\}$ and $\{u<t\}$. Lowering a maximum leaves both sets unchanged for $t<c$. For $t>c$ the upper set loses only whole components. The lower set gains a connected patch meeting the old lower set since values approach $c$ from above. Its component count cannot increase. For $c<t<a$ the upper count strictly decreases. The symmetric argument applies to minima. The integer sum decreases until no such cluster remains.

Every level avoiding vertex heights now has only simple polygonal arcs with two boundary endpoints. Indeed a closed component would enclose an extremum strictly above or below the level, attained at an interior extremal cluster. The same argument gives the maximum and minimum principle in any polygonal subdisk: a strict excess over the boundary maximum would give a local maximum cluster disjoint from the boundary, and similarly for minima. Perform the procedure for the two coordinates in succession. The second leaves the first scalar function unchanged.

Choose two independent sequences of independent uniform levels $U_i,V_k$ in the two coordinate ranges of $R$, indexed from one. Almost surely they are dense and avoid all vertex values and values at dyadic boundary marks. No pair lies in the image of a triangulation edge or singular triangle of any clipped map $G_j$. Thus crossings are transverse. By affine change of variables
\[
\mathbb E\sum_{i,k\geq1}2^{-i-k}\# G_j^{-1}(U_i,V_k)
=\int_Q|\det DG_j|/|R|.
\]
Fatou gives a generic choice with finite lower limit. Pass to a subsequence with the sum bounded. Every finite list of levels now has uniformly bounded total crossing count.

\section{A finite number of barriers}

Fix a resolution $\epsilon>0$. For one coordinate take a finite initial list of levels giving gaps at most $\epsilon$, including end gaps. Let $\delta>0$ be the least gap. Mark sufficiently fine equally spaced dyadic boundary parameters so the oscillation between consecutive marks is strictly less than $\delta$ for every map, possible by uniform boundary convergence. Include the corners and refine the marks for both coordinates together.

For each pair of distinct boundary intervals between marks retain just one level arc joining those intervals if any exists. Every arc joining the same pair has the same level, since each interval meets at most one chosen level. There are uniformly boundedly many retained arcs.

Suppose two interior points off the levels lie in the same region of the retained arcs. Any chosen level strictly between their values separates them by at least one of its original arcs: disjoint proper arcs split a disk successively into disks, and the signs are constant on each resulting region. This separating arc was omitted. If its endpoints lie in the same boundary interval, it cuts off a cap whose boundary values differ from its level by at most $\delta$. One of the points lies in this cap. If its endpoints lie in distinct intervals, it bounds a strip with the retained representative, joined by two subintervals of the boundary marks' partition. The strip boundary likewise differs from the level by at most $\delta$. Since the points are on the same side of the representative but opposite sides of the omitted arc, one is in the strip. In both cases the maximum and minimum principle puts one point within $\delta$ of the level. An oscillation greater than $2\delta+\epsilon$ is therefore impossible, since there would be an intermediate level farther from both. Continuity extends the bound to closed faces.

Repeat at $\epsilon=2^{-m}$, $m\geq1$, keeping cumulatively both coordinates' retained arcs and all marks, with boundary mesh tending to zero. At each fixed stage the number of arcs, endpoints, marks and crossings is uniformly bounded. Include the perimeter in this graph. Suppress polygonal bends, remembering cyclic orders, named marks, stages and continuations of arcs. Each face is a disk, by inserting proper arcs in pieces between successive intersections. Thus there are finitely many combinatorial types through that stage. Label the boundedly many new arcs at each stage, keeping old labels. Diagonal extraction fixes all finite labeled incidence and order data eventually.

\section{Fixing the parameter disk}

Draw these nested networks on a reference square. Having drawn a stage, place new vertices in the required order on old edges and copy the new subdivision inside each old face by a piecewise linear homeomorphism. Such extensions follow by mapping polygonal disks to a common convex polygon with corresponding boundary vertices, using a triangulation of each disk and the same diagonals in its convex model. Subdivision points on straight edges can first be treated as boundary subdivisions of the map. Thus the old drawing stays fixed as a set. Pull back the $j$th selected map by an orientation-preserving piecewise linear homeomorphism matching the first $j$ drawings and fixing corners.

At each fixed stage the closed reference faces form a finite cover. Disjoint faces have positive separation. Sufficiently close points therefore lie in equal or intersecting faces, giving image distance at most $6\sqrt2\,2^{-m}$ for every sufficiently late map. This gives equicontinuity. The boundary homeomorphisms are also equicontinuous since consecutive fixed marks map to successively finer equal boundary intervals. Extract uniformly convergent maps and boundary changes. The latter limit is a weakly increasing surjection $\sigma$ on the perimeter with corners fixed. The limiting boundary is $b\circ\sigma$.

On a fixed outer collar undo the timing by interpolating between each boundary change and the identity on each side. Compose with the original polygonal boundary. This costs zero area: triangulate the collar as four parameter strips and interpolate scalar timing piecewise linearly between its two boundary lists, then subdivide at polygonal path breaks. Use refining meshes so the scalar timings converge uniformly to linear interpolation across the collar, by equicontinuity. On the smaller concentric square use the pulled-back maps by rescaling. All seams agree, and area integrals are unchanged by parameter homeomorphisms. This proves the lemma.

\textbf{Application.} If $P(b)$ is finite choose by diagonal selection a sequence with boundary error tending to zero and area tending to $P(b)$. Apply the lemma and postcompose by the chart. The continuous limit has the exact boundary and relaxed tensor area at most $P(b)$, by affine approximation of each Lipschitz composition as in Section 52.

\section{Returning to arbitrary tensor competitors}

In Sections 47 and 50 the decoded disks collapse onto the added planar triangle. We detail the retraction onto the rectangle used to compare with $P(b)$.

To ensure compatibility across all the other small faces, work on the flat subdivided triangle of Section 47. Extend the inverse chart homeomorphism of the embedded rectangle to a Lipschitz map of its exterior into the perimeter as follows. Take a slightly larger smooth chart neighborhood. On the annulus between two nested chart rectangles use coordinate clamping. On the remaining exterior use a circle-valued extension of the outer perimeter map. Indeed identify the target perimeter bi-Lipschitzly with the unit circle. The outer perimeter map has degree one up to orientation. Divide by the unit radial direction from a point inside the smaller embedded rectangle in the flat triangle, reversing the direction's degree if necessary. The quotient on that perimeter has degree zero and hence a Lipschitz real argument by local lifting and compactness. Extend the argument Lipschitzly by the infimum of cones with the same Lipschitz constant, exponentiate and restore the radial factor. The center is excluded from the exterior. This construction alone suffices and uses only the chart interior.

Compose the collapsed decoders with this retraction. The resulting Lipschitz planar disks converge on the boundary to $b$. Their Jacobians vanish almost everywhere over the target perimeter by the area formula. Over the interior there are no additional sheets and Section 50 bounds the upper limit of their tensor-unit areas by $(1+\kappa\sqrt s+O(s))A$ for any continuous competitor of finite area $A$. Lipschitz planar maps admit uniform piecewise affine interpolations with convergent Jacobian integrals by Section 11, staying in the convex rectangle. Hence $P(b)$ is at most this bound. Entrywise modulus handles complex competitors. This proves Theorem 34, including the infinite case.

\section{A formula on every null trace}

For any null boundary sample as in Section 83, using the whole boundary word. For each tuple off the trace retract the boundary radially to the grid. This moves points by at most $\sqrt2\,h$ and preserves the word in the punctured plane. The resulting continuous graph loop has arbitrarily close polygonal graph representatives in the same homotopy class. Indeed partition into sufficiently short subpaths contained in arbitrarily small contractible stars or intervals and join their endpoints there. The graph argument of Section 85 gives a Lipschitz disk with this polygonal boundary of tensor-unit area at most $Z_h$. One can include prescribed constant sides by keeping the basepoint fixed. For a general free boundary use a connecting path to a grid vertex and undo it by graph retracing, at zero area.

Consequently for every sequence of admissible tuples with mesh decreasing to zero,
\[
P(b)\leq\liminf Z_h.
\]
Otherwise these disks and their affine approximants contradict the definition of $P$. Section 84 and Theorem 34 give $\mathbb E Z_h\leq P(b)$ when finite. The negative parts $(P(b)-Z_h)_+$ tend to zero in mean by bounded convergence, and the positive parts have no larger mean. If $P(b)$ is infinite the same lower limit forces the expectations to diverge. Refinement monotonicity was proved in Section 84. No uniform rate is asserted here.

For finite $P(b)$ choose a trimmed test and cutoff as in Section 86 with expectation at least $P(b)-2\eta$. Apply the compactness lemma to a minimizing sequence for $P(b)$. On the resulting uniformly convergent sequence the lower limit of the cutoff-weighted areas is still at least $P(b)-2\eta$ by Section 84. Thus the variation in Section 87 applies verbatim, now with $\epsilon=0$ in the limiting bound. This proves the coefficient. For based comparisons choose the minimizing sequence from the graph disks above with constant endpoint sides, selecting tuples with $Z_h$ tending to $P(b)$ by mean convergence. Affine interpolation, clipping, corner-fixing changes of parameter and the collar preserve these constant sides, so the marker seams agree exactly. For two null-trace inputs the scaled comparison and fixed auxiliary loop of Sections 87--88 work with these same uniformly converging planar approximants. Mean convergence just proved gives the lower bound. The exact minimum is attained by Theorem 34. In particular positive finite costs in this class have identical first-order behavior before and after eliminating winding. This proves Theorem 35.

The null-trace assumption is used for sampling and localization. Theorem 34 itself imposes no trace-size condition.

\part*{VI. Continuous-loop universality}

\section{Universality and the triangle inequality}

The same fixed tensor realizes every separable metric by actual continuous loops. A distinction is essential. The distances on each selected family satisfy the prescribed metric identities. On the entire space of continuous loops the infimal relaxed area need not even satisfy the triangle inequality.

\begin{theorem}\label{result:36}
For any continuous perimeter $b$ in the patch, the finite word test with boundary tolerance below converges to $P(b)$ uniformly in the placement of punctures at each resolution. For every $0<P(b)<\infty$ the coefficient of Theorem 32 holds, even for traces of positive area.
\end{theorem}

\begin{theorem}\label{result:37}
Let $X$ be any separable metrizable space. The functions realized as
\[
K(x,y)=\Delta_0(\gamma_x,\gamma_y)
\]
by continuous assignments of based loops in the patch are exactly the symmetric lower semicontinuous functions into $[0,\infty]$ vanishing on the diagonal. The same assignment works in both fields. Every finite cost is attained. One can require a topological embedding into the uniform path space.

For any modulus as in Section 60 satisfying $\omega(h)/\sqrt h\to\infty$, one may further require an arbitrarily small common modulus constant and a topological embedding for the modulus norm. All images can lie in an arbitrarily small neighborhood of the basepoint. Conversely if $\liminf_{h\downarrow0}\omega(h)/\sqrt h=0$, this universality for general kernels fails.
\end{theorem}

\textbf{Consequences.} Take $X=L^1[0,1]$ with its norm metric. One family of actual continuous loops then satisfies
\[
\Delta_0(\gamma_f,\gamma_g)=\|f-g\|_1
\]
simultaneously for all integrable functions modulo equality almost everywhere. There is no passage to a completion. This statement does not use winding calibration, which Section 59 rules out. More generally every separable metric occurs, including spaces with no bi-Lipschitz embedding into $L^1$. A single compact family suffices for all these realizations, as explained in Section 101.

\section{Arbitrary placements and boundary tolerance}

Choose any interior puncture per square of side $h=1/n$. Minimize the word norm with weights $\mu h^2$ over closed polygonal paths in $R$ avoiding the points and uniformly within $4h$ of $b$. Norms are integer multiples of one weight and small perturbations avoid any finite set. Call the minimum $M_h$. For every sequence of placements retract a minimizing path to the grid. Section 85 gives a Lipschitz disk with this graph boundary of error at most $(4+\sqrt2)h$ and cost at most $M_h$. Thus $P(b)\leq\liminf M_h$.

Conversely at fixed $h$ take a piecewise affine disk with boundary error below $h$ and area arbitrarily close to finite $P(b)$. Independent uniform punctures have expected word norm at most that area by counting preimages. Some tuple achieves at most the bound. In each cell move the chosen point to the prescribed one by the homeomorphism coning its sides to the respective points. This fixes grid edges, moves points at most $\sqrt2\,h$ and preserves the marked norm. Thus $M_h\leq P(b)$. The sequential lower bound proves uniformity in placement, including divergence for infinite value. This variational formula assumes no algorithm for access to an arbitrary continuous boundary.

\textbf{Localizing the variation.} Take the sequence $F_j$ from Section 92 converging uniformly on $Q$ with boundary limit $b$ and tensor-unit integrals tending to $d=P(b)$ finite and positive. Fix $\eta>0$ and a sufficiently fine grid so every placement gives $M_h\geq d-\eta$. In each open cell call components of its inverse image under $F_j$ meeting $\partial Q$ accessible, using the relative topology of $Q$. For all large $j$ and almost every tuple,
\[
\mu h^2\sum_i\#\{\text{inaccessible preimages of puncture }i\}\geq d-\eta.
\]
Indeed choose regular punctures missing triangulation edges and singular images. In each accessible component containing preimages, join them to one boundary point away from corners (possible by relative openness) by an embedded polygonal tree inside that component. Take polygonal paths interior except at the root, subdivide at intersections and take a spanning tree. A sufficiently thin polygonal neighborhood inside the component is a disk meeting the boundary in a short interval and containing the preimages in its interior. Such neighborhoods are obtained by thickening vertices and adding bands along tree edges. Choose them disjointly, missing all other preimages.

\section{Varying only the inaccessible sheets}

Replace each short interval by the inner frontier of its neighborhood. The remaining domain is a polygonal disk. On each replaced time interval both images lie in the same cell. Thus the new boundary avoids all punctures and has error at most $\sqrt2\,h+\|F_j-b\|_{\partial Q,\infty}<4h$. The remaining preimage count gives the asserted inequality by Section 78.

Restrict sampling to a concentric closed square of area fraction $1-\delta$ in each cell. Averaging shows that the tensor-unit area integral on inaccessible components above these smaller squares is at least $(1-\delta)(d-\eta)$. Choose smooth cell cutoffs equal to one on the smaller squares and zero near cell edges. On inaccessible components only, apply the normal perturbation of Section 87 with that cell's cutoff. Elsewhere keep the original chart map. The maps are Lipschitz for each $j$ by finite polygonal subdivision and agreement near edges. They preserve the approximating boundary.

At fixed grid, cutoffs and slack the perturbed maps are equicontinuous. If a point is changed, its planar image is a fixed positive distance from its cell boundary. By equicontinuity of $F_j$ every sufficiently short segment from it stays in the same component, where a fixed smooth map is applied. When neither point changes use the original bound. Uniform subsequential convergence and affine approximation therefore give a continuous competitor with exact boundary and area at most
\[
(1+C_{h,\delta}s)d-\kappa\sqrt s\,(1-\delta)(d-\eta).
\]
This uses the density expansion on each component with only finitely many target cutoffs at fixed resolution. Take the small-slack limit before sending $\delta,\eta$ to zero. Theorem 34 proves
\[
\lim_{s\downarrow0}\frac{1-\Delta_s(b)/P(b)}{\sqrt s}=\frac3{\sqrt{2c}}.
\]
Here $\Delta_s(b)$ means disk cost for the prescribed perimeter. This completes Theorem 36.

\textbf{Why a different construction is needed.} On null traces the limiting word formula preserves the triangle inequality. On positive-area traces the perturbations minimizing two comparisons may be incompatible. Even attained zero-cost homotopies need not paste at zero relaxed area along a common space-filling path.

\section{A square with two independent controls}

Use the path rule of Section 70. Force subdivision everywhere through depth $n$ and assign the physical bit zero on every leaf, or one on every leaf. Each polygonal expansion reduces to its own original pure path by graph retracings. Yet both converge uniformly to the same path $H$, since corresponding time slots stay in the same squares of diameter $\sqrt2\,2^{-n}$. The limit covers the square by nested cells. Close every path by the common bottom return. By the graph comparisons and Theorem 34, $H$ costs zero to either pure path. The pure paths cost the area of the square to join by winding. Thus zero cost is not transitive.

For a continuous version let
\[
T=\{(a,b)\in[0,1]^2:ab=0\}.
\]
Prescribe physical zero in the vertical strip $u<a$, physical one in the horizontal strip $v<b$, and leave the rest unspecified. Coordinates are $(u,v)$ in the unit square. We construct a continuous family of paths $P_{a,b}$, uniformly $1/2$-H\"older. Two controls $(a,b),(a',b')$ will have cost in ordinary area units
\[
ab'+a'b.
\]
At each dyadic square of side $r$ with right and top coordinates $U,V$, put $m=\max(a-U,b-V)/r$. Use the orientations and inherited bit exchanges of Section 70. The strip coordinates always refer to the original physical axes. For $m\geq2$ use the pure path of the indicated physical bit. For $m\leq1$ subdivide by the four-child rule. For $1<m<2$ use a fixed Lipschitz graph homotopy from the concatenation of the four corresponding pure child paths to the pure parent, at parameter $m-1$. Such a homotopy uses the explicit cancellations of Section 70, moving along edges with linear retiming. At $m=1$ every child has margin at least two, so both prescriptions agree.

The recursion defines a uniform limit: unresolved slots at depth $n$ have image diameter at most $\sqrt2\,2^{-n}$. For continuity in parameters inspect any fixed finite depth. Away from thresholds all decisions are locally stable. At $m=1$ the children approach the pure end of their homotopies or are already pure, and at $m=2$ continuity follows from the parent homotopy. The remaining unresolved slots contribute uniformly vanishing error. This proves continuity also at the common origin of $T$.

\section{The product formula}

A slot of length $4^{-n}$ before the closing return has image diameter $O(2^{-n})$. If inside a stopped ancestor at depth $k\leq n$, the bound follows from speed at most $C2^k$ there, by scaling a fixed Lipschitz template. Otherwise it follows from the square diameter. Comparing with adjacent slots as in Section 70 gives the common $1/2$-H\"older bound.

Every point strictly inside a prescribed strip off the dyadic grid lines is in a stopped square or has nested squares with margin tending to infinity. Thus the trace inside the strip lies on countably many grid edges. Off those edges its winding is the prescribed bit up to a common orientation sign. To see this, stop the unresolved recursion at a large finite depth, putting arbitrary pure bits on unresolved leaves. Stopped homotopies are graph equivalent to the corresponding pure paths. Expand all stopped pieces to that depth. Section 71 computes their winding by leaf bits. At the test point these stabilize, and uniform convergence gives the same winding on the limiting path.

For the upper estimate truncate both paths at depth $n$. Wherever at least one side is unresolved choose its leaf bits to agree with the other, choosing zero when both are unresolved. Here a stopped ancestor forces all its descendant bits. Retain the actual stopped paths on the approximating boundary, so convergence is uniform. By graph expansion followed by the leaf sweeps of Section 71 the cost is bounded by the total area of opposite forced leaves. Each lies in one of the two opposite strip intersections. For the reverse inequality the difference of winding has absolute value one almost everywhere on these intersections. The argument of Section 47 applies there alone: off the compact traces boundary degree stabilizes pointwise, irrespective of what happens outside the intersections. Integration gives precisely $ab'+a'b$. This proves the formula, with a factor $\mu d^2$ in a chart square of side $d$. The upper approximations have fixed endpoints throughout.

\textbf{Adding independent squares.} Use disjoint squares along the baseline shrinking to the basepoint, with retraced access segments. In square $i$ of side $d_i$ repeat the closed path $N_i$ times. For any two lists of controls the distance is the sum of the product formulas with weights $\mu d_i^2N_i$. Indeed the lower bounds add on disjoint strip intersections, where other paths have zero winding. For a finite sum of costs, truncate to finitely many slots, extend by constants, and use the preceding finite comparisons with boundary errors tending to zero. Shrinking supports give uniform convergence of the boundaries. Theorems 34 and 36 give attainment and the coefficient whenever applicable.

\section{Decomposing an arbitrary lower semicontinuous function}

Fix a compatible metric on $X$ and a countable dense list of centers. At resolution $n\geq1$ choose a countable continuous partition of unity into nonnegative weights supported on sets of diameter at most $2^{-n}$. Explicitly use bumps $u_i$ equal to one within radius $2^{-n-2}$, zero beyond twice that radius, linear between. Take $u_i\prod_{j<i}(1-u_j)$. Locally some bump is identically one, so these weights sum to one and are locally finite.

Multiply the weights over successive resolutions along each prefix $I$ of length $n$, calling the product $p_I$. Discard identically zero products. Put $U_I=\{p_I>0\}$ and
\[
c_{IJ}=\min\{n,\inf_{U_I\times U_J}K\},\qquad c_{\varnothing\varnothing}=0.
\]
The increments $w_{IJ}=c_{IJ}-c_{I^-J^-}$ over parent prefixes are nonnegative. A positive increment implies $U_I\cap U_J=\varnothing$ since $K$ vanishes on the diagonal. At each depth order the prefixes arbitrarily. Then
\[
K(x,y)=\sum_{n\geq1}\sum_{I<J}w_{IJ}\bigl(p_I(x)p_J(y)+p_J(x)p_I(y)\bigr).
\]
Indeed the partial sum through level $n$ telescopes to the weighted average of $c_{IJ}$ with weights $p_I(x)p_J(y)$, since child weights sum to parent weights. Positive weights use sets containing $x,y$ of vanishing diameters. Lower semicontinuity gives convergence from below, also at infinite values.

Split each positive coefficient into finitely many numbers $\lambda\in(0,1]$ summing to it. Each summand is the unit-weight product formula with continuous control $(\lambda p_I,p_J)$ in $T$. Unused slots receive $(0,0)$. Thus every such $K$ is represented in the same countable product of controls. Conversely $P$ is lower semicontinuous for uniform boundary convergence by diagonal choice of approximants in Section 89. Symmetry follows by reversal, and on the diagonal a static strip approximated by polygonal static strips has zero area. These facts prove the necessity in Theorem 37.

\section{One compact family and the topology of the encoding}

Use one slot of duration $L_i=2^{-i-1}$ for each control. Place the lower left corners at $(a_i,0)$ with $a_i>0$ tending to zero at least geometrically, $a_{i+1}\leq a_i/4$. Use thirds for approach, repetitions and return. Take $d_i=(\mu N_i)^{-1/2}<a_i/4$. Each weight is exactly one. The remaining half of the time is reserved for tags below.

The repeated portion has increments at time separation $h$ bounded in array norm by
\[
C\min\{d_i,\sqrt{h/(\mu L_i)}\}.
\]
This follows from Section 99 and splitting at the common corner between repetitions. When $\omega(h)/\sqrt h\to\infty$, choose first a small time threshold for each slot so the second bound divided by $\omega(h)$ is below $\epsilon2^{-i}$ there. Then increase $N_i$ so the first bound suffices at larger times. The linear stems have modulus seminorm at most $C_\omega a_i/L_i$ by subadditivity. Choose the $a_i$ small enough before choosing the integers. Splitting at joins costs only a fixed factor. The tail seminorm tends to zero uniformly. On finite heads, uniform convergence in controls implies modulus-norm convergence by the common half-H\"older estimate and the ratio hypothesis. Thus the product map is continuous into this norm, with arbitrarily small common bound by choice of $\epsilon$.

Use the remaining half for countably many independent out-and-back baseline segments, with durations $2^{-i-1}$ and amplitudes $\epsilon'4^{-i}t_i$, $0\leq t_i\leq1$. These add no cost by linear interpolation on the baseline and no winding. The same uniform tail argument applies. For a given $X$ take $t_i=\min(1,\mathrm{dist}(x,x_i))$ for dense centers $x_i$. Convergence of all these values to those of $x$ forces convergence to $x$ by choosing a center arbitrarily near it. Evaluation at the excursion peaks recovers the values continuously. Hence the assignment is a topological embedding. The full parameter product $T^{\mathbb N}\times[0,1]^{\mathbb N}$ is compact, so its image is one compact family independent of $X,K$.

Finally, if the modulus ratio has zero lower limit, covering the traces at a sequence of time scales $h$ by $O(1/h)$ sets of diameter $O(\omega(h))$ gives null area. Section 94 then gives the triangle inequality by taking limits of expected word metrics. This excludes the three-point example of Section 98 and completes Theorem 37. \hfill$\square$

\part*{VII. Critical regularity and finite metric universality}

\section{The critical modulus}

The obstruction at the missing endpoint in Section 101 is quantitative. Although two zero-area comparisons may compose to a positive cost, a bound on the common path alone limits this loss.

In this section $\Delta$ denotes the zero-slack cost in the patch, identical in both fields. We use chart coordinates, writing $\mu$ for the area factor. The chart and its inverse are Lipschitz on the compact rectangle, so fixed conversion constants suffice for array norms.

Let $n_\rho(y)$ be the least number of consecutive closed time intervals partitioning a loop $y$ into pieces of diameter at most $\rho$. Set
\[
E_*(y)=\liminf_{\rho\downarrow0}\rho^2n_\rho(y),\qquad
E^*(y)=\limsup_{\rho\downarrow0}\rho^2n_\rho(y).
\]

\begin{theorem}\label{result:38}
For arbitrary continuous based loops in the patch,
\[
\Delta(x,z)\leq\Delta(x,y)+\Delta(y,z)+C\mu E_*(y).
\]
There is a single extended pseudometric $D$ on the loop space such that
\[
\Delta(x,y)\leq D(x,y)\leq\Delta(x,y)+C\mu(E^*(x)+E^*(y)).
\]
Here and below $C$ denotes absolute constants which may increase. In particular $E^*(y)\leq4V_2(y)$, by successive exits at radius $\rho/2$. For a family of common half-H\"older constant $H$, the smallest possible order of a universal additive error is $\mu H^2$.
\end{theorem}

\begin{theorem}\label{result:39}
For a modulus as in Section 60, universality for all the kernels of Theorem 37 with a common modulus bound holds exactly when
\[
\omega(t)/\sqrt t\longrightarrow\infty.
\]
Even with no continuity or measurability of the assignment, some finite-valued lower semicontinuous kernels on compact spaces cannot be realized by loops of individually finite quadratic variation in the sense $V_2<\infty$. These conclusions concern the full kernel problem. They do not imply that any particular metric fails at the critical exponent.
\end{theorem}

\section{Keeping the coefficient of the original area}

We give the approximation argument for a comparison on the square $Q$, of finite cost $d$. By Sections 89--92 choose planar piecewise affine maps $F_j$ converging uniformly on the disk to a continuous map with the exact perimeter, and with tensor-unit area integrals tending to $d$. Write
\[
\lambda_j(B)=\mu\int_B|\det DF_j|.
\]
For every $\eta>0$ there exists a closed collar of positive width along the perimeter with $\lambda_j$-mass at most $\eta$ for all sufficiently large $j$.

Indeed Sections 96--97 put all but arbitrarily small area on inaccessible components above compact inner squares of a fixed finite grid. A point there is separated uniformly from the parameter boundary. Otherwise uniform equicontinuity would keep its image along the short segment to the nearest boundary point within that open cell, proving accessibility. This also proves the collar assertion for $d=0$ directly from convergence of total area.

We need a slightly stronger version. For all sufficiently small $\rho$ and all large $j$, the set of points connectible to the boundary by a path whose $F_j$-image has diameter at most $2\rho$ has $\lambda_j$-mass at most $\eta$. Indeed such a path starting over one of those inner squares stays inside the open cell when $2\rho$ is less than the fixed trim margin. We can use the measurable complement of the protected pieces as a common upper bound, without a measurability assumption on the path test.

\textbf{Rectifying selected sides.} Mark a finite list of times on each of the two comparison paths, including their endpoints. On the sides to be rectified require image diameter at most $\rho$ per interval of the exact boundary. On the remaining sides allow diameter $\tau\geq\rho$. Mark the corners and the constant endpoint sides as well. Write $m$ for the total number of intervals. We construct a planar disk whose selected sides are the straight chord interpolants of the prescribed samples. The other path sides stay within $C\tau$ of their prescribed paths, the constant sides are fixed, and the area is at most
\[
d+C\eta+C\mu m\rho^2. \tag{*}
\]
Here $\rho$ need only be sufficiently small depending on the original sequence and $\eta$. In particular the same scale and the same partition on a shared side can be used for two comparisons.

\section{Counting only the exposed crossings}

Choose $j$ large enough for the preceding protection, with boundary error below $\rho$ and total area at most $d+\eta$. Use a randomly translated infinite square grid of spacing $\rho$ in the plane, uniform modulo the spacing. Consider in $Q$ the inverse images of its horizontal and vertical lines under $F_j$. Almost surely these are polygonal arcs and circles meeting transversely in the interior, with no grid vertex hit on a boundary edge or singular triangle and no contour through a mark or triangulation vertex. Only finitely many occur. Let $L$ count the crossings. Call a crossing exposed if a contour runs to the boundary from it without another crossing. Let $L_e$ count all crossings outside the protected pieces, thus including every exposed crossing.

The image of such a run stays on one grid edge and has diameter at most $\rho$, even if it reverses direction. Exposed crossings therefore lie outside the protected pieces. Change of variables on the affine triangles and averaging over the translation give
\[
\mathbb E(\mu\rho^2 L)=\lambda_j(Q),\qquad
\mathbb E(\mu\rho^2 L_e)\leq\eta.
\]
The second estimate follows simply by counting all crossings outside the protected pieces. We will get a bound $\mu\rho^2(L+C_0 L_e+C_0m)$ with a fixed absolute $C_0$. Choose a generic translation for which this expression is at most its expectation.

\textbf{A disk made of squares and strips.} Replace each complementary region by the constant center of its target cell. Map a narrow band about each regular contour segment across the straight edge joining its two adjacent centers, constant along the band. At a crossing fill the square of four centers once. More precisely, take disjoint small polygonal disks about crossings with four incident band ends, and connect them by thin disjoint bands along contour edges. Boundary ends occupy short intervals with all marks strictly in constant regions. Closed isolated contours have annular bands. Assign the linear transverse transition on each band, constant on the two long sides. At a crossing the boundary goes around the square once with constant corner pauses, so a fan from the center fills it at area $\mu\rho^2$. Subdivide polygonally to make all maps piecewise affine. The complement is constant on each remaining piece. This costs exactly $\mu\rho^2L$. Its boundary consists of cell-center walks, within $C\rho$ of the original approximating boundary by choosing band ends sufficiently short. Centers may temporarily lie outside $R$.

\section{Compressing the boundary walks}

Each nonconstant boundary step either runs on a band leading to a crossing, or is paired with the reverse step at the other end of a proper contour arc containing no crossing. There are at most $4L_e$ ends of the first kind. Treat each as a separate step. The rest are paired without crossings in the cyclic order. Cutting at the marks and at the separate steps gives at most $m+4L_e$ lists of paired steps, ignoring empty lists.

If both ends of a pair are in one list, the subarc between them inside that list has no marks or separate steps. The contour cuts off a cap on this side. Its other paired ends pair internally by planarity. Erase the cap together with the band, mapping to the constant value on the band's opposite long side. This fixes the map on the rest of the disk and removes the whole subwalk. One can do this successively for outermost such caps. It adds no area, even if a discarded cap contained interior crossings.

Now pairs between two given lists occur in a single consecutive parallel block in reverse order. Indeed between two such chords on the facing subintervals there are only ends belonging to these two lists. Noncrossing forces each intervening pair to remain in those subintervals, and pairs within a list are gone. Replace the strip between the two extreme arcs, including their bands, by a single transition between its two constant long sides. For a singleton simply retain its band. The two end walks become one edge and its reverse, traversed in the original time intervals. The region is a disk with these four boundary pieces, so a scalar piecewise linear interpolation between the two values suffices. The replacements have disjoint interiors, as the intervening ends pair within their own block. Again this adds no area.

Collapsing each list to a vertex, the distinct blocks give a simple outerplanar graph. There are at most twice as many blocks as lists by triangulating a polygon, also valid for fewer than three lists. Thus the total number of steps is $O(m+L_e)$. The replacements stay within the convex hull of each affected boundary subwalk and never span a mark. On any selected interval the resulting walk, including constant pauses, stays within $C\rho$ of both prescribed endpoints. On other intervals the corresponding bound is $C\tau$.

\section{From walks to a single pseudometric}

Attach a collar. At marks use short connectors from the current values to the exact sampled values on selected sides and on constant sides. Elsewhere one can keep the current values. Across a selected interval replace the walk by the straight segment between exact samples. A fan triangulating the comparison polygon in the parameter strip costs at most $C\mu\rho^2$ per step or pause, since every image vertex is within $C\rho$ of the chosen sample. Count only one pause between steps. A recently compressed step may be parametrized linearly, and marked endpoints add only $O(m)$ pieces. Constant sides are treated identically. Across an unselected side retain the walk and insert the two corner connectors, retiming within the first and last marked intervals. This costs zero by retracing along the two connectors and the walk. In particular the unselected side error stays $O(\tau)$. Clamp the entire result to $R$ coordinatewise. This is nonexpanding and fixes the prescribed interpolants. The construction proves $(*)$ by Section 104, increasing $C_0$ there to absorb the fan cost.

For the first assertion of Theorem 38 assume both right-hand costs finite and $E_*(y)<\infty$. Choose scales tending to zero realizing its lower limit. At each scale use an optimal diameter partition of $y$ on both shared sides. For the outer sides choose $\tau\to0$ sufficiently slowly that
\[
\rho^2(n_\tau(x)+n_\tau(z))\to0.
\]
This is possible by fixing successive tolerances until the scales are small enough. At each fixed $\eta$ the estimates eventually apply to both disks. Glue their exactly matching chordal sides. Their other sides converge to the prescribed boundary of the outer comparison. Section 89 gives the claimed inequality by taking a lower limit and then $\eta\downarrow0$.

For the second assertion fix a common sequence $\rho_j\downarrow0$. For each loop choose diameter partitions of minimum size at these scales, once for all pairs. Denote the chordal interpolants by $x_j$ and set
\[
D(x,y)=\limsup_j\Delta(x_j,y_j).
\]
The triangle inequality follows from Section 94 on polygonal loops and subadditivity of the upper limit. Lower semicontinuity gives $\Delta\leq D$. Applying $(*)$ with both sides selected gives the upper bound, first at fixed $\eta$ and then as $\eta\downarrow0$. This also handles infinite distances by the extended-real convention. \hfill$\square$

\section{A sharp obstruction at the endpoint}

A half-H\"older loop of constant $H$ satisfies $E^*\le H^2$ by equal time intervals of length at most $\rho^2/H^2$. The constant case is immediate. To check optimal order use the three paths in Section 98 in a square of side $r$, repeated $N$ times. Their two zero comparisons remain zero by repeating the finite graph expansions. Their outer distance is $R_0=\mu Nr^2$ by winding and the repeated square sweep. Each has half-H\"older constant at most $Cr\sqrt N$ by splitting at the common endpoint. For any desired $R_0>0$ take $N$ large and set $r=\sqrt{R_0/(\mu N)}$ so the square fits. Any pseudometric with absolute error at most $e$ on this triple satisfies $R_0\le 3e$. Thus the quadratic order in Theorem 38 is sharp. In particular the minimum possible common half-H\"older constant for this triple is comparable to $\sqrt{R_0/\mu}$, even when the loops must fit in an arbitrarily small neighborhood.

\textbf{Proof of Theorem 39.} Sufficiency is Section 101. If the ratio fails to tend to infinity, there are times $t_j\downarrow0$ with $\omega(t_j)\le B\sqrt{t_j}$ for some finite positive $B$. Every loop of seminorm at most $M>0$ then has $E_*\le M^2B^2$ by partitioning into at most $\lceil1/t_j\rceil$ intervals at radii $MB\sqrt{t_j}$. No single such loop can have two zero comparisons to pairs of arbitrarily large mutual cost.

In fact consider the compact space $[0,1]$ together with one isolated point $o$. Give $o$ zero cost to everything. On the interval prescribe
\[
K(u,v)=\begin{cases}1/|u-v|&u\ne v,\\0&u=v.\end{cases}
\]
This is finite-valued, symmetric and lower semicontinuous, including at the diagonal. In any realization $E_*$ of the single representative of $o$ must be infinite, independently of the other representatives. This proves necessity and the assertion about individual variation bounds. \hfill$\square$

\textbf{Scope.} The sharpness example uses a kernel violating the triangle inequality. Theorem 39 settles the common-modulus threshold for the full class of Section 95. The restricted problem of realizing genuine metric spaces at the endpoint is addressed next for finite metrics; the general separable case remains distinct.

\section{Finite metrics and binary edit distance}

The endpoint obstruction of Section 107 uses a violation of the triangle inequality. For genuine finite metrics the outcome is different. We start with a theorem about strings which uses no tensor geometry.

For two finite binary strings let $I$ denote minimum insertion and deletion cost, each operation costing one. Let $E$ also allow single-letter substitutions at cost one. Thus $I/2\le E\le I$.

\begin{theorem}\label{result:40}
Given a finite metric $(X,d)$ and $\epsilon>0$, there are distinct binary strings $s_x$ of one common length and one scale $\lambda>0$ such that for every $x,y\in X$,
\[
d(x,y)\le\frac{\lambda}{2}I(s_x,s_y)\le\lambda E(s_x,s_y)\le(1+\epsilon)d(x,y).
\]
For $m=|X|\ge 2$, aspect ratio $D$ and $0<\epsilon<1$, the length can be taken at most $(CmD/\epsilon)^{Cm^2}$ for an absolute constant $C$.
\end{theorem}

\begin{theorem}\label{result:41}
Inside the fixed tensor patch, one compact family in the $1/2$-H\"older norm, with arbitrarily small common seminorm, realizes every finite metric exactly. It simultaneously realizes all countable sums of finite metric spaces with the sum distance, restricted to finite distance from a chosen base sequence. The same loops work over both fields, with attained minima. Compactness refers to the path norm.
\end{theorem}

\begin{theorem}\label{result:42}
For each edit convention separately, every rational finite metric with strict triangle inequalities on distinct triples admits an exact realization up to a common scale on equal-length binary strings.
\end{theorem}

\textbf{Strategy.} A metric can be computed as the least transport cost of a unit flow modulo cycles. We discretize a torus of cycles by one periodic sequence. The best cyclic alignment of two lists then almost recovers the flow cost. Long binary separators prevent local changes of alignment from reducing this cost appreciably. Finally we realize string distances at very small path seminorm and use Section 98 to remove the finite residual. The one-point case is immediate.

\section{Reducing a metric to cyclic alignment}
Suppose $m\ge2$ and normalize the minimum nonzero distance to one and maximum to $D$. Fix $0<\delta<1/10$. Orient the complete graph arbitrarily, giving edge $e$ its length $d_e$. Use the torus $(\mathbb R/4\mathbb Z)^q$, $q=\binom m2$, with distance equal to the sum of circular distances weighted by $d_e$. Let $p_x$ be the signed unit flow from a fixed root to $x$ along the direct edge, zero for the root. Triangles through the root give $r=q-m+1$ fundamental cycles $f_j$, oriented to have coefficient one on their respective nonroot edges. Every real flow of divergence zero is a combination of these: subtract its nonroot coordinates times these cycles and the remaining flow on the star vanishes.

For any two cycle combinations $u,v$, the torus distance between $p_x+u$ and $p_y+v$ is at least $d(x,y)$. Indeed reduce their difference coordinatewise to representatives $z_e$ of least absolute value. Across any cut separating $x$ and $y$ the net flux is $\pm1$ modulo four. Thus the sum of $|z_e|$ across it is at least one. Integrate over cuts $\{a:d(x,a)\le t\}$ for $0<t<d(x,y)$. Each edge contributes for an interval of length at most $d_e$. This proves the bound. Equality is possible by correcting the flow to the direct signed edge from $y$ to $x$.

Choose an integer $Q\ge 12(r+1)D/\delta$, rounded up, and put
\[
       g=4\sum_{j=1}^r Q^{-j} f_j,\qquad P=Q^r .
\]
The sequence $kg$ has period dividing $P$. For any target cycle coefficients modulo four, one can approximate them all within $4/Q$ using $0\le k<P$. The first fractional digit in base $Q$ of $k/Q^j$ is the $(j-1)$st digit of $k$ counting from zero at the right. Prescribe these digits independently. Each cycle has weighted length at most $3D$. Consequently every pair of lists $p_x+kg,p_y+kg$ admits a relative cyclic shift with distances at most $d(x,y)+\delta$ throughout, while every pair of entries at any phases has distance at least $d(x,y)$. This includes $r=0$.

\section{Encoding the phases}
On a circle of circumference four the symmetric difference length of two positively oriented semicircles starting at two points is twice their circular distance. For each edge partition its circle at the endpoints of all semicircles arising in the $mP$ entries. Use one bit per resulting arc, indicating membership of the arc interior, with weight half the arc length times $d_e$. Thus weighted Hamming distance is exactly torus distance. The number $k$ of bits is at most $2qmP$ and at least two. Total weight is at most $2qD$.

Take $S=\lceil 20k/\delta\rceil$. Round each weight times $S$ upwards to an integer $w_i$, and put $W=\sum_i w_i$. Integer weighted Hamming distances divided by $S$ increase by at most $k/S$. Choose a multiple $G$ of four just above $10^5(W+k)/\delta$. Form two balanced binary guards
\[
                    A=(01)^{G/2},\qquad B=(0011)^{G/4}.
\]
A phase block consists of $A$, then the $k$ bits in order, bit $i$ repeated $w_i$ times, with $B$ between consecutive runs. Its length is $L=kG+W$. Use $N$ successive blocks starting at phase zero, followed by a final $A$, where $N$ is a multiple of $P$ chosen minimally with
\[
                         N\ge 2PL/(S\delta)+2P.
\]
All strings have length $NL+G$. For the favorable shift discard fewer than $P$ initial blocks on one side and as many terminal blocks on the other. The two final guards can be aligned by deleting whole terminal blocks before the last guard. Substitute the mismatched bit runs. This gives
\[
               E/(NS)\le d(x,y)+2\delta+k/S .
\]

\textbf{Why arbitrary drift does not help.} Fix an optimal order-preserving matching of equal bits for $I$, with cost $J$ the total number of unmatched bits on both sides. Represent it by a lattice path with diagonal matches and single horizontal or vertical deletions. For each source position between letters use the first path vertex at that coordinate as its cut. The window from the start of one source block through the center of the next $A$ is good if it incurs at most $G/1000$ deletions on the two sides. Each step is counted at most twice, so there are at most $2000J/G$ bad blocks.

\section{Synchronizing the guards}
In a good window the initial source $A$ consumes a target interval of length $G\pm G/1000$. The part outside target $A$ guards has length less than $G/50$. Indeed the interval meets at most three guards of either kind combined, since each guard has length $G$, and at most two blocks' worth of data. In each intersected $B$ portion, all but at most four symbols form disjoint adjacent equal pairs. Each pair costs at least one deletion, either of a target symbol or between its two matches in the alternating source. These charges are disjoint. Hence the outside length is at most $2W+12+2G/1000<G/50$.

One target $A$ therefore accounts for almost the entire interval. To see uniqueness, two different $A$ guards have at least $G$ intervening symbols because $k\ge2$; spanning both would contradict the outside bound. The source start cut lies within $G/16$ of this target guard's start, by the overlap and the bound on consumed length. The displacement relative to this alignment changes by at most $G/1000$ throughout the window. Thus the matched guard cannot be the terminal guard, and all source guard centers through the next $A$ have cuts inside the corresponding target guards of one block and its successor.

Between consecutive center cuts the source and target contain the corresponding data run and two guard fragments. Every contiguous fragment of either guard has absolute imbalance (ones minus zeros) at most two. For opposite bits the two interval imbalances differ by at least $2w_i-8$. Each deletion changes the difference by at most one. The center-to-center intervals used in different good blocks are disjoint in the alignment. Since every phase pair costs at least $Sd(x,y)$ in weighted Hamming distance, summing yields
\[
 J\ge 2NSd(x,y)-8kN-4000WJ/G .
\]
Here $Sd(x,y)\le W$ for distinct inputs. Consequently
\[
 \frac{I}{2NS}\ge\frac{d(x,y)-4k/S}{1+4000W/G}
 \ge (1-\delta)d(x,y).
\]
Use $\lambda=1/((1-\delta)NS)$ on the normalized scale, then restore the original scale. Taking $\delta=\epsilon/10$ for $0<\epsilon<1$ proves Theorem 40 (use tolerance $1/2$ when $\epsilon\ge1$). All parameters after $P$ are polynomial in $m,D,P,1/\delta$, while $P\le(CmD/\delta)^{Cm^2}$, giving the length bound.

\section{Exact rational distances}
For either edit convention the unscaled tables on equal-length binary strings are closed under addition. To concatenate two codes insert a common guard between them. Let $B$ be a positive integer upper bound for the sum of the two separate costs over all pairs. The guard consists of $B+1$ copies of $0^{4B+4}1^{4B+4}$. Concatenating alignments gives the upper bound. An optimal alignment incurs at most $B$ edits, so its displacement never exceeds $B$.

In each copy take the source interval extending $B+1$ symbols either way from the internal transition from zero to one. Between first-visit cuts as in Section 110 these intervals are disjoint. In at least one no edits occur. There, consecutive exact matches at a constant displacement must align the transition with itself, since no other such transition is within $B$. The path visits the diagonal inside the guard. Splitting at this position gives the desired lower bound, because appending or prepending an identical string leaves edit distance unchanged. For completeness, in an optimal alignment of two words ending in the same symbol either the final symbols are paired, or at least one is deleted. If the other is matched or substituted earlier, delete that earlier partner instead and pair the final symbols, leaving the intervening unmatched suffix deleted. If both are deleted match them together. Thus an optimum can always pair the common final symbols. Reverse for prefixes.

Let $d$ be a rational table positive off the diagonal with all nontrivial triangle inequalities strict. In the vector space of off-diagonal entries it lies inside an open ball of metrics. Take a full-dimensional simplex in the ball containing $d$ strictly inside it. Approximate its vertices by positive rescalings of edit tables using Theorem 40, closely enough to keep $d$ inside. The rescalings may be chosen rational by continuity. The barycentric coordinates of $d$ are then positive rationals by linear algebra. Clearing denominators expresses a positive integer multiple of $d$ as a sum of unscaled edit tables with integer multiplicities. The guard construction realizes this sum exactly. This proves Theorem 42. The single-point case is immediate.

\textbf{Exact simultaneous equality.} The strictness hypothesis above concerns the simplex argument only. With the normalization of Theorem 40, simultaneous equality $d=\lambda I/2=\lambda E$ is possible exactly for scaled binary Hamming tables. Indeed if an optimal edit alignment uses $a$ insertions or deletions and $b$ substitutions then $I\le a+2b=2E-a$. Equality forces $a=0$, hence $E$ equals Hamming distance. Conversely each one-bit table has $I=2E$ and the guard construction adds these tables exactly, using a common budget bounding both conventions.

\section{Analytic compression of finite word tables}

By Section 81 the insertion--deletion distance between positive binary words equals the cancellation norm of their difference with unit letter weights. We show that any fixed finite list of such words with a common positive weight $w$ per letter admits exactly those scaled distances using smooth loops of arbitrarily small common half-H\"older constant.

Use the analytic polynomial
\[
F(z)=\sum_{j=1}^J 2^{-j/2}z^{2^j},\qquad A=\pi J.
\]
The boundary trace is uniformly bounded and uniformly half-H\"older independently of $J$, by splitting the geometric sums at $2^j|t-s|\simeq1$. The integral of the winding count over the complex coordinate plane is $A$ by Section 62, and the count $k(z)$ is nonnegative off the trace. For each of the two letters take a translated copy of the same trace at scale $r=\sqrt{w/(\mu A)}$, joined by a retraced straight stem. Put the centers along the baseline in disjoint disks of radius $Br$ for fixed $B>\sum_{j\ge1}2^{-j/2}$, at distances $O(r)$ from the basepoint. Use smooth flat timings as in Section 77. For this fixed finite list, even after assigning fixed positive times to all occurrences the resulting common seminorm tends to zero as $J$ increases. Upper costs follow by deleting letters using the radial homotopy of Section 62, at price $w$ per deletion.

Sample just one point $z$ uniformly in the radius-$B$ disk. Place the two punctures at the corresponding translated and scaled copies of $z$. Counting preimages as in Section 84 needs only uniform marginals, since it integrates a sum. Give each meridian weight $\mu\pi B^2r^2$. Both sampled letters represent the same power $k(z)$ of their own respective meridians. Indeed ignore the null event of a point on the baseline. The common baseline trunk with short branches from the centers to the punctures is an embedded tree. The associated meridians form a free basis by cutting along the access paths. Within each once-punctured disk the only invariant is winding, and the straight stem agrees with trunk access followed by a path inside that disk.

By power substitution (Section 78), the sampled price for two words is $k(z)\pi wB^2 I/A$, with $I$ their insertion--deletion distance. This holds also for exponent zero. As $\mathbb E k(z)=A/(\pi B^2)$ the preimage lower bound gives exact equality. The argument does not require any concentration of the winding count.

\section{One compact family for every finite metric}

For any finite metric $d$ choose a positive rational multiple $d'$ of a binary insertion--deletion table below $d$ entrywise and arbitrarily close. Indeed apply Theorem 40 with small tolerance, then shrink slightly and approximate the resulting scalar from below. For each unordered pair use a separate square of Section 98. Assign the two pure paths to the designated points and $H$ to every other point. Its tensor area is the required residual $d_{ij}-d'_{ij}$. All costs except that pair vanish. This avoids any strictness hypothesis on $d$.

Use disjoint shrinking chart boxes along the baseline, reached by retraced stems. Give each a separate time interval, the lengths summing to one. Reserve countably many word boxes, one per finite list of binary strings with positive rational weight, repeating every list infinitely often. Independently for every pair $(m,l)$ of positive integers reserve a group of $\binom m2$ correction boxes, one per index pair. Enumerate all boxes in one sequence. In each allow also the constant choice at the global basepoint.

For box $i$ with duration $L_i$ choose its distance to the basepoint and diameter so small that approach and return in the outer thirds have half-H\"older constant at most $\eta2^{-i}$. In a word box take $J$ large enough for every local word to fit inside the box and in the middle time third with the same seminorm bound. In each correction box allow all three local paths at any square area between zero and a fixed positive capacity small enough for the same bounds. Squares are anchored at the local basepoint. These are compact sets in half-H\"older norm: the choices are finite or scalings of three fixed paths composed with the smooth chart. This composition is continuous in that norm by bounded first and second derivatives. The common tail seminorm tends to zero by splitting increments at basepoints. The product therefore has compact image in this norm, with common seminorm at most $C\eta$.

Singleton factors may be omitted. To realize a larger table, fix a correction group for its size and approximate below within the smallest capacity of that group. Select the corresponding word box and use one common square size per correction coordinate for all members of the list. All unused boxes are constant. For a countable sequence of finite tables use fresh groups and fresh word boxes. Choose one point in every table. We claim the cost between two such lists is exactly the sum of the coordinate distances, allowing infinity.

\section{Why the distances add}

For the upper estimate concatenate the planar word homotopies and the graph approximations and sweeps of Section 98. Truncate the tail as in Section 99. For the lower estimate select finitely many word boxes and opposite definite correction squares. Use the correlated tests of Section 113 separately in each word box, and one uniform point in each opposite square. The joint test misses both prescribed traces almost surely since wildcard squares are not sampled. The proof in Section 84 works whenever the tuple misses these traces almost surely and each marginal has the stated law. In particular neither global trace nullity nor independence within a box is needed.

The sampled word norm is at least the sum of projected norms by projecting any product of conjugates onto each box separately, forgetting all other punctures. Access to each box is by a common stem for its local words. Other boxes project trivially after forgetting their punctures, since a sufficiently small tail misses all selected points and contracts away from them. A single point in each opposite square gives its area. Taking expectations and increasing finite selections proves the lower bound. Theorems 34 and 36 supply attainment at finite cost and the first variation at positive finite cost. This proves Theorem 41.

\textbf{A consequence for the metric cone.} For fixed $m$, take all tables $(N(u_i^{-1}u_j))$ from lists of $m$ elements of the free group on two generators with the unweighted cancellation norm. Their positive multiples are dense in the full cone of $m$-point pseudometrics. Indeed positive words alone suffice by Theorem 40, and zero distances can be handled by repeating representatives of the quotient metric. Conversely every such table is a pseudometric. This conclusion concerns finite configurations and does not supply consistent limits of word representatives for an arbitrary infinite metric.

\textbf{Remaining distinction.} The critical family realizes all finite metrics simultaneously and many infinite ones. Theorem 37 still gives the general separable-metric realization for weaker common time regularity. Realization of every separable metric under the critical common bound remains a separate question.

\end{document}